\documentclass[11pt]{article}

\usepackage{amsmath,amsthm,amssymb,amsfonts}
\usepackage{enumitem,booktabs,needspace}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,
  pdftitle={Density Sphere Ramsey and Robust Boolean Promise CSPs: Optimal Rates and SDP Separation},
  pdfauthor={Venkatesan Guruswami and Shilun Li},
  pdfkeywords={sphere Ramsey theory, reverse hypercontractivity, promise constraint satisfaction problems,
    forbidden configurations, robust satisfiability, SDP integrality gaps}}
\usepackage[noabbrev]{cleveref}
\Crefname{subsection}{Subsection}{Subsections}
\Crefname{section}{Section}{Sections}
\Crefname{theorem}{Theorem}{Theorems}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{definition}{Definition}{Definitions}
\Crefname{remark}{Remark}{Remarks}
\Crefname{claim}{Claim}{Claims}
\Crefname{table}{Table}{Tables}
\Crefname{figure}{Figure}{Figures}
\Crefname{equation}{Equation}{Equations}
\crefname{subsection}{subsection}{subsections}
\crefname{section}{section}{sections}
\crefname{theorem}{theorem}{theorems}
\crefname{corollary}{corollary}{corollaries}
\crefname{lemma}{lemma}{lemmas}
\crefname{proposition}{proposition}{propositions}
\crefname{definition}{definition}{definitions}
\crefname{remark}{remark}{remarks}
\crefname{claim}{claim}{claims}
\crefname{table}{table}{tables}
\crefname{figure}{figure}{figures}
\crefname{equation}{equation}{equations}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/claim/begin}{\crefalias{theorem}{claim}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}

\theoremstyle{plain}
\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\theoremstyle{definition}
\newtheorem*{definition*}{Definition}
\theoremstyle{plain}
\newtheorem*{corollary*}{Corollary}

\renewcommand{\Pr}{\mathop{\mathbb P\/}}
\newcommand{\B}{\mathbb B}
\newcommand{\F}{\mathbb F_3}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathop{\mathbb E\/}}
\newcommand{\sph}{\mathbb S}
\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}
\newcommand{\cU}{\mathcal U}
\newcommand{\cM}{\mathcal M}

\newcommand{\cC}{\mathcal C}
\newcommand{\cH}{\mathcal H}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ones}{\mathbf 1}
\newcommand{\Pcsp}{\operatorname{PCSP}}
\newcommand{\fiPcsp}{\operatorname{fiPCSP}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\sdp}{\operatorname{sdpval}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\lead}{\operatorname{lead}_3}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\OO}{\mathrm O}

\newcommand{\np}{\mathsf{NP}}
\newcommand{\ccP}{\mathsf{P}}
\newcommand{\fPcsp}{\operatorname{fPCSP}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\cov}{\operatorname{Cov}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\orb}{\mathcal A_n}

\newcommand{\maj}{\mathsf{MAJ}}
\newcommand{\at}{\mathsf{AT}}
\newcommand{\gapfun}{D_\Gamma}
\newcommand{\Exact}{\mathsf{Exact}}

\date{}
\begin{document}
\title{\textbf{Density Sphere Ramsey and Robust Boolean Promise CSPs: Optimal Rates and SDP Separation}}
\author{
Venkatesan Guruswami\thanks{{Departments of EECS and Mathematics, and the Simons Institute for the Theory of Computing, UC Berkeley, Berkeley, CA, 94709, USA. Email: \href{mailto:venkatg@berkeley.edu}{\nolinkurl{venkatg@berkeley.edu}}. Research supported by a Simons Investigator Award and NSF grant CCF-2211972.}}
\and
Shilun Li\thanks{Department of Mathematics, UC Berkeley, Berkeley, CA, 94720, USA. Supported in part by DOD Advanced Research Projects Agency grant HR0011262E031. Email: \href{mailto:shilun@berkeley.edu}{\nolinkurl{shilun@berkeley.edu}}.}
}
\begingroup
\renewcommand{\textasteriskcentered}{\ensuremath{\ast}}
\renewcommand{\textdagger}{\ensuremath{\dagger}}
\maketitle
\endgroup
\thispagestyle{empty}
\begin{abstract}
Given a measurable coloring of the unit sphere, how often does a random rotation of $k$ fixed points exhibit a prescribed sequence of colors? We prove a sharp density sphere Ramsey theorem for every linearly independent tuple of unit vectors. If the prescribed color classes have measures $\alpha_1,\ldots,\alpha_k$, then the probability is at least $(\alpha_1\cdots\alpha_k)^{1/\lambda}-O_G(1/n)$, where $G$ is the Gram matrix of the vectors, $\lambda$ is its least eigenvalue, and $n$ is the ambient dimension. For every $G$, no smaller exponent holds uniformly over all colorings and patterns, and the $O(1/n)$ order of the additive error is optimal in general. We also characterize all admissible exponents in the corresponding reverse hypercontractive inequality for nonnegative functions, and prove a joint sphere Ramsey theorem for certain linearly dependent configurations by coupling overlapping copies.

We apply these results to the robust satisfiability of promise constraint satisfaction problems (PCSPs), where each constraint has a strong and a weak form: given an instance in which some assignment satisfies at least a $1-\eps$ fraction of the strong constraints, we seek an assignment violating at most a $g(\eps)$ fraction of the weak constraints. For symmetric Boolean predicates with negations and constants, Brakensiek, Guruswami, and Sandeep (STOC 2023) determined when $g(\eps)\to 0$ is achievable in polynomial time for a single predicate pair, and Cai, Jiang, and Zou (2026) extended this dichotomy to arbitrary finite collections of pairs. We give a geometric proof of the hardness side and determine the optimal rate $g(\eps)$ up to constant factors for every such collection. When majority preserves every pair, we characterize when error $O(\eps)$ is achievable and show that otherwise the optimal error is $\Theta(\sqrt\eps)$. When alternating threshold preserves every pair but majority does not, we remove a $\log\log(1/\eps)$ factor from the previous upper bound and prove a matching lower bound of order $1/\log(1/\eps)$. Our algorithms are unconditional, while optimality among deterministic polynomial-time algorithms holds under the Unique Games Conjecture and $\mathsf{P}\ne\mathsf{NP}$.

Finally, we construct a Boolean PCSP whose exact version is decided by the basic semidefinite program, yet which admits no deterministic polynomial-time robust algorithm under the same complexity assumptions, refuting a conjecture of Brakensiek, Guruswami, and Sandeep.
\vspace{0.2in}
\end{abstract}
\clearpage

\section{Introduction}\label{sec:intro}

Color the unit sphere in $\R^n$ red and blue, with each color occupying half the sphere. Pick a uniformly random orthonormal basis and inspect its first three vectors: what is the probability that the first two are red and the third is blue? For three independent points, the answer would be $1/8$. Here, once the first two points are chosen, the third is confined to a subsphere of measure zero; nevertheless, the probability is $1/8+O(1/n)$, uniformly over all balanced measurable colorings.

What if we prescribe general pairwise angles between the vectors? An obvious obstruction arises for antipodal points: coloring opposite hemispheres red and blue ensures that they almost surely receive different colors. Our first result shows that linear independence rules out all such obstructions. For any fixed linearly independent tuple of unit vectors, every prescribed color pattern occurs with probability bounded away from zero in sufficiently high dimension, provided each color has measure bounded away from zero. We give an explicit lower bound in terms of the pairwise inner products and the color measures.

These geometric questions arise naturally in robust constraint satisfaction. Consider a system of Boolean constraints, each having a strong and a weak form---for instance, the strong constraint might require exactly one of three literals to be true, while the weak constraint only requires that the three literals not be all equal. Given that some assignment satisfies all but an $\eps$ fraction of the strong constraints, what fraction of the weak constraints can we guarantee to satisfy in polynomial time?

To see the connection, view the points of a high-dimensional sphere as Boolean variables and place a constraint on every rotated copy of a fixed spherical configuration. An assignment is then a two-coloring of the sphere, and for a measurable coloring the fraction of violated weak constraints is the probability of observing a forbidden color pattern. Showing that some forbidden pattern must appear rules out a satisfying assignment; bounding how often it appears bounds the best achievable error.

Two obstacles complicate this approach. First, even simple constraints give rise to linearly dependent spherical configurations. Second, when an instance combines several types of constraints, a coloring may avoid all forbidden patterns for any single type in isolation. We overcome both issues with a joint sphere Ramsey theorem obtained by arranging multiple copies to share points, allowing us to bound how often a coloring that performs well on one constraint type must fail on another.

A Boolean predicate is \emph{symmetric} if it depends only on the number of true inputs. For symmetric predicates with negations and constants, Brakensiek, Guruswami, and Sandeep~\cite{BGS} determined when the weak error can tend to zero with $\eps$ for a single predicate pair, and Cai, Jiang, and Zou~\cite{CJZ} extended their dichotomy to arbitrary finite collections: a robust algorithm exists if either all odd-arity majorities or all odd-arity alternating thresholds preserve every pair, and otherwise robust satisfaction is hard under the Unique Games Conjecture. We give a geometric proof of the hardness side and determine the optimal rate at which the error can vanish on the tractable side. For the triple example above, the optimal error is $\Theta(1/\log(1/\eps))$; the same rate holds whenever each strong constraint asks for exactly $a$ true literals out of $b$ and the weak constraint asks only for nonmonochromaticity, provided $0<a<b$ and $2a\ne b$. Our algorithms are unconditional, while the computational lower bounds assume the Unique Games Conjecture and $\mathsf{P}\ne\mathsf{NP}$.

Our final application addresses the power of semidefinite programming. Suppose that whenever the basic semidefinite program has value one, we can efficiently satisfy every weak constraint. Does it follow that we can satisfy almost all weak constraints whenever its value is close to one? We answer this negatively for a single nonsymmetric Boolean predicate pair, using Fourier analysis of a coloring restricted to randomly rotated Boolean cubes.

\Needspace{14\baselineskip}
\subsection{A density sphere Ramsey theorem}\label{sec:geometric-intro}

A theorem of Matou\v{s}ek and R\"odl~\cite{MR} asserts that any finite coloring of a sufficiently high-dimensional unit sphere contains a monochromatic copy of a given simplex of circumradius less than one. In the \emph{density sphere Ramsey problem}, we prescribe a measurable set for each vertex and ask what fraction of the copies place every vertex in its prescribed set.

\Needspace{8\baselineskip}
\begin{samepage}
\begin{definition}[Spherical configurations and uniform copies]\label{def:copy}
Write $\sph^{n-1}=\{x\in\R^n:\norm{x}=1\}$ and let $\sigma_n$ be uniform probability measure on it. A configuration is an ordered tuple $z_1,\ldots,z_k\in\sph^{n-1}$. Its Gram matrix $G=(\ip{z_i}{z_j})_{i,j}$ is a \emph{correlation matrix}, that is, a positive semidefinite matrix with diagonal one. A \emph{uniform copy} of $G$ is $(Uz_1,\ldots,Uz_k)$ where $U$ is sampled from Haar probability measure on the orthogonal group $\OO(n)$. Thus the same uniformly random orthogonal transformation acts on all $k$ points. Its law depends only on $G$, since any two realizations differ by an orthogonal map.
\end{definition}
\end{samepage}

For a uniform copy $(X_1,\ldots,X_k)$ of $G$, each $X_i$ is uniform on the sphere. If $A_i$ has measure $\alpha_i$, independence would give $\prod_i\alpha_i$ for the probability that $X_i\in A_i$ for all $i$. We give a lower bound by a product of powers of the $\alpha_i$, up to an error tending to zero. The functional version of such a bound is called a \emph{reverse hypercontractive inequality}. Write $\norm{f}_p=(\int |f|^p\,d\sigma_n)^{1/p}$ for $p>0$, and $A\succeq B$ if $A-B$ is positive semidefinite.

\Needspace{14\baselineskip}
\begin{theorem}[Spherical reverse hypercontractivity]\label{thm:rhc}
Let $G$ be a positive definite $k\times k$ correlation matrix, $k\ge2$. Let $p_1,\ldots,p_k>0$ satisfy
\begin{equation}
                          G\succeq\diag(p_1,\ldots,p_k).
                          \label{eq:exponents}
\end{equation}
For $n\ge k$, a uniform copy $(X_1,\ldots,X_k)$ of $G$ on $\sph^{n-1}$ and nonnegative $f_i\in L^k(\sph^{n-1})$, we have
\begin{equation}
                \E\prod_{i=1}^k f_i(X_i)
                \ \ge\ \prod_{i=1}^k\norm{f_i}_{p_i}
                   -\frac{C_G}{n}\prod_{i=1}^k\norm{f_i}_k .
                \label{eq:rhc}
\end{equation}
Condition~\eqref{eq:exponents} is necessary even for a bound with error $o_n(1)\prod_i\norm{f_i}_\infty$ on bounded functions. In particular, the largest common exponent is the least eigenvalue $\lambda_{\min}(G)$ of $G$.
\end{theorem}

The constant $C_G$ is uniform in the functions and in the choice of exponents. Taking $f_i$ to be the indicator of a set $A_i$ of measure $\alpha_i$ gives the density sphere Ramsey bound
\begin{equation}
         \Pr[X_i\in A_i\text{ for all }i]\ \ge\
         \prod_i \alpha_i^{1/p_i}-\frac{C_G}{n}\prod_i\alpha_i^{1/k}.
         \label{eq:density}
\end{equation}

For $G=I$ we can take all $p_i=1$. In the example from the opening paragraph, each of the eight patterns thus has probability at least $1/8-O(1/n)$. Since the probabilities sum to one, each is also at most $1/8+O(1/n)$. For two points of inner product $\rho$ the largest common exponent is $1-|\rho|$. More generally we can take $p_i=\lambda_{\min}(G)$ for every $i$. Taking each $A_i$ to be the prescribed color class gives the bound in the abstract. \Cref{rem:error} shows that the exponent $1/\lambda_{\min}(G)$ is optimal even for distinct colors and that an error of order $1/n$ can be necessary even for two orthogonal points.

\paragraph{Earlier work.}
Klartag and Regev~\cite{KR} studied orthogonal pairs, and Guruswami and Li~\cite[Theorem~3.5]{GL} proved the two-function inequality with common exponent $1-|\rho|$ for every $\rho\in(-1,1)$. Their multivariate extension~\cite[Theorem~2.12]{GLms} yields a positive common exponent for \emph{interior inductive} configurations: positive definite Gram matrices whose points can be ordered so that $G_{ij}=\rho_i$ for all $i<j$, allowing an induction because all remaining points lie on a common latitude given the first. Even two pairs in orthogonal subspaces, each with inner product $1/3$, admit no such ordering. Theorem~\ref{thm:rhc} applies to every positive definite $G$ and determines the full region of admissible exponents.

\paragraph{Why Gaussians enter the proof.}\label{sec:overview}
Following a suggestion in~\cite[Section~5]{GLms}, take an $n\times k$ matrix with independent centered Gaussian rows of covariance $G$ and normalize its $k$ columns to unit length. A Gaussian reverse hypercontractive inequality of Chen, Dafnis, and Paouris~\cite{CDP} gives the exact lower bound for these normalized columns with no additive error. Although their empirical Gram matrix $H$ concentrates near $G$, we cannot simply perturb the columns to match $G$: the functions $f_i$ may be nowhere continuous, and the distributions of tuples with different Gram matrices are mutually singular.

Instead, we condition on $H$, under which the normalized columns form a uniform copy of $H$. We show that the spherical average of $\prod_i f_i(X_i)$ varies smoothly with $H$ near $G$, with derivative bounds uniform in the normalized functions (Lemma~\ref{lem:smooth}). Varying a single inner product corresponds to conditioning on the remaining $k-2$ points, and a Fourier series argument upgrades pure derivative bounds to mixed derivatives. Expanding the average around $G$ in the empirical covariance matrix, the linear term has mean zero and the quadratic remainder is $O_G(1/n)$. This same smoothness estimate returns in Subsection~\ref{sec:analysis} for our SDP separation.

\Needspace{10\baselineskip}
\subsection{A joint sphere Ramsey theorem}\label{sec:joint-intro}

The constraint that exactly one of several bits equals one illustrates the obstacle posed by linear dependence: if the unique one occurs at position $i$ with probability $p_i$, the event indicators sum to one, so their centered versions sum to zero and Theorem~\ref{thm:rhc} cannot be applied to all of them simultaneously. We establish a bound for this configuration that remains effective even when some color densities are arbitrarily small.

Fix a pole $v_0\in\sph^n$ (so that the orthogonal hyperplane $v_0^\perp$ has dimension $n$) and a Borel coloring $f:\sph^n\to\{-1,+1\}$ satisfying $f(-x)=-f(x)$ and $f(v_0)=+1$. For $0<q<1$, let $h(q)$ denote the fraction of the latitude $\{x\in\sph^n:\ip{x}{v_0}=2q-1\}$ colored $+1$ under its uniform probability measure; thus $h(1-q)=1-h(q)$ and in particular $h(1/2)=1/2$. Let $U$ be a Haar-uniform orthogonal map fixing $v_0$.

Fix an integer $r\ge1$ and $0<q<1/(2r)$. Take a partition into $r+2$ events of probabilities
\[
        (p_1,\ldots,p_{r+2})=(\underbrace{q,\ldots,q}_{r},\,1/2-rq,\,1/2).
\]
Represent the constant function one by $v_0$ and the sign that is positive exactly on the $i$th event by $u_i$. Explicitly, choose orthonormal vectors $e_i$ so that $v_0=\sum_i\sqrt{p_i}\,e_i$ and put $u_i=2\sqrt{p_i}\,e_i-v_0$. Then $u_i$ is a unit vector on the latitude of marginal $p_i$. The inner products of the $u_i$ are the expectations of the products of the corresponding signs. The projections onto $v_0^\perp$ sum to zero.

\paragraph{Joint sphere Ramsey bound (\Cref{lem:path}).}
For some constants $c,C>0$ depending only on $r,q$, in all sufficiently large dimensions,
\[
 \Pr\big[f(Uu_1)=\cdots=f(Uu_r)=+1,\quad
          f(Uu_{r+1})\ne f(Uu_{r+2})\big]
       \ \ge\ c\,h(q)^C-O_{r,q}(1/n).
\]
Only the density on the \emph{first} latitude enters the bound. For instance, when $r=1$, if a fixed positive fraction of the first latitude is red, then with probability bounded away from zero the first point is red and the other two have different colors. We need no separate density assumption on the second latitude.

\paragraph{Why consider several copies together?}
If the first $r$ points are positive and the event in the display fails, the last two points must agree in color. Take two copies sharing their penultimate point. Whenever the first $r$ points in each copy are positive, either one copy realizes the desired pattern or the two equatorial endpoints agree. Repeat this construction along a path on the equator from a point to its antipode. The endpoints of the path have opposite colors, so some copy must realize the pattern if the first $r$ points in each copy are positive.

We choose the path so that its successive differences are linearly independent. This lets us arrange that the projections onto $v_0^\perp$ of the first $r$ points in each of the copies are linearly independent across all copies. \Cref{thm:rhc} now gives a lower bound on the probability that all these points are positive under a single random rotation. Each copy has the required marginal distribution, so a union bound proves the claim.

\Needspace{12\baselineskip}
\subsection{Robust satisfaction of promise CSPs}\label{sec:classification-intro}

A robust satisfaction algorithm for a constraint satisfaction problem (CSP) finds an assignment violating few constraints whenever some assignment violates few constraints. The algorithm is not told which constraints to discard. Brakensiek, Guruswami and Sandeep (BGS)~\cite{BGS} initiated the study of this question for \emph{promise} CSPs, in which one is allowed to relax each constraint.

Consider again the example of triples of Boolean literals. Suppose first that the promise holds exactly. Write $x_i$ for a bit and $1-x_i$ for its negation, and set the sum in each triple equal to one. The promise gives a Boolean solution, but finding \emph{any integer solution} suffices. This can be done in polynomial time by Smith normal form. Round positive integers to true and the rest to false. Exactly one of $x_i$ and $1-x_i$ is positive, and three integers summing to one cannot all be positive or all be nonpositive. Thus every triple is nonmonochromatic.

Even one erroneous triple can make the equations inconsistent. BGS showed how to make almost all triples nonmonochromatic in this case, using semidefinite programming. We ask how the error of the best algorithm depends on the fraction of erroneous triples.

\Needspace{8\baselineskip}
\begin{definition}[Boolean promise templates and instances]\label{def:template}
Write $\B=\{-1,+1\}$, with $+1$ denoting true. A Boolean promise template $\Gamma$ is a finite list of pairs $P_j\subseteq Q_j\subseteq\B^{k_j}$. We identify each predicate with its set of accepting words. A word outside $Q_j$ is \emph{forbidden} for this pair. A predicate is \emph{symmetric} if membership depends only on the number of positive entries, called the weight of the word. A template is symmetric if every $P_j$ and $Q_j$ is symmetric. We allow empty predicates and arity zero, with $\B^0$ consisting of the empty tuple.

An instance $\Phi$ has a finite set $V$ of variables and a list $\cC$ of constraints. Each constraint specifies an index $j$ and an ordered tuple of $k_j$ arguments. In $\Pcsp(\Gamma)$ the arguments are variables. The \emph{folded} problem $\fPcsp(\Gamma)$ also allows negated variables. The \emph{folded idempotent} problem $\fiPcsp(\Gamma)$ allows both negations and the constants $\pm1$. We call the allowed arguments literals. Variables and constraints may repeat.
\end{definition}

Write $\Exact_a^b$ for the words of weight $a$ in $\B^b$, $\mathrm{OR}_b$ for all words except the all-negative word, and $\mathrm{NAE}_b$ for all nonconstant words. Thus the example of triples has the single pair $(\Exact_1^3,\mathrm{NAE}_3)$. We write $\Pcsp(P,Q)$ for a single pair, and similarly for the other two conventions.

\begin{definition}[Values and robust satisfiability]\label{def:robust}
The strong and weak values $\val_P(\Phi)$ and $\val_Q(\Phi)$ are the maximum fractions of constraints satisfied using the $P_j$'s and the $Q_j$'s, respectively. The two maxima may use different assignments. The \emph{weak loss} of an assignment is the fraction of weak constraints it violates. An instance with no constraints has both values one and weak loss zero.

The exact search problem asks for an assignment satisfying every weak constraint whenever $\val_P(\Phi)=1$. A \emph{robust algorithm} guarantees weak loss at most $g(\eps)$ whenever $\val_P(\Phi)\ge1-\eps$, where $g(\eps)\to0$ as $\eps\downarrow0$. Unless otherwise stated, algorithms are deterministic. For a randomized algorithm we specify the guarantee in expectation over its internal randomness.
\end{definition}

\Needspace{6\baselineskip}
\paragraph{Combining assignments.}
Write several strong assignments as the rows of a matrix, with one column per variable. Apply the same operation to every column. To obtain a weak assignment it suffices that the operation carry strong words to a weak word on each constraint and commute with the allowed literals. This condition can be checked on a single predicate pair at a time.

\Needspace{12\baselineskip}
\begin{samepage}
\begin{definition}[Polymorphisms]\label{def:poly}
An operation $f:\B^\ell\to\B$ \emph{preserves} $(P,Q)$ if for all $w^1,\ldots,w^\ell\in P$,
\[
                  \big(f(w^1_i,\ldots,w^\ell_i)\big)_{i=1}^k\in Q .
\]
It is a \emph{polymorphism} of $\Gamma$ if it preserves every pair in $\Gamma$. It is \emph{folded} if $f(-x)=-f(x)$ and \emph{idempotent} if $f(b,\ldots,b)=b$ for $b\in\B$. For odd $\ell$ define majority and alternating threshold by
\[
          \maj_\ell(x)=\sgn\Big(\sum_{i=1}^\ell x_i\Big),\qquad
          \at_\ell(x)=\sgn\Big(\sum_{i=1}^\ell(-1)^{i-1}x_i\Big).
\]
We say that $\maj$ or $\at$ preserves $\Gamma$ if the corresponding operation is a polymorphism in \emph{every} odd arity.
\end{definition}
\end{samepage}

Both operations commute with negation and fix constants. They behave differently on the example of triples. Taking the majority of the three words of weight one gives the forbidden all-negative word. For alternating threshold, return to bits in $\{0,1\}$. The alternating sum of an odd list of weight-one words has integer coordinates summing to one. The rounding used for the integer solution therefore gives a not-all-equal word. On converting back to signs this is precisely $\at_\ell$, since the sum of its coefficients is one.

BGS proved that either family suffices for a polynomial-time robust algorithm, even without symmetry \cite[Theorem~1.3]{BGS}. For one symmetric pair they also proved hardness in the absence of both families \cite[Theorem~1.4]{BGS}. They asked what happens if the two failures occur on different pairs \cite[Section~7]{BGS}.

\paragraph{Two tractable pairs.}
Consider the following example from \cite[Section~7]{BGS}, with all inputs of the first pair negated.
\begin{equation}
       (\Exact_2^5,\mathrm{OR}_5),\qquad
       (\Exact_1^5,\B^5\setminus\Exact_4^5).
       \label{eq:running}
\end{equation}
The first pair admits $\at$, since the alternating sum of the input weights is two and so some coordinate sum is positive. For majority, take the ten weight-two words and repeat one of them. Each coordinate is positive at most five times, so $\maj_{11}$ gives the forbidden all-negative word. The second admits $\maj$, since at most one coordinate can have a strict majority of ones on a list of weight-one words. In bit notation, if $e_i$ is the $i$th unit vector, then $\at_7(e_1,e_5,e_2,e_5,e_3,e_5,e_4)$ has weight four and is forbidden.

Thus each pair has a robust algorithm. Applying the two algorithms separately may give different values to a shared variable. Is there some other algorithm that works for their union?

\paragraph{The dichotomy of Cai, Jiang and Zou.}
Cai, Jiang and Zou (CJZ)~\cite{CJZ} proved that one of the two families must work for \emph{all} pairs simultaneously for robust satisfaction to be tractable, assuming the Unique Games Conjecture and $\ccP\ne\np$. Their result also describes when a semidefinite programming relaxation has a perfect solution that cannot be rounded.

The basic semidefinite program (SDP) assigns a unit vector to each variable and a local distribution on words to each constraint. The vector $v_0$ represents true. Its inner product with a variable vector gives the mean of the corresponding sign, and the inner product of two variable vectors gives the expected product of their signs. Negation reverses a vector. The SDP maximizes the average probability that the local word satisfies the strong predicate. Denote its optimum by $\sdp_P(\Phi)$. A perfect SDP solution satisfies every constraint locally with probability one. The local distributions need not come from a single distribution on assignments. See \Cref{def:sdp} for the full relaxation.

We use \emph{UG-hard} for hardness by reduction from Unique Games. For robust satisfaction this means that, for some $c>0$ and arbitrarily small fixed $\eps>0$, it is UG-hard to distinguish $\val_P\ge1-\eps$ from $\val_Q\le1-c$. We give the precise formulation in Section~\ref{sec:gap}.

\Needspace{11\baselineskip}
\begin{theorem*}[Cai, Jiang and Zou {\cite[Theorem~2.1]{CJZ}}]
Let $\Gamma$ be a finite symmetric Boolean template and allow negations and constants.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\maj$ preserves $\Gamma$, there is a deterministic polynomial-time robust algorithm with error $O_\Gamma(\sqrt\eps)$. If $\at$ preserves $\Gamma$, there is one with error $O_\Gamma(\log\log(1/\eps)/\log(1/\eps))$.
\item If neither family preserves $\Gamma$, there is a finite instance on which the basic SDP satisfies every strong constraint perfectly but no assignment satisfies every weak constraint. In particular, robust satisfiability is UG-hard.
\end{enumerate}
\end{theorem*}

In \eqref{eq:running} the first pair rules out majority and the second rules out alternating threshold. Each pair admits a robust algorithm on its own, but their union is UG-hard.

\Needspace{8\baselineskip}
\subsection{From density sphere Ramsey to robust hardness}\label{sec:hard-intro}

What does the dichotomy tell us about the best possible error $g(\eps)$? For the hard problems the error stays bounded away from zero. For the remaining problems the theorem gives an upper bound which depends only on the family of polymorphisms. To find the optimal rate for each problem we study how much error is unavoidable when rounding a nearly perfect SDP solution.

\Needspace{12\baselineskip}
\begin{samepage}
\begin{definition}[SDP decision and worst weak loss]\label{def:gap}
Fix $\Gamma$ and a convention on literals. The basic SDP \emph{decides} the promise problem if for every finite instance $\Phi$,
\begin{equation}
          \sdp_P(\Phi)=1\quad\Longrightarrow\quad\val_Q(\Phi)=1.
          \label{eq:decide}
\end{equation}
An instance violating \eqref{eq:decide} is a \emph{perfect SDP integrality gap}. For $0\le\eps\le1$ put
\begin{equation}
       \gapfun(\eps)=\sup_{\Phi:\,\sdp_P(\Phi)\ge1-\eps}
                            (1-\val_Q(\Phi)),\qquad
       \gapfun(0^+)=\lim_{\eps\downarrow0}\gapfun(\eps),
       \label{eq:gapcurve}
\end{equation}
where the supremum runs over finite instances. The limit exists by monotonicity.
\end{definition}
\end{samepage}

Every assignment gives a feasible SDP solution by taking point masses. Hence $\sdp_P\ge\val_P$, and an algorithm that rounds an SDP solution of value at least $1-\eps$ with loss $g(\eps)$ also works under the original promise. Conversely, an instance witnessing a lower bound on $\gapfun(\eps)$ rules out a better rounding guarantee. To obtain computational hardness we use Raghavendra's reduction~\cite{Rag,RagTh}, keeping track of both errors in Section~\ref{sec:gap}. Our estimates of $\gapfun$ are unconditional.

\Needspace{10\baselineskip}
\paragraph{From a local distribution to a spherical configuration.}
Take a distribution supported on the strong words of a predicate pair. Regard each coordinate as a random sign. In the space of square-integrable functions on this probability space, the signs are unit vectors and their inner products give the second moments required by the SDP. As before, $v_0$ is the constant function one. A sign that is positive with probability $q$ lies on the latitude of marginal $q$.

Embed these vectors in a high-dimensional sphere. Put a variable at each point, using opposite literals at antipodal points and constants at the poles. Rotate all vectors of the constraint by the same random orthogonal map fixing $v_0$. Every copy is a perfect local SDP constraint. For a Borel assignment the weak loss is the probability that the coloring gives a forbidden word, as in Section~\ref{sec:joint-intro}.

Guruswami and Li~\cite[Section~5]{GLms} asked for a joint sphere Ramsey theorem in this setting. We address their formulation allowing several distributions per predicate pair. Can we choose a finite list of tests so that every Borel coloring respecting negations and constants fails with constant probability when we choose a test uniformly and rotate its configuration? We construct the list from a witness to the failure of majority and a witness to the failure of alternating threshold. Passing to a fine finite partition of the sphere introduces arbitrarily small SDP error (Section~\ref{sec:transfer}). This gives the following geometric proof of the hard direction of the dichotomy.

\Needspace{6\baselineskip}
\begin{theorem}[Robust hardness for symmetric templates]\label{thm:joint}
Let $\Gamma$ be a finite symmetric Boolean template preserved by neither $\maj$ nor $\at$. For $\fiPcsp(\Gamma)$ there is a constant $\gamma>0$ such that for every $\eps>0$ there is a finite instance admitting an SDP solution of strong error at most $\eps$ on each constraint and satisfying $\val_Q\le1-\gamma$. In particular robust satisfiability is UG-hard.
\end{theorem}

CJZ prove a stronger statement at the endpoint. They obtain the finite instances in \Cref{thm:joint} with \emph{zero} SDP error. Their perfect gap also gives a positive failure probability on the sphere. Indeed, rotate the entire gap while fixing $v_0$ and sample one of its constraints uniformly. Every coloring induces an assignment failing at least one constraint, so the probability of failure is at least the reciprocal of the number of constraints. What allows us to go beyond the dichotomy is a bound on the loss for \emph{each predicate separately} in terms of the color density on a single latitude. Such a bound is useful even for a predicate admitting a robust algorithm.

\paragraph{How the two bounds fit together.}
Return to \eqref{eq:running}. For the first pair, put the same literal of marginal $1-q$ in the first two positions, where $0<q\le1/2$. When it is true, set the remaining three literals to false. Otherwise choose two of the three uniformly to be true. Each of the three has marginal $2q/3$. To avoid the all-negative output, whenever the repeated literal is colored negative at least one of the other three must be positive.

A union bound would only give $h(q)\le3h(2q/3)$ if this constraint never fails. The two-point estimate of \Cref{cor:pairupper} gives more. \Cref{lem:propagate} shows that there is a fixed $\eta\in(0,1/2)$, independent of $q$, such that if $h(q)\ge\eta$ and $h(2q/3)<\eta$, the constraint fails with probability at least $\eta/2$. Starting at the equator, unless one of three constraints has constant loss, we obtain
\[
       h(1/2)\ge\eta\quad\Longrightarrow\quad h(1/3)\ge\eta
       \quad\Longrightarrow\quad h(2/9)\ge\eta
       \quad\Longrightarrow\quad h(4/27)\ge\eta .
\]
For the second pair, choose the unique true literal with probabilities $p,p,p,1/2-3p,1/2$, where $p=4/27$. Apply the joint sphere Ramsey bound with $r=3$ and $q=p$. If the first three colors are positive and the last two differ, the output has weight four, precisely the forbidden weight. Its probability is at least $c\,h(p)^C-O(1/n)$, a positive constant in sufficiently high dimension. Thus for every Borel coloring respecting negations and constants, at least one of the four tests fails with constant probability.

\Needspace{7\baselineskip}
\subsection{The quantitative classification}\label{sec:rates-intro}

Suppose we keep only the first pair of \eqref{eq:running}. We have lost the second constraint that forced a violation at $4/27$. We can, however, continue the argument down to a latitude of marginal $O(\eps)$, since the \emph{same} density threshold $\eta$ works at every step. At that latitude an SDP error of order $\eps$ suffices to force a violation with constant probability. The number of steps is of order $\log(1/\eps)$. This is the source of the logarithm in our classification.

\paragraph{Alternating threshold.}
For the problem of triples in the introduction, Brakensiek, Ciardo, Guruswami, Potechin and \v{Z}ivn\'y~\cite{BCGPZ} proved a UG-hardness bound of order $1/\log(1/\eps)$. We show that this lower bound holds for \emph{every} symmetric template admitting $\at$ but lacking $\maj$. We match it by removing the factor $\log\log(1/\eps)$ in the algorithm of BGS~\cite{BGS}. The improved upper bound holds even without symmetry.

\paragraph{Majority.}
For Boolean problems admitting majority, Brakensiek et al.~\cite{BCGPZ} obtained an $O(\sqrt\eps)$ bound. CJZ~\cite[Theorems~2.1 and~2.4]{CJZ} give a deterministic bound of this order in a more general setting. When can we do better? Suppose we round each variable to the sign of its mean, breaking ties arbitrarily. For a perfect local solution the mean vector lies in the convex hull $\conv(P)$ of the strong words. If rounding gives a forbidden word $b$, each nonzero mean agrees in sign with the corresponding entry of $b$. This motivates the following definition.

\Needspace{7\baselineskip}
\begin{samepage}
\begin{definition}[Contact with a forbidden orthant]\label{def:contact}
For $b\in\B^k$ let
\[
                       O_b=\{\mu\in\R^k:b_i\mu_i\ge0\text{ for all }i\}.
\]
We say that $\Gamma$ has \emph{contact} if for some pair $(P,Q)$ in $\Gamma$ and some $b\notin Q$ we have $\conv(P)\cap O_b\ne\varnothing$. The open orthant is obtained by making every inequality strict.
\end{definition}
\end{samepage}

Some odd majority produces a forbidden word precisely when the corresponding open orthant meets $\conv(P)$ (\Cref{lem:contact}). Thus for a pair admitting majority, contact is possible only on the boundary. For equality on two bits, the segment joining $(-1,-1)$ to $(1,1)$ meets the forbidden orthants at the origin. For a unary constraint requiring $+1$, there is no contact. This distinction determines which of the two problems requires square-root error.

In the absence of contact, the convex hull stays a positive distance from each forbidden orthant. Every violation under sign rounding therefore costs a constant amount of local error, giving a linear bound by summation. When there is contact, symmetry lets us encode a cut edge by choosing between two strong words. On an odd cycle of length $s$ every cut leaves at least a $1/s$ fraction of the edges uncut, whereas the SDP can spread the angular discrepancy evenly around the cycle at cost $O(1/s^2)$.

\Needspace{18\baselineskip}
\begin{samepage}
\begin{theorem}[Optimal robustness rates]\label{thm:rates}
Let $\Gamma$ be a finite symmetric Boolean template and consider $\fiPcsp(\Gamma)$. Suppose some strong predicate is nonempty and some weak predicate is proper. Then $\gapfun(\eps)=\Theta_\Gamma(r(\eps))$ as $\eps\downarrow0$, where the implicit constants may depend on $\Gamma$ and $r$ is given by the following table.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Condition on $\Gamma$ & $r(\eps)$\\
\midrule
$\maj$ preserves $\Gamma$ and there is no contact & $\eps$\\
$\maj$ preserves $\Gamma$ and there is contact & $\sqrt\eps$\\
$\at$ preserves $\Gamma$ and $\maj$ does not & $1/\log(1/\eps)$\\
Neither family preserves $\Gamma$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
There is a deterministic polynomial-time algorithm achieving weak loss $O_\Gamma(r(\eps))$ whenever $\val_P\ge1-\eps$ for sufficiently small $\eps>0$. In the first three cases the algorithm satisfies every weak constraint when $\val_P=1$.

In each of the last three cases there is a constant $c_\Gamma>0$ such that, for every sufficiently small fixed $\eps>0$, it is UG-hard to distinguish $\val_P\ge1-\eps$ from $\val_Q\le1-c_\Gamma r(\eps)$. In the first case a loss of order $\eps$ is necessary even with unlimited computation.
\end{theorem}
\end{samepage}

If all weak predicates are full, every assignment satisfies them. If all strong predicates are empty, only the empty instance has positive SDP value. In either case $\gapfun(\eps)=0$ for $0\le\eps<1$. Thus the table covers every remaining case. The algorithms do not need to know $\eps$. Their optimality among deterministic polynomial-time algorithms follows under the Unique Games Conjecture and $\ccP\ne\np$.

As a consequence, the optimal error for $\Exact_a^b$ versus $\mathrm{NAE}_b$ is $\Theta(1/\log(1/\eps))$ whenever $0<a<b$ and $2a\ne b$, answering a question of Brakensiek et al.\ \cite{BCGPZ}. When $2a<b$, the lower bound holds even if the only forbidden word is the all-negative word (\Cref{cor:unbalanced}).

\paragraph{Why the logarithmic bounds match.}
For the lower bound, consider again the first pair of \eqref{eq:running}. Stop at the first $q=(2/3)^j/2$ below $\eps/4$. In the final constraint use the repeated literal of marginal $1-q$ in the first two positions and set the other three positions to false. The local distribution is strong except with probability $q$, and the weak constraint fails with probability exactly $h(q)$. Thus either a previous constraint fails with probability at least $\eta/2$ or the last one fails with probability at least $\eta$. Averaging over the $j+1$ choices gives loss $\Omega(1/\log(1/\eps))$. The general argument changes the ratio $2/3$ to a constant depending on the template.

The algorithm also uses a geometric sequence of thresholds. If a variable has SDP marginal sufficiently close to zero or one at the chosen threshold, the algorithm assigns it its more likely value. For the remaining variables it uses a common random hyperplane on the equator. We show that the sum of the expected losses over the thresholds is bounded, so a uniformly chosen threshold has the desired guarantee. Appendix~\ref{sec:implement} gives a deterministic implementation.

\Needspace{8\baselineskip}
\subsection{An extension beyond symmetric predicates}

In \eqref{eq:running} the first pair forces a positive density at a particular small marginal. A ternary version of the second pair tests \emph{every} marginal strictly between zero and $1/2$. This lets us use the actual marginals of a list of strong words on which majority fails, without assuming any symmetry of that pair.

\begin{theorem}[A ternary pair with arbitrary additional predicates]\label{thm:companion}
Let $\Gamma$ be any finite Boolean template containing
\[
                    \cC_*=(\Exact_1^3,\B^3\setminus\Exact_2^3).
\]
For $\fiPcsp(\Gamma)$, if $\maj$ preserves $\Gamma$ then $\gapfun(\eps)=\Theta_\Gamma(\sqrt\eps)$. Otherwise $\gapfun(0^+)>0$. The corresponding algorithmic upper bounds and UG-hardness assertions in \Cref{thm:rates} hold in these two cases as well.
\end{theorem}

The strong words of $\cC_*$ have weight one and the weak predicate forbids precisely weight two. In the example of triples the weak predicate forbids weights zero and three. Here an odd majority of strong words can have weight zero, which is allowed. The alternating threshold of the three distinct strong words has weight two, which is forbidden.

For a nonsymmetric example, take a second pair whose strong words are the incidence vectors of the lines of the projective plane over $\mathbb F_3$ and a singleton outside the plane. Require at least one positive entry on the weak side. Any two lines meet but no point belongs to a majority of the lines. We show in Section~\ref{sec:companion} that $\cC_*$ and this second pair separately have optimal losses of orders $\sqrt\eps$ and $1/\log(1/\eps)$, respectively, whereas their union has constant loss.

\Needspace{10\baselineskip}
\subsection{An application to exact and robust SDP rounding}\label{sec:exact-intro}

For an ordinary CSP, suppose that whenever the basic SDP has value one, there is a satisfying assignment. Then there is a polynomial-time algorithm for satisfying almost all constraints whenever the SDP has value close to one~\cite{TZ,BK}. In other words, a condition on perfect solutions suffices to give an algorithm that tolerates errors. The same implication holds for symmetric Boolean promise CSPs with negations and constants. Indeed, exact SDP decision rules out the perfect gap in part~\textup{(ii)} of the CJZ theorem, so one of the two robust algorithms applies.

BGS conjectured that this implication holds for all promise CSPs~\cite[Conjecture~1.5]{BGS}. The issue is uniformity over instances. For any one instance with no weak solution, exact SDP decision implies that the SDP value is strictly below one. Could the SDP value approach one along a sequence of instances on which every assignment still violates a constant fraction of the weak constraints?

We show that this can happen even for a single nonsymmetric Boolean predicate pair.\footnote{Elahi~\cite[Theorem~1.1]{Elahi} independently proved this separation using a different Boolean predicate pair.} In the notation of \Cref{def:gap}, our example has $\gapfun(0)=0$ and $\gapfun(0^+)\ge1/25$. Our proof uses the smoothness of spherical averages established in Section~\ref{sec:rhc}.

\Needspace{13\baselineskip}
\begin{theorem}[Exact SDP decision and robust satisfiability]\label{thm:main}
There exist an integer $k$ and predicates $P\subseteq Q\subseteq\B^k$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:exact} The basic SDP decides $\Pcsp(P,Q)$. Moreover, there is a deterministic polynomial-time algorithm that finds a weakly satisfying assignment whenever $\sdp_P(\Phi)=1$.
\item\label{it:gap} For every $\eps>0$ there is a finite instance $\Phi$ such that
\[
          \sdp_P(\Phi)\ge 1-\eps
          \qquad\text{and}\qquad
          \val_Q(\Phi)\le \frac{24}{25}.
\]
In fact, the SDP solution has error at most $\eps$ on each constraint.
\end{enumerate}
Both conclusions hold also when negated variables and constants are allowed.
\end{theorem}

The arity is large but independent of $\eps$. To obtain a hardness result we use the reduction of Section~\ref{sec:gap} to replace the promise of high SDP value by the promise of high \emph{integral} strong value.

\Needspace{7\baselineskip}
\begin{corollary}\label{cor:hard}
For the predicate pair in \Cref{thm:main} and every fixed $0<\alpha<1/50$, it is UG-hard to distinguish between the following two cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\val_P(\Phi)\ge 1-\alpha$.
\item $\val_Q(\Phi)\le 49/50$.
\end{enumerate}
\end{corollary}

\Cref{thm:main} is unconditional. Under the Unique Games Conjecture and $\ccP\ne\np$, \Cref{cor:hard} rules out a deterministic polynomial-time robust algorithm and hence refutes the conjecture of BGS. A randomized robust algorithm with an expected guarantee would give $\np=\mathsf{RP}$ under the same hardness of Unique Games, since one can check its output. We state our reductions in terms of Unique Games throughout. For the status of the Unique Games Conjecture see \cite{UG,Mos}.

\Needspace{8\baselineskip}
\paragraph{The role of measurability.}
We construct a configuration on the sphere that admits a two-coloring satisfying every rotated constraint, yet every \emph{measurable} two-coloring violates a constant fraction of the constraints. To see why measurability matters, consider first any finite collection of rotated copies. The vectors themselves give a perfect SDP solution. Our exact rounding algorithm therefore gives a consistent coloring of all the points in these copies. By compactness, there is a coloring that works for every copy at once, with no guarantee of measurability.

Now partition the sphere into finitely many small cells and introduce one variable per cell. Every assignment to the variables induces a measurable coloring, constant on each cell. Thus every assignment violates a constant fraction of the constraints. By taking the cells sufficiently small, we can make the SDP error arbitrarily small.

\paragraph{Exact rounding.}
The strong words satisfy linear identities that must also hold among the vectors of any perfect SDP solution. We use these identities to find a rational solution to a system of linear equations in which every variable is nonzero. Write each coordinate as $3^j a/b$, with neither $a$ nor $b$ divisible by three. We round it to the sign $ab^{-1}\pmod 3$. The weak predicate is chosen so that this rounding satisfies every constraint.

\Needspace{5\baselineskip}
\paragraph{Why measurable colorings fail.}
Our configuration consists of two families of Boolean cubes. To satisfy a constraint, the colors on these cubes must agree with linear forms modulo three wherever the forms are nonzero. The forms for both families must come from a single nonzero matrix. We show that for \emph{any} measurable coloring, its restriction to a randomly rotated cube has small Fourier coefficients of degrees one through three with high probability. Equivalently, the color has small correlation with each product of one, two or three input signs.

With these correlations small, the colors on the cubes shared by two satisfied constraints determine a unique matrix. Passing from one constraint to the next then forces a sign reversal on many entries. If the probability of a violation were below $1/20$, the two constraints would then force points of inner product $1/8$ to disagree in color too often. Indeed, among $32$ points having all pairwise inner products $1/8$, at most $16^2$ pairs can have different colors. Averaging over rotations gives an upper bound of $16/31$, whereas the two constraints would give at least $11/20$.

How do we bound these correlations when the full configuration is linearly dependent? Expanding a high moment of a Fourier coefficient introduces only a fixed number of independent random vertices of the cube. Their Gram matrix is close to the identity with high probability. The smoothness estimate used to prove \Cref{thm:rhc} thus applies, and the Fourier signs cancel the low-order terms in the Taylor expansion (\Cref{lem:moment}). This gives a violation probability of at least $1/20$ on the sphere (\Cref{thm:sphere}) and at least $1/25$ after passing to a finite instance.

The strong predicate is nonsymmetric, yet the pair admits a symmetric polymorphism in every odd arity, i.e., one unchanged by permuting its inputs. In Appendix~\ref{sec:pol} we describe all of them and show that the affine integer program alone solves the exact problem. Peng and Wu \cite{PW} have announced a general result for Boolean templates decided by the basic SDP, using both linear and affine integer programming.

\paragraph{Organization.}
Sections~\ref{sec:prelims}--\ref{sec:transfer} develop the SDP and analytic tools. The classification in Sections~\ref{sec:joint}--\ref{sec:rates} uses \Cref{thm:rhc} and \Cref{cor:pairupper}. The separation in Sections~\ref{sec:linear}--\ref{sec:soundness} uses \Cref{lem:smooth} and can be read independently of the classification. The appendices give further Boolean applications, analyze the polymorphisms of our example, extend the analytic argument to finite domains and describe the implementation of the rounding algorithms.

\Needspace{7\baselineskip}
\section{The basic SDP and integrality gaps}\label{sec:prelims}

We follow Definitions~\ref{def:template}--\ref{def:gap}, fixing the template and giving instances by lists of constraints. In weighted instances all fractions use the constraint weights, which are positive and sum to one after discarding zero weights.

Write $[k]=\{1,\ldots,k\}$, $\ones_E$ for an indicator, $\ones$ for the all-ones vector, $e_i$ for a coordinate vector and $I_d$ for the identity matrix of order $d$. We use $\conv$ for convex hull and $\intr$ for ambient interior. The support $\supp\lambda$ of a finite distribution is the set of points of positive mass. A bit $X$ represents the sign $2X-1$, so a marginal $q$ corresponds to mean $2q-1$. The support of a bit word is its set of one positions.

\begin{definition}[Literal substitution]\label{def:literal}
A literal substitution in a pair $(P,Q)$ of arity $k$ is a map $L:\B^s\to\B^k$ whose coordinates are permitted literals on $s$ variables. The resulting pair is $(L^{-1}(P),L^{-1}(Q))$. Substituting a constant for an argument is called \emph{pinning} it.
\end{definition}

For instance, substituting $(x,x,y,z,w)$ into $\Exact_2^5$ forces all of $y,z,w$ to be negative if $x$ is positive and exactly two to be positive otherwise. Folded idempotent polymorphisms preserve all literal substitutions, since they commute with taking literals. Any constraint of the new type expands to one of the old type.

\subsection{Local distributions and their vector representation}

A global assignment distribution induces local distributions with a useful consistency property. View the signs as unit vectors in $L^2$ and the constant function one as the reference vector. Their inner products give the first and second moments. The SDP keeps these shared vectors while allowing separate local distributions.

\begin{samepage}
\begin{definition}[Basic SDP and basic LP]\label{def:sdp}
A feasible solution of the basic SDP consists of unit vectors $v_0$ and $(v_i)_{i\in V}$ in a common real Euclidean space and, for each constraint $C$, a distribution $\lambda_C$ on assignments to its distinct variables. The vector of a negated variable is $-v_i$, and the vectors of the constants $\pm1$ are $\pm v_0$. For a constraint of arity $k$, let $v_{C,s}$ denote the vector of its $s$th literal and let $W\in\B^k$ be its tuple of literal values under $\lambda_C$. Require
\begin{equation}
  \E W_s=\ip{v_{C,s}}{v_0},\qquad
  \E W_s W_t=\ip{v_{C,s}}{v_{C,t}}\qquad (s,t\in[k]).
  \label{eq:sdp}
\end{equation}
If $C$ uses the pair $(P_j,Q_j)$, its \emph{local strong error} is $\Pr[W\notin P_j]$. The SDP error of the solution is the average local strong error. Its value is one minus this error, and $\sdp_P(\Phi)$ is the maximum value over all feasible solutions. An instance with no constraints has SDP error zero. A solution is \emph{perfect} if its error is zero. The basic linear programming relaxation (LP) uses the same local distributions and objective. It requires only that the marginal of each variable be the same in all constraints containing it.
\end{definition}
\end{samepage}

The distributions can give mass to words outside the strong predicate. This matters in comparing perfect solutions to those with small error. A literal substitution preserves local error exactly when we expand a constraint, since $W\in L^{-1}(P)$ precisely when $L(W)\in P$. The moment equations for the expanded tuple follow from \eqref{eq:sdp} by taking signed copies of vectors and the reference vector.

Only the Gram matrix of the $|V|+1$ vectors matters. The feasible set of Gram matrices and local probability tables is compact, so an optimum is attained. In particular there is no issue of taking a limit of SDP solutions on a fixed instance.

\subsection{Coloring the sphere}

Fix a reference unit vector $v_0$. We call the unit sphere in $v_0^\perp$ the \emph{equator} and $\pm v_0$ the \emph{poles}. When we speak of the dimension of $v_0^\perp$ we mean its dimension as a vector space.

\begin{definition}[SDP configurations and colorings]\label{def:color}
An ordered tuple $u_1,\ldots,u_k$ of unit vectors is a \emph{$P$-configuration} if some distribution supported on $P$ satisfies \eqref{eq:sdp} with $v_{C,s}=u_s$. A coloring is a function $f$ from the unit sphere to $\B$. It \emph{respects} the configuration for $(P,Q)$ if $(f(u_1),\ldots,f(u_k))\in Q$. It is \emph{folded} if $f(-u)=-f(u)$ and \emph{idempotent} if $f(\pm v_0)=\pm1$.
\end{definition}

For $\fiPcsp(\Gamma)$, the basic SDP decides the problem if and only if in every dimension there is one folded idempotent coloring respecting every $P_j$-configuration for its pair $(P_j,Q_j)$ \cite[Lemma~5.6]{BGS}. No measurability assumption is made here.

Indeed, such a coloring rounds any perfect solution by assigning $f(v_i)$ to variable $i$. Conversely, take a finite collection of configurations. Introduce one variable for each antipodal pair of points that occurs, using opposite literals for its two points and constants at the poles. The points themselves give a perfect SDP solution. Inner product $1$ or $-1$ forces equality or opposition of the local signs almost surely, so these identifications are consistent. By \eqref{eq:decide} the finite collection can be colored. Each requirement is a closed condition on finitely many coordinates of the compact product $\B^{\sph^{n-1}}$. The finite intersection property gives the desired coloring.

To discuss probabilities of violations we will usually require the coloring to be Borel. This extra requirement is essential. A limit obtained by compactness in the space of all colorings need not be measurable. In Section~\ref{sec:construction} we will give a configuration for which this difference alone changes the answer to the coloring question.

\subsection{From integrality gaps to hardness}\label{sec:gap}

\begin{definition}[Unique Games hardness]\label{def:ug}
In a Unique Games instance the variables take labels in a common finite alphabet. Each constraint on two variables specifies a permutation of the alphabet and requires that the second label be the image of the first. The value is the maximum fraction of constraints satisfied. A promise problem is \emph{UG-hard} if, for some $0<\delta<1/2$, the problem of distinguishing value at least $1-\delta$ from value at most $\delta$ reduces to it in polynomial time, for every fixed alphabet size. The Unique Games Conjecture asserts that for every such $\delta$ this distinction is NP-hard for some fixed alphabet size \cite{Khot}.
\end{definition}

We use Raghavendra's theorem \cite{Rag,RagTh} to turn a gap between an SDP solution and all assignments into hardness. There is a small issue in applying it to a promise problem. The theorem uses the same payoff in the completeness and soundness cases, whereas we need high strong value in one case and low weak value in the other. Giving a small weight $\theta$ to strong satisfaction and the remaining weight to weak satisfaction accomplishes both. We record the dependence on $\theta$ because the weak loss in Section~\ref{sec:rates} can itself tend to zero.

\begin{lemma}[From SDP gaps to promise gaps]\label{lem:trade}
Suppose a finite instance has SDP error at most $\xi$ and weak loss at least $g$ under every assignment. Let $0<\theta<1$ be rational and let $\delta>0$. Put
\[
               a=\frac{\xi+\delta}{\theta},\qquad
               b=\frac{g-\theta-\delta}{1-\theta}.
\]
If $a<b$, it is UG-hard to distinguish $\val_P\ge1-a$ from $\val_Q\le1-b$ under the same convention on literals.
\end{lemma}

\begin{proof}
For a fixed finite family of payoffs in $[0,1]$, a finite instance of local consistency SDP payoff at least $c$ and integral optimum at most $s$ gives UG-hardness of distinguishing integral optimum at least $c-\eta$ from optimum at most $s+\eta$, for any $\eta>0$ with $c-s>2\eta$ \cite[Theorem~7.9]{RagTh}. Use the payoffs
\[
                  A_j=\theta\ones_{P_j}+(1-\theta)\ones_{Q_j}.
\]
Include the permitted literal substitutions, identifying repeated variables and padding with unused arguments to a common arity \cite[Remark~5.3]{BGS}. Each resulting payoff on an ordered scope can be read back as a constraint with the prescribed literals.

For clarity, the label vector for value $b'$ of variable $i$ is $(v_0+b'v_i)/2$. The two label vectors are orthogonal and sum to $v_0$. The inner product of two label vectors in a constraint is
\[
       \tfrac14\big(1+b'\ip{v_i}{v_0}+c'\ip{v_j}{v_0}+b'c'\ip{v_i}{v_j}\big)
                       =\Pr[W_i=b',W_j=c'],
\]
where $W_i,W_j$ are the local variable values. One can give any dummy positions fresh independent unbiased bits and fresh orthogonal vectors. Thus the same local laws give a feasible solution of the required relaxation.

Since $\ones_{P_j}\le A_j\le\ones_{Q_j}$, the SDP payoff is at least $1-\xi$ and the integral optimum is at most $1-g$. We have $\xi+\delta<\theta<g-\delta$ since $0<a<b\le1$. If necessary, approximate the weights of the fixed gap instance on the same support by rational weights within $\delta/4$ in $\ell^1$. This changes each payoff by at most $\delta/4$. Apply the reduction with $\eta=\delta/4$, giving final payoff thresholds $1-\xi-\delta/2$ and $1-g+\delta/2$. Now $1-A_j\ge\theta(1-\ones_{P_j})$ and $A_j\ge(1-\theta)\ones_{Q_j}$. In the first case the strong error is at most $(\xi+\delta/2)/\theta$, and in the second the weak loss is at least $(g-\theta-\delta/2)/(1-\theta)$. To remove weights on $N$ constraints, round down to multiples of $1/L$ and distribute the remaining units so the weights sum to one. The $\ell^1$ change is at most $2N/L$. Taking $L$ a sufficiently large constant multiple of $N$ and repeating constraints preserves both required bounds.
\end{proof}

\begin{lemma}[Constant weak loss]\label{lem:hard}
Fix a finite template and one of the three conventions for literals. Suppose that for every $\zeta>0$ there is a finite instance with
\[
                   \sdp_P\ge1-\zeta,\qquad \val_Q\le1-\gamma+\zeta
\]
for some fixed $\gamma>0$. For any fixed $\alpha,\beta>0$ with $\alpha+\beta<\gamma$, it is UG-hard to distinguish $\val_P\ge1-\alpha$ from $\val_Q\le1-\gamma+\beta$ under the same convention.
\end{lemma}
\begin{proof}
In \Cref{lem:trade} take $\theta<\beta/4$ and $\xi=\delta=\zeta<\min\{\theta\alpha/4,\beta/8\}$ with $g=\gamma-\zeta$. Then $a<\alpha$ and $b>\gamma-\beta$.
\end{proof}

A robust algorithm with $g(\alpha)<\gamma-\beta$ on instances of strong error at most $\alpha$ would solve the gap by checking the weak value of its output. If the guarantee is in expectation, take $g(\alpha)<(\gamma-\beta)/2$. Markov's inequality gives success probability greater than $1/2$ in the first case, and the check never succeeds in the second.

\section{Reverse hypercontractivity for spherical configurations}\label{sec:rhc}

\Cref{thm:rhc} concerns a tuple whose inner products are fixed. For normalized Gaussian vectors the inner products fluctuate around these values. The event that all inner products agree exactly with their prescribed values has probability one in the first model and zero in the second, so a bound on total variation distance would be useless. Our events, however, ask that the $i$th point lie in a prescribed set $A_i$. It is this product structure that lets us compare the two probabilities.

\begin{definition}[Spherical average]\label{def:average}
Fix $k$ and real functions $f_1,\ldots,f_k\in L^k(\sigma_n)$. For a correlation matrix $G$ realizable in $\R^n$ put
\begin{equation}
           \orb(G)=\E_{U\in\OO(n)}\prod_{i=1}^k f_i(Uz_i),
                \qquad \ip{z_i}{z_j}=G_{ij}.
           \label{eq:orb}
\end{equation}
The expectation is over Haar uniform $U$. We suppress the functions in the notation for $\orb$.
\end{definition}

By \Cref{def:copy}, the average is independent of the realization. Each marginal is $\sigma_n$, so we may use Borel versions of the functions, and H\"older's inequality gives $|\orb(G)|\le\prod_i\norm{f_i}_k$. We always use the full orthogonal group, including when $n=k$.

We will show that $\orb(G)$ varies smoothly with $G$ even for indicators of arbitrary measurable sets. Two derivatives suffice for the comparison with Gaussians. We prove the estimate for any fixed number of derivatives because we will need a higher order expansion for the singular configuration in Section~\ref{sec:soundness}.

\subsection{A smoothness bound uniform in the functions}

We view the positive definite correlation matrices as an open subset of $\R^D$, where $D=\binom{k}{2}$ and the coordinates are the off-diagonal entries above the diagonal. A change of one coordinate changes the corresponding symmetric entry as well. For a multi-index $\alpha$ let $\partial^\alpha$ denote the corresponding iterated partial derivative, of total order $|\alpha|$.

\begin{lemma}[Smoothness of spherical averages]\label{lem:smooth}
Let $K$ be a compact subset of the positive definite correlation matrices and let $r\ge1$ be fixed. For all sufficiently large $n$ and bounded Borel functions $f_i$, the function $\orb$ is $r$ times continuously differentiable in a neighborhood of $K$, and
\[
                 \sup_{G\in K} |\partial^\alpha\orb(G)|
                      \le C_{K,r}\prod_{i=1}^k\norm{f_i}_k
                      \qquad (|\alpha|\le r).
\]
\end{lemma}

The bound holds even when the $f_i$ vary with $n$ and are indicators of arbitrary Borel sets. We first bound derivatives in just one entry. The reason this is feasible is that varying a single inner product leaves the joint distribution of the other $k-2$ points unchanged.

\paragraph{Averaging over pairs.}
Let $(u_1,u_2)$ be uniform on pairs of unit vectors in $\R^d$ with $\ip{u_1}{u_2}=t$, and let $K_t g(u)=\E[g(u_2)\mid u_1=u]$. This operator averages over the subsphere at inner product $t$ with $u$. It is a self-adjoint contraction on $L^2(\sigma_d)$ by symmetry of the pair and Jensen's inequality.

\begin{lemma}[Derivatives of the two-point average]\label{lem:pair}
For $0<\rho<1$ and a positive integer $s$, if $d\ge 2s+4$, then for $g_1,g_2\in L^2(\sigma_d)$ and $0\le j\le s$,
\[
       \sup_{|t|\le\rho}\left|\frac{d^j}{dt^j}\ip{g_1}{K_t g_2}\right|
                 \le C_{\rho,s}\norm{g_1}_2\norm{g_2}_2 .
\]
\end{lemma}

\begin{proof}
We recall the short proof of the spherical averaging formula \cite[Lemma~2.1]{GL}.

Let $V_\ell$ be the space of restrictions of polynomials of degree at most $\ell$ to the sphere and put $\cH_\ell=V_\ell\ominus V_{\ell-1}$, with $V_{-1}=\{0\}$. The operator $K_t$ acts on $\cH_\ell$ by the scalar
\begin{equation}
            P_{\ell,d}(t)=\E\left[(t+\mathrm i\sqrt{1-t^2}\,W)^\ell\right],
            \label{eq:gegen}
\end{equation}
where $W$ is the first coordinate of a uniform point on $\sph^{d-2}$. To verify this, apply $K_t$ to $x\mapsto\ip{a}{x}^\ell$ at a point $u$. Writing $q=\ip{a}{u}$, we obtain
\[
        \E\left[\big(tq+\sqrt{1-t^2}\sqrt{\norm{a}^2-q^2}\,W\big)^\ell\right].
\]
Only even powers of $W$ survive. The result is a polynomial in $q$ of degree at most $\ell$ with coefficient of $q^\ell$ given by \eqref{eq:gegen}. Since powers of linear forms span the homogeneous polynomials, $K_t$ preserves $V_\ell$ and acts by $P_{\ell,d}(t)$ modulo $V_{\ell-1}$. Self-adjointness gives the assertion on $\cH_\ell$.

Polynomials are dense in $L^2(\sigma_d)$. Denote the orthogonal projections of $g_i$ onto $\cH_\ell$ by $g_{i,\ell}$. Then
\[
    \ip{g_1}{K_tg_2}
          =\sum_{\ell\ge0} P_{\ell,d}(t)\ip{g_{1,\ell}}{g_{2,\ell}},
    \qquad
    \sum_{\ell\ge0}|\ip{g_{1,\ell}}{g_{2,\ell}}|\le\norm{g_1}_2\norm{g_2}_2 .
\]
Thus it suffices to bound the derivatives of the eigenvalues uniformly in $\ell$ and $d$.

Put $z=t+\mathrm i\sqrt{1-t^2}\,W$. On $[-\rho,\rho]$ all its derivatives through order $s$ are bounded in terms of $\rho,s$, and $1-|z|^2=(1-t^2)(1-W^2)$. For $\ell\ge s$ each derivative of $z^\ell$ through order $s$ has magnitude at most
\[
                    C_{\rho,s}\ell^s|z|^{\ell-s}
                         \le C'_{\rho,s}(1-W^2)^{-s}.
\]
The second inequality follows by maximizing over $\ell$, using $a^j\le\exp(-j(1-a))$ for $0\le a\le1$. The remaining degrees are bounded directly. Since $W^2$ has the beta distribution with parameters $1/2$ and $(d-2)/2$, the expectation of $(1-W^2)^{-s}$ is bounded uniformly for $d\ge2s+4$. Indeed, integrating against the density gives the product $\prod_{j=1}^s (d-1-2j)/(d-2-2j)$. This justifies differentiation in \eqref{eq:gegen} and then termwise differentiation in the absolutely summable series.
\end{proof}

\paragraph{Varying a single inner product.}
\begin{proof}[Proof of \Cref{lem:smooth}]
Normalize each $\norm{f_i}_k=1$, the case of zero norm being immediate. It suffices by compactness to work in closed boxes contained in the positive definite region, with room to shrink each box. We will bound pure derivatives through an arbitrary fixed order $s$. Consider varying $G_{12}$ and fixing all other entries.

First expose $X_3,\ldots,X_k$. Their law is the same throughout this variation. Let $W$ be their span and write
\[
                    X_i=b_i+s_i u_i,\quad i=1,2 ,
\]
where $b_i$ is the projection onto $W$, $s_i>0$, and $u_i$ is a unit vector in $W^\perp$. When $k=2$ take $W=\{0\}$. The vectors $b_i$ and the numbers $s_i$ are determined by the exposed vectors and the fixed entries of $G$. In dimension $d=n-k+2$ the residual directions $(u_1,u_2)$ form a uniform pair at inner product
\[
                         t=\frac{G_{12}-\ip{b_1}{b_2}}{s_1s_2}.
\]
This follows from invariance under orthogonal maps fixing $W$ pointwise. The Gram matrix of the two residual vectors $s_i u_i$ is a positive definite Schur complement. Hence throughout the box, $s_1s_2$ is bounded away from zero and $|t|\le\rho<1$ by compactness. In particular, $t$ is affine in $G_{12}$ with bounded slope.

Define $g_i(u)=f_i(b_i+s_i u)$ for $i=1,2$. The conditional expectation of the first two factors of \eqref{eq:orb} is $\ip{g_1}{K_t g_2}$. By \Cref{lem:pair}, each derivative with respect to $G_{12}$ up to order $s$ is at most a constant times $\norm{g_1}_2\norm{g_2}_2$ in absolute value. Conditional Jensen and uniformity of the marginal give
\[
          \E\norm{g_i}_2^k\le\E|f_i(X_i)|^k=1.
\]
Thus H\"older with $k$ equal exponents gives
\[
      \E\left[\norm{g_1}_2\norm{g_2}_2\prod_{j=3}^k |f_j(X_j)|\right]\le1.
\]
We can differentiate under this expectation and obtain the desired pure derivative bounds for every entry.

\paragraph{Passing to mixed derivatives.}
For completeness, the following elementary argument explains why high order pure derivative bounds suffice. Take $s>D+r$. Multiply $\orb$ by a fixed smooth cutoff equal to one on a smaller box and supported in the interior of the original box. After rescaling coordinates, extend the product periodically to a function $B$ on $[0,1]^D$. The pure first derivative bounds give joint continuity by changing one coordinate at a time. All pure derivatives of $B$ through order $s$ are bounded uniformly in $n$ and in the normalized functions.

For $a\in\Z^D$ let $\widehat B(a)=\int B(x)e^{-2\pi\mathrm i\,a\cdot x}\,dx$. If $a\ne0$, integrate by parts $s$ times in a coordinate where $|a_j|=\norm a_\infty$. It follows that
\[
                        |\widehat B(a)|\le C(1+\norm a_\infty)^{-s}.
\]
The series remains absolutely and uniformly convergent after any $r$ differentiations, since $\sum_a(1+\norm a_\infty)^{r-s}<\infty$. By uniqueness of Fourier coefficients the original series represents $B$. This proves the required continuous differentiability and the uniform bounds on the smaller box.
\end{proof}

\subsection{Comparison with normalized Gaussians}

Normalizing the Gaussian columns gives a random spherical configuration. Its Gram matrix fluctuates on the scale $n^{-1/2}$. To obtain an error of order $1/n$, we expand the average as a function of the empirical second moment matrix \emph{before} normalizing. The linear term then has mean zero.

\begin{proposition}[Gaussian comparison]\label{prop:compare}
Let $Z$ be an $n\times k$ matrix with independent rows of law $N(0,G)$, where $G$ is positive definite with diagonal one. Denote its columns by $Z_1,\ldots,Z_k$. For real $f_i\in L^k(\sigma_n)$ and $n\ge k$,
\[
         \left|\orb(G)-\E\prod_i f_i\left(\frac{Z_i}{\norm{Z_i}}\right)\right|
                     \le\frac{C_G}{n}\prod_i\norm{f_i}_k .
\]
\end{proposition}

\begin{proof}
First take bounded functions with $\norm{f_i}_k=1$. Write $S=Z^\top Z/n$ and let $H=\operatorname{corr}(S)$, where $\operatorname{corr}(S)_{ij}=S_{ij}/\sqrt{S_{ii}S_{jj}}$. The Gram matrix of the normalized columns is $H$. Multiplying $Z$ on the left by an independent Haar orthogonal matrix preserves its law. Conditioning first on $Z$, we conclude that the expectation in the statement equals $\E\orb(H)$.

Near $G$ the normalization $S\mapsto\operatorname{corr}(S)$ is smooth. Apply \Cref{lem:smooth} with $r=2$ on a compact neighborhood of $G$ in correlation matrices. Taylor's theorem gives a linear functional $L_n$ of bounded norm such that
\begin{equation}
                 \orb(H)=\orb(G)+L_n(S-G)+O_G(\norm{S-G}_{\rm F}^2),
                 \label{eq:taylor}
\end{equation}
where $\norm{A}_{\rm F}^2=\sum_{ij} A_{ij}^2$. The estimate holds also outside a fixed neighborhood, by increasing the constant, since $|\orb|\le1$ there and $\norm{S-G}_{\rm F}$ is bounded below. The linear term has expectation zero. The Gaussian fourth moment identity gives
\[
           \E S=G,\qquad
           \E\norm{S-G}_{\rm F}^2=\frac1n\sum_{i,j}(1+G_{ij}^2).
\]
This proves the assertion for sufficiently large $n$. In the remaining dimensions increase the constant using H\"older. Homogeneity and truncation in $L^k$, using H\"older on each telescoping difference of products, give the general case.
\end{proof}

\subsection{The exponents and the error term}

It remains to bound the Gaussian average. The matrix inequality in \eqref{eq:exponents} is precisely what makes the derivative in the following interpolation nonnegative. We include the argument so that both the range of exponents and the role of positive definiteness are explicit.

\begin{lemma}[Chen, Dafnis and Paouris {\cite[Theorem~1(ii)]{CDP}}]\label{lem:gauss}
Let $Z_1,\ldots,Z_k$ be as in \Cref{prop:compare}. If \eqref{eq:exponents} holds, then for nonnegative bounded Borel functions $h_i:\R^n\to\R$,
\[
                   \E\prod_i h_i(Z_i)\ge
                   \prod_i\big(\E h_i(Z_i)^{p_i}\big)^{1/p_i}.
\]
\end{lemma}

\begin{proof}
First suppose the $h_i$ are smooth, bounded away from zero, and bounded with bounded derivatives. For a standard normal $Y$ in $\R^n$ define
\[
      u_i(t,x)=\big(\E h_i(x+\sqrt{1-t}\,Y)^{p_i}\big)^{1/p_i},
      \qquad 0\le t\le1 .
\]
Since $u_i^{p_i}$ satisfies the backward heat equation, differentiation gives
\[
              \left(\partial_t+\tfrac12\Delta\right)u_i
                =\frac{1-p_i}{2u_i}\norm{\nabla u_i}^2 .
\]
Consider $H(t)=\E\prod_i u_i(t,\sqrt t\,Z_i)$. Gaussian integration by parts differentiates the expectation of a function of $\sqrt t\,Z$ by applying the operator $\tfrac12\sum_{i,j}G_{ij}\sum_a \partial_{x_{i,a}}\partial_{x_{j,a}}$ in addition to its explicit time derivative. The diagonal terms combine with the preceding identity to give
\[
        H'(t)=\frac12\E\left[
          \Big(\prod_i u_i\Big)
          \sum_{i,j}(G_{ij}-p_i\ones_{\{i=j\}})
                    \ip{\nabla\log u_i}{\nabla\log u_j}\right]\ge0 ,
\]
where each function is evaluated at $(t,\sqrt t\,Z_i)$. The inequality follows by applying \eqref{eq:exponents} separately to each component of the gradients. Comparing $H(1)$ to $H(0)$ proves the lemma. Approximation by uniformly bounded smooth functions converging almost everywhere, with an added positive constant tending to zero, gives the result by dominated convergence.
\end{proof}

\begin{proof}[Proof of \Cref{thm:rhc}]
Apply \Cref{lem:gauss} to the radial extensions $h_i(z)=f_i(z/\norm z)$ of bounded $f_i$, defining their values at zero arbitrarily. Each $Z_i/\norm{Z_i}$ is uniform on the sphere. \Cref{prop:compare} proves \eqref{eq:rhc}, and increasing truncations give the result for nonnegative $L^k$ functions.

To see necessity, fix $a\in\R^k$ and $M>0$, and use
\[
                     f_i(x)=\min\{M,\exp(a_i\sqrt n\,x_1)\}.
\]
By \Cref{prop:compare} and the law of large numbers for the column lengths, the joint limit for these tests as $n\to\infty$ is given by the corresponding truncated exponentials of a single row of $Z$. The same assertion for marginal moments follows from uniformity of each direction. Any uniform error of order $o_n(1)M^k$ vanishes in this limit. Now let $M\to\infty$ and use the Gaussian moment generating function. We obtain
\[
                 \exp(a^\top G a/2)\ \ge\ \exp\Big(\tfrac12\sum_i p_i a_i^2\Big)
                        \qquad\text{for every }a\in\R^k .
\]
This is precisely \eqref{eq:exponents}. Taking all $p_i$ equal gives the last assertion.
\end{proof}

\begin{remark}[Sharpness for color classes]\label{rem:error}
For each fixed $G$, the power $1/\lambda$ of the product of the measures in the abstract is optimal, even for distinct prescribed colors. Let $v$ be a unit eigenvector of $G$ with eigenvalue $\lambda=\lambda_{\min}(G)$. For large $t$ the intervals $I_i=[tv_i+2i,tv_i+2i+1]$ are pairwise disjoint. The offsets separate equal coordinates of $v$, and distinct coordinates give intervals whose distance tends to infinity. Give the sets $A_i=\{x\in\sph^{n-1}:\sqrt n\,x_1\in I_i\}$ distinct colors and use one more color for the remaining points. For fixed $t$, as $n\to\infty$ the vector of scaled first coordinates of a uniform copy converges in distribution to $Y\sim N(0,G)$, since the first row of a Haar orthogonal matrix has the law of a standard Gaussian vector divided by its norm. The boundary of the box has Gaussian measure zero, so the joint and marginal probabilities converge. Letting $t\to\infty$ after taking this limit gives
\[
  \log\prod_i\Pr[Y_i\in I_i]=-\frac{t^2}{2}+O_G(t),\qquad
  \log\Pr[Y_i\in I_i\text{ for all }i]=-\frac{t^2}{2\lambda}+O_G(t).
\]
Indeed, throughout the box $\prod_i I_i$ we have $y=tv+O_G(1)$ and hence $y^\top G^{-1}y=t^2/\lambda+O_G(t)$. For any $a<1/\lambda$ the joint probability is therefore smaller than $(\prod_i\Pr[Y_i\in I_i])^a$ for some fixed $t$. Taking $n\to\infty$ at that $t$ rules out a spherical lower bound with exponent $a$ and any uniform additive error tending to zero.

The order $1/n$ of the error is necessary in general. Take $G=I_2$, $p_1=p_2=1$ and $A=\{x:x_1x_2\ge0\}$. Given the first point $X$, the second $Y$ is the direction of a standard Gaussian projected onto $X^\perp$. Its first two signs are those of a Gaussian pair of correlation
\[
                     r=-X_1X_2/\sqrt{(1-X_1^2)(1-X_2^2)}.
\]
The expected sign product of such a pair is $2\arcsin(r)/\pi$, since the Gaussian direction in the plane is uniform and the two defining halfspaces have normal vectors at angle $\arccos r$. Multiplying by $\sgn(X_1X_2)$ gives at most $-2|X_1X_2|/\pi$. Averaging in polar coordinates gives $\E|X_1X_2|=2/(\pi n)$. Since both indicators have mean $1/2$, it follows that $\Pr[X,Y\in A]\le1/4-1/(\pi^2 n)$.
\end{remark}

\subsection{An upper bound for two points}

In the proof of the dichotomy we will need to control the probability of two positive colors from above. When both sets have small density $\eta$, the trivial bound $\eta$ is insufficient. We need the intersection to have probability $o(\eta)$, up to an error vanishing with dimension. This is why the exponent of the product in the following estimate must be strictly greater than $1/2$.

\begin{corollary}[Two-point upper bound]\label{cor:pairupper}
Fix $0<\rho_*<1$. Let $(X,Y)$ be a uniform pair of unit vectors in $\R^n$ at inner product $\rho$, where $|\rho|\le\rho_*$. For measurable sets $A,B$ of spherical measures $x,y$,
\[
                \Pr[X\in A,\ Y\in B]\le (xy)^{1/(1+\rho_*)}+O_{\rho_*}(1/n).
\]
\end{corollary}
\begin{proof}
Apply \Cref{prop:compare} to the two indicators. The constant can be taken uniform in this range. Indeed in \eqref{eq:taylor} one can use the same neighborhood radius and bound on the derivatives for all $|\rho|\le\rho_*$, by compactness and \Cref{lem:smooth}. The Gaussian fourth moments are bounded uniformly as well. The covariance of the two Gaussian columns is at most $(1+\rho_*)I$. The Gaussian upper H\"older inequality \cite[Theorem~1(i)]{CDP} applied to the radial extensions of the indicators gives the asserted main term.
\end{proof}

\section{From spherical probabilities to finite instances}\label{sec:transfer}

The sphere gives a continuum of possible variables. A finite instance can only distinguish finitely many regions of the sphere. Replacing each region by a representative preserves the lower bound on weak loss, since any assignment colors each region by a single sign. The difficulty is on the SDP side. Even a small change in one inner product can make it impossible to realize the new moments by a distribution supported on the strong predicate.

\begin{definition}[Orbit test]\label{def:orbit}
Fix a reference unit vector $v_0$ and a pair $(P_j,Q_j)$. An orbit test specifies a distribution on words of length $k_j$ and unit vectors $u_1,\ldots,u_{k_j}$ realizing its moments as in \eqref{eq:sdp}. Its strong error is the mass outside $P_j$. The test is \emph{perfect} when this error is zero. Choose a Haar uniform orthogonal map $U$ fixing $v_0$. A coloring $f$ fails the test if
\[
                   (f(Uu_1),\ldots,f(Uu_{k_j}))\notin Q_j .
\]
The orbit of an argument vector $u_i$ is the set of all its possible images under these maps.
\end{definition}

The distribution on words serves only to specify the moments and the strong error. Once the vectors have been fixed, the only randomness in the weak test is the common rotation $U$.

A finite list of tests may use several pairs and several arities. All tests use a common sphere, reference vector and coloring. To repair the moments after discretization we mix a little of the uniform law into each local distribution. This gives us room to adjust the first and second moments independently.

\begin{lemma}[Discretization]\label{lem:finite}
Consider a finite distribution on orbit tests, each of strong error at most $\xi$. Suppose that every Borel coloring of the union of the orbits of the argument vectors has probability at least $\gamma$ of failing the random test. In the folded case include the negative orbits and require this only for folded colorings. In the folded idempotent case also require the prescribed colors at the two poles $\pm v_0$.

In the ordinary case assume that distinct positions in a test use distinct vectors. In the folded cases we may identify equal and opposite vectors within each test by literal substitutions. In the folded idempotent case we may also substitute the poles by constants. Then for every $\eps,\eta>0$ there is a finite instance under the same convention with SDP error at most $\xi+\eps$ on each constraint and weak value at most $1-\gamma+\eta$.
\end{lemma}

\begin{proof}
Equal or opposite vectors force equality or opposition almost surely in the local law, by the second moment equation. Likewise a pole determines a constant by the first moment equation. Make the indicated substitutions first. For each test $a$ we are left with a law $\lambda_a$ on a list of $k$ free signs, with vectors $u^a_1,\ldots,u^a_k$. Here $k$ may depend on $a$. We keep track of how to recover every original argument from this list. If no free signs remain, use the constant constraint itself.

It suffices to consider $0<\eps<1$. Partition the union of the remaining orbits into finitely many Borel cells of diameter at most $h$. In the folded cases take the cells in antipodal pairs and use a single variable per pair, with opposite literals for paired cells. Such a partition can be obtained by partitioning the Borel half of the sphere selected by the sign of the first nonzero coordinate, and reflecting its cells. Choose representatives $r_C$ in the cells, with opposite representatives for paired cells. Take $h$ smaller than the minimum distance between distinct free entries of any one test, and in the folded cases also between one entry and the negative of another. These distances are unchanged by the rotations. The free positions then use distinct underlying variables.

The random tuple specifies a distribution on ordered tuples of cells and hence on constraints. Restore the original arguments by the substitutions above. Every assignment gives a Borel coloring with the required symmetries, so its expected weak loss is at least $\gamma$. We use one partition for all positions and all choices of $a$. In particular two tests cannot give different colors to the same point.

It remains to exhibit the local distributions for an SDP solution. For each underlying variable take a fresh unit vector, orthogonal to the original space and to the others. Denote its signed copy for cell $C$ by $e_C$, with $e_{-C}=-e_C$ in the folded case. Take a further fresh direction $e_*$ and assign vectors
\[
            V_C=\sqrt{1-\eps}\,r_C+\sqrt{\eps}\,e_C,\qquad
            V_0=\sqrt{1-\eps}\,v_0+\sqrt{\eps}\,e_* .
\]
All are unit vectors and they have the required behavior under negation. Condition on $a$ and a positive-weight tuple of cells $(C_1,\ldots,C_k)$. For $i<j$ and each $i$ set
\[
\begin{split}
      \Delta_{ij}&=(1-\eps)\big(\ip{r_{C_i}}{r_{C_j}}-\ip{u^a_i}{u^a_j}\big),\\
      \Delta_i&=(1-\eps)\big(\ip{r_{C_i}}{v_0}-\ip{u^a_i}{v_0}\big).
\end{split}
\]
The tuple has a realization by a rotation fixing $v_0$, so $|\Delta_{ij}|\le2h$ and $|\Delta_i|\le h$. Use the following law on the tuple of literals.
\begin{equation}
 (1-\eps)\lambda_a(w)+2^{-k}\left(\eps+\sum_i\Delta_i w_i+
                                     \sum_{i<j}\Delta_{ij}w_iw_j\right).
 \label{eq:repair}
\end{equation}
For the largest arity under consideration take $h$ so small that $kh+2\binom{k}{2}h<\eps$. The second summand is then nonnegative. Orthogonality of Boolean characters gives this summand mass $\eps$, first moments $\Delta_i$ and mixed second moments $\Delta_{ij}$. All the prescribed moments match exactly, since the fresh directions of different variables are orthogonal. After the arguments have been restored, the first summand contributes at most $(1-\eps)\xi$ to the error. The total strong error is therefore at most $\xi+\eps$. The moments involving pinned or repeated arguments follow from those of the free variables and the reference vector. Distinctness of the underlying variables makes a distribution on literal values equivalent to one on assignments to those variables. If a tuple arises in different ways, we can keep separate copies of its constraint or average the feasible laws.

Finally approximate the weights on the same finite support within $\eta$ in $\ell^1$ by rational probabilities. Clearing denominators gives an unweighted instance with the required weak value and the same SDP guarantee. This moment correction extends \cite[Eq.~(5), proof of Theorem~3.14]{GLms} to nonzero first moments and a common set of variables. See also \cite[Section~3.3 and Appendix~A.1]{BCGPZ}.
\end{proof}

\subsection{Balanced distributions}

\begin{definition}[Balanced distribution]\label{def:balanced}
A distribution $\lambda$ on $P$ is \emph{balanced} if $\E_\lambda w_i=0$ for every coordinate $i$. Equivalently, each coordinate is a uniform sign. Under this assumption the second moment matrix $G=\E_\lambda ww^\top$ is also the covariance matrix.
\end{definition}

The matrix $G$ is positive definite exactly when the support spans $\R^k$, since $a^\top G a=\E_\lambda(a\cdot w)^2$. Balance puts the entire configuration on the equator. Each sign then has density $1/2$ in a folded coloring, so \Cref{thm:rhc} gives a lower bound for each forbidden word separately. Write
\[
             D_Q=|\B^k\setminus Q|,\qquad
             \gamma(G,p,Q)=D_Q\,2^{-\sum_{i=1}^k1/p_i}.
\]

\begin{theorem}[Balanced distributions of full rank]\label{thm:balanced}
Suppose $P$ supports a balanced law with positive definite $G$. Let $P\subseteq Q\subsetneq\B^k$, and take positive $p_i$ satisfying \eqref{eq:exponents}. For every $\eps,\eta>0$ there is a finite folded instance with SDP error at most $\eps$ on every constraint and
\[
                           \val_Q\le1-\gamma(G,p,Q)+\eta .
\]
In particular, \Cref{lem:hard} applies with this value of $\gamma$, both without and with constants.
\end{theorem}

\begin{proof}
Realize $G$ by vectors on a sphere in $v_0^\perp$. Any folded measurable coloring of this sphere takes each sign on a set of measure $1/2$. For a prescribed word $b\notin Q$, apply \eqref{eq:density} to the sets $A_i=f^{-1}(b_i)$. The events for the different forbidden words are disjoint. Summing gives weak loss at least $\gamma(G,p,Q)-O_G(D_Q/n)$, using $n$ for the dimension of the space $v_0^\perp$. Fix $n$ sufficiently large that the error is below $\eta/2$, and apply \Cref{lem:finite} with slack $\eta/2$. A positive definite Gram matrix rules out coincident and antipodal entries. The same argument would allow a different folded coloring in each position, if a partite instance were desired.
\end{proof}

This is a quantitative version of a simple geometric characterization. We use $\intr$ for interior in the full space $\R^k$.

\begin{corollary}\label{cor:interior}
If $0\in\intr\conv(P)$, every proper weak predicate containing $P$ satisfies \Cref{thm:balanced} for some $\gamma>0$. If $0\notin\intr\conv(P)$, there is a proper weak predicate $Q\supseteq P$ for which $\fiPcsp(P,Q)$ admits a polynomial-time robust algorithm.
\end{corollary}

\begin{proof}
For $P=\varnothing$ choose $Q=\varnothing$. All constraints then have strong error one, so any assignment gives a robust algorithm. For $k=0$, the condition $P\subseteq Q\subsetneq\B^0$ forces $P=Q=\varnothing$. Assume now that $k\ge1$ and $P\ne\varnothing$. If the origin is interior, mix a small positive mass on every point of $P$ with a law whose mean cancels the contribution of this mass. Such a law exists since a ball about zero lies in the convex hull. The resulting law is balanced and its support spans $\R^k$. Conversely if zero is not interior, there is a nonzero $a\in\R^k$ with $a\cdot w\ge0$ on $P$ by separation. Every balanced law on $P$ then has support in $a^\perp$. Choose a word $b$ with $b_i=-\sgn(a_i)$ wherever $a_i\ne0$, and take $Q=\B^k\setminus\{b\}$. We have $b\notin P$. If an odd list of strong tuples had coordinatewise majority $b$, its sum would have negative inner product with $a$, an impossibility. Thus all odd majorities are polymorphisms, giving the claimed algorithm by BGS. The halfspace criterion for promise-usefulness appears in \cite[Theorem~4.12]{AHM}.
\end{proof}

\paragraph{What the qualitative argument already gives.}
For a balanced law with $G\succ0$, the Matou\v{s}ek--R\"odl theorem gives even a finite \emph{perfect} SDP gap without specifying the loss. Fix a forbidden word $b$, and let $y_i=b_i u_i$ for vectors realizing $G$. These vectors are linearly independent, so their affine hull misses the origin. If $c$ is the projection of zero onto this affine hull, their common distance from $c$ is $\sqrt{1-\norm c^2}<1$. Thus the simplex has circumradius less than one. By \cite{MR}, any coloring of a sufficiently large equator has a monochromatic copy. In a folded coloring we can negate the whole copy to make this color $+1$. Undoing the signs $b_i$ gives a $P$-configuration colored $b$. By the compactness argument of Section~\ref{sec:prelims}, a finite subsystem already has no weak solution. The compactness argument leaves the fraction of violated constraints unspecified. The density calculation gives the explicit bound $\gamma(G,p,Q)$ for instances of arbitrarily small SDP error.

\paragraph{Some applications of the estimate.}
Appendix~\ref{sec:applications} gives explicit rational laws for the nine minimal predicates among the 59 five-ary classes left open by the criteria of Austrin, H\aa stad and Martinsson \cite{AHM}. These give a uniform quantitative gap for all 59 classes. We also give an infinite family for which the use of different exponents in \Cref{thm:rhc} is useful. The Gram matrix is the identity except for two disjoint pairs of correlation $1/M$ in arity $k=M^2+4$. Taking exponent $1-1/M$ on the four exceptional coordinates and $1$ elsewhere gives a loss bound $2^{-4/(M-1)}D_Q/2^k$ up to arbitrary slack. With the best common exponent the multiplier would instead be $2^{-k/(M-1)}$. The predicates in this example admit no balanced pairwise independent distribution. We refer to \Cref{prop:almostrandom} for the construction.

\Needspace{9\baselineskip}
\section{A joint sphere Ramsey argument}\label{sec:joint}

We prove \Cref{thm:joint} via the joint sphere Ramsey question of Guruswami and Li \cite[Section~5]{GLms}. We allow several witness distributions per predicate, giving a fixed finite list of perfect tests for \Cref{lem:finite}. For every folded idempotent Borel coloring, some test will fail with probability bounded below by a positive constant. Which test fails may depend on the coloring, so we choose one uniformly from the list.

\subsection{Color densities on latitudes}

In Sections~\ref{sec:joint}--\ref{sec:rates} we often use bits. As before, a bit $X$ corresponds to the sign $2X-1$. For an event $E$ on a finite probability space put
\[
              v_E=\ones_E-\Pr[E],\qquad
              u_E=(2\Pr[E]-1)v_0+2v_E,
\]
where the space of mean-zero functions is embedded isometrically in $v_0^\perp$, of dimension $n$. This is the orthogonal decomposition of the random sign $2\ones_E-1$ into its mean and its centered part. In particular $u_E$ is a unit vector, $u_{E^c}=-u_E$, and the inner products of these unit vectors give exactly the second moments of the signs. We use the same notation for a bit and the event that it is one.

\Needspace{11\baselineskip}
\begin{samepage}
\begin{definition}[Latitude and color density]\label{def:latitude}
For $0\le q\le1$ the latitude of marginal $q$ is
\[
    \mathcal S_q=\{u:\norm{u}=1,\ \ip{u}{v_0}=2q-1\}.
\]
Fix a folded idempotent Borel coloring $f$ and let $U$ be Haar uniform among orthogonal maps fixing $v_0$. In bit notation put
\[
                c(E)=\frac{1+f(Uu_E)}{2},\qquad
                h(q)=\Pr_U[c(E)=1]\quad\text{if }\Pr[E]=q .
\]
All colors in a joint experiment use the same $U$. The probability $h(q)$ depends only on $q$ and the coloring, since $Uu_E$ is uniform on $\mathcal S_q$.
\end{definition}
\end{samepage}

In particular,
\[
              h(0)=0,\qquad h(1-q)=1-h(q),\qquad h(1/2)=1/2 .
\]
No monotonicity or continuity of $h$ is assumed. If the tests use only finitely many latitudes, a folded coloring on their union and the opposite latitudes extends to the rest of the sphere by the sign of the first nonzero coordinate, with the prescribed values at the poles.

\paragraph{The two pairs in \eqref{eq:running}.}

To obtain a strong word for the first pair take $T$ of mean $q$ and $Y$ independently uniform on $\Exact_2^3$. Use
\[
                       (1-T,1-T,TY_1,TY_2,TY_3).
\]
The means of the last three bits are $2q/3$. If $c(T)=1$, some $c(TY_i)$ must be one to avoid the forbidden all-zero word. We will see that as long as $h(q)$ is above a certain small constant, $h(2q/3)$ cannot fall below that constant without incurring a constant probability of failure. Starting at the equator we use just three steps,
\[
                        \frac12\ \longrightarrow\ \frac13\
                           \longrightarrow\ \frac29\
                           \longrightarrow\ \frac4{27}.
\]
For the second pair use a partition into five events of masses $p,p,p,1/2-3p,1/2$ with $p=4/27<1/6$. If the first three events all read one, the last two must receive the same color, since exactly four ones are forbidden. We will use this implication on a path from a point to its antipode to show that $h(p)$ must be small. This will account for the incompatibility of the two pairs.

\subsection{Propagating a lower bound on a latitude}

A union bound alone gives $h(q)\le 3h(2q/3)$ when the first test never fails. Iterating this estimate would lose a factor of three at each step. We need a lower bound that survives \emph{any} number of steps, since in Section~\ref{sec:rates} the number of steps grows as the error decreases. We obtain it by asking how often a positive color on the first event coincides with one on a smaller event.

\begin{lemma}[Propagation between latitudes]\label{lem:propagate}
Suppose that in bit notation the all-zero word is forbidden and the strong words include $(1,0^m)$ and $(0,Y)$ for every $Y$ in the support of a distribution on $m$ bits with $\E Y_i=\beta$ for all $i$, where $0<\beta<1$. There is an $\eta\in(0,1/2)$ depending only on $m,\beta$ with the following property. For every $0<q\le1/2$ the perfect test
\begin{equation}
               (1-T,TY_1,\ldots,TY_m),\qquad
               T\sim\mathrm{Bernoulli}(q)\ \text{independent of }Y,
               \label{eq:step}
\end{equation}
has failure probability at least $\eta/2$ if $h(q)\ge\eta$ and $h(\beta q)\le\eta$, in all sufficiently large dimensions.
\end{lemma}

\begin{proof}
The inner product of the normalized centered vectors for $T$ and $TY_i$ is
\[
     \frac{\beta q(1-q)}{\sqrt{q(1-q)\beta q(1-\beta q)}}
                         =\sqrt{\frac{\beta(1-q)}{1-\beta q}}\le\sqrt\beta .
\]
Put $x=h(q)$, $y=h(\beta q)$ and $\nu=1/(1+\sqrt\beta)>1/2$. Apply \Cref{cor:pairupper} to the two sets of equatorial directions giving color one at the respective latitudes. The probability of obtaining the all-zero word is at least
\begin{equation}
        x-\sum_{i=1}^m\Pr[c(T)=c(TY_i)=1]
                         \ \ge\ x-m(xy)^\nu-O_{m,\beta}(1/n).
        \label{eq:crossing}
\end{equation}
Choose $\eta$ with $m\eta^{2\nu-1}\le1/4$. If $x\ge\eta$ and $y\le\eta$, then $m(xy)^\nu/x\le m\eta^{2\nu-1}$. The result follows. The estimate is uniform in $q$, and we used no assumption on the dependence among the $Y_i$'s.
\end{proof}

In particular, suppose the strong predicate contains $\Exact_a^b$ with $0<a<b/2$ and the all-zero word is forbidden. Identify the first $a$ positions and let $Y$ be a uniform weight-$a$ word on the remaining $m=b-a$ positions. This gives \Cref{lem:propagate} with $\beta=a/(b-a)$. For any positive integer $J$, use \eqref{eq:step} at $q_j=\beta^j/2$, $0\le j<J$. Since $h(q_0)=1/2$, either a test costs at least $\eta/2$ or $h(q_J)\ge\eta$.

\subsection{A partition into events}

We next use the second pair to bound the density on a single latitude in the opposite direction. In a partition, the centered indicators sum to zero. Applying \Cref{thm:rhc} to the full partition is therefore impossible. Instead we couple two partitions along each edge of a path. We will need a prescribed color only on some of their parts. The other parts will enforce agreement of colors along the path.

\begin{lemma}[Joint sphere Ramsey lemma]\label{lem:path}
Let $r\ge1$ be an integer, $0<q<1/(2r)$ and $w=rq$. Fix a folded Borel coloring as above. Take a partition into $r+2$ events of probabilities
\begin{equation}
                    \underbrace{q,\ldots,q}_{r},\quad 1/2-w,\quad 1/2 .
                    \label{eq:partition}
\end{equation}
Let $\Delta$ be the probability, after rotation, of seeing one on the first $r$ events and different colors on the last two. There are an integer $L$ and a $\lambda>0$, depending only on $q,r$, such that for all sufficiently large $n$
\begin{equation}
                     2L\Delta\ \ge\ h(q)^{2rL/\lambda}-O_{q,r}(1/n).
                     \label{eq:path}
\end{equation}
\end{lemma}

\begin{proof}
First we describe two partitions on the same probability space. Take $2r+2$ atoms, the first $2r$ of mass $q$ each and the last two of mass $1/2-w$ each. Divide the first $2r$ atoms into two groups of size $r$ with unions $U$ and $V$, and let $F$ be one of the last two atoms. Put $X=F\cup U$ and $Y=F\cup V$. One partition consists of the atoms of $U$, followed by $F,X^c$. For the other use the atoms of $V$, followed by $F,Y^c$. Both have the masses in \eqref{eq:partition}. If all $2r$ atoms read one and neither of the two events counted by $\Delta$ occurs, then
\begin{equation}
                         c(X)=1-c(F)=c(Y).
                         \label{eq:edge}
\end{equation}

The endpoints $x=u_X=2v_X$ and $y=u_Y=2v_Y$ lie on the equator. Since $\Pr[X\triangle Y]=2w$, their inner product is $1-4w$. The difference $y-x$ is twice the difference of the sums of centered atom vectors on the two sides. The sum $x+y$ is orthogonal to each centered atom vector. Indeed it has mean zero and vanishes on every one of the $2r$ atoms. Finally, the Gram matrix of the centered atom vectors is $qI-q^2\ones\ones^\top$, which is positive definite since $2rq<1$.

\paragraph{A path with linearly independent increments.}
Write $\rho=1-4w\in(-1,1)$. We need unit vectors $x_0,\ldots,x_L=-x_0$ such that $\ip{x_{j-1}}{x_j}=\rho$ and $x_j-x_{j-1}$, $1\le j\le L$, are linearly independent. Take an even $L\ge4$ with $\cos(\pi/L)>|\rho|$. For $0\le j\le L$ take $z_j=(\cos(j\pi/L),\sin(j\pi/L))$ in a plane, and in its orthogonal complement take orthonormal $e_0',\ldots,e_{L-1}'$, with $e_L'=-e_0'$. Set
\[
       t=\frac{|\rho|}{\cos(\pi/L)},\qquad
       x_j=\sqrt{t}\,a^j z_j+\sqrt{1-t}\,e_j',
\]
where $a=1$ for $\rho\ge0$ and $a=-1$ otherwise. Evenness of $L$ ensures $x_L=-x_0$. Consecutive inner products are $ta\cos(\pi/L)=\rho$. The first $L$ vertices are linearly independent since $t<1$. The increments span them, as the sum of the increments is $-2x_0$.

\paragraph{Embedding the partitions.}
For edge $j$, embed the local centered space isometrically in $v_0^\perp$, sending $x,y$ to $x_{j-1},x_j$. Their Gram matrices agree. Map the subspace perpendicular to $x,y$ to a fresh subspace $H_j$, perpendicular to the entire path and to the corresponding subspaces on all other edges. The local centered space has dimension $2r+1$, so each $H_j$ needs dimension $2r-1$. The path spans an $L$-dimensional space. Thus the embeddings fit in dimension $L+L(2r-1)=2rL$ after identifying the path span isometrically with $\R^L$. Since the atom vectors are orthogonal to $x+y$, their images lie in
\[
                         \R(x_j-x_{j-1})\oplus H_j .
\]
These spaces form a direct sum over $j$. To see this, project a linear dependence onto each $H_j$ and then use independence of the increments. Within an edge the atom vectors were already linearly independent. Thus the Gram matrix $G$ of all $2rL$ normalized centered atom vectors is positive definite.

Apply one common Haar rotation of the equator. An atom of mass $q$ with rotated normalized centered direction $z$ is read at $(2q-1)v_0+2\sqrt{q(1-q)}\,z$. Thus the set of directions giving color one has measure $h(q)$ for each of the $2rL$ atoms. \Cref{thm:rhc} with $\lambda=\lambda_{\min}(G)$ bounds the probability that all these atoms read one from below by the right side of \eqref{eq:path}. On that event some partition must realize the pattern counted by $\Delta$. Otherwise \eqref{eq:edge} would give the same color all along the path, contrary to foldedness. Each of the $2L$ partitions has the required marginal orbit law, since the masses of a partition determine its first and second moments and hence its Gram matrix together with $v_0$. The union bound proves \eqref{eq:path}.
\end{proof}

The partitions used on different edges need not have a joint realization by events on one probability space. Their common realization is by vectors. The linear dependencies within each partition cause no problem since we apply \Cref{thm:rhc} only to the selected atom directions.

For \eqref{eq:running} take $r=3$ and $q=4/27$. Then $w=4/9$, and one can take $L=6$ since $\rho=-7/9$. The event counted by $\Delta$ gives exactly four ones. By \Cref{lem:propagate} either one of the three tests for the first pair costs at least $\eta/2$ or the right side of \eqref{eq:path} is bounded away from zero. This proves the required assertion for the example.

\subsection{Which tests are available?}\label{sec:normal}

It remains to explain why the two types of tests suffice for symmetric templates. We include the elementary calculations behind the closure properties of \cite[Lemmas~4.16 and~4.17]{CJZ}, since we will also need the equality cases for the quantitative bounds. For a symmetric pair let $S\subseteq\{0,\ldots,k\}$ be the set of strong weights. We can ignore an empty $S$ when testing preservation. A set of weights contained in $\{0,k\}$ is preserved by both families.

\begin{lemma}[Majority and forbidden orthants]\label{lem:contact}
Let $S$ be the nonempty set of strong weights of a symmetric pair, put $l=\min S$ and $u=\max S$, and let $b$ be a forbidden word of weight $d$. The conditions for $\conv(P)$ to meet the closed and open orthants of $b$ in sign notation are as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 & Closed & Open\\
\midrule
$d<l$ & $2(l-d)\le k-d$ & $2(l-d)<k-d$\\
$d>u$ & $2u\ge d$ & $2u>d$\\
$l<d<u$ & Always & $S\not\subseteq\{0,k\}$\\
\bottomrule
\end{tabular}
\end{center}
Meeting the open orthant is equivalent to producing $b$ by an odd majority. If only the closed orthant is met, there are $x,y\in P$ with $b_i\in\{x_i,y_i\}$ for every $i$.
\end{lemma}

\begin{proof}
The mean of an odd list of strong words with majority $b$ is in the open orthant. Conversely approximate the coefficients of a convex combination there by nonnegative rationals of a common odd denominator, still summing to one. This part needs no symmetry.

In bit notation the closed condition means that the probability of a one is at least $1/2$ on the support of $b$, and at most $1/2$ elsewhere. For $d<l$ the expected number of ones outside the support is at least $l-d$. Conversely put ones everywhere on the support and take a uniform $(l-d)$-subset outside it. This proves both tests in the first row. In the equality case split the outside positions into two equal parts and use each in turn for the extra ones. Complementation gives the second row.

For $l<d<u$ take nested sets of sizes $l,u$ on either side of the support of $b$ under inclusion. Their indicators work for $x,y$ and their average gives the closed condition. If there is a strong weight $v$ with $d<v<k$, take a uniform $v$-superset of the support with probability slightly larger than $1/2$ and a uniform $l$-subset of it otherwise. At probability $1/2$ the outside marginals are already strictly below $1/2$, so a sufficiently small increase gives strict inequalities everywhere. Complement if there is an interior strong weight below $d$. With only the two constant words every majority is constant.
\end{proof}

\begin{lemma}[Weights attainable by alternating thresholds]\label{lem:altweights}
If $S=\{a\}$ with $0<a<k$, the weights attainable by odd alternating thresholds are exactly $1,\ldots,k-1$. If $S$ contains an interior weight and at least one other weight, all weights are attainable.
\end{lemma}

\begin{proof}
In bit notation the output is one precisely where the alternating sum of the rows is positive. The possible sums are one strong word plus the integer span of differences of strong words. Indeed each difference can be added by appending a negative row and a positive row. Differences on an interior layer include every $e_i-e_j$, so we can realize any integer vector of an attainable total. For a single layer the total is $a$. This excludes both constant outputs, and every nonempty proper set can be the set of positive coordinates. Start with its indicator and adjust the total by increasing a positive entry or decreasing a zero entry. With another layer present one can also make the total arbitrarily large in either direction, giving both constant outputs.
\end{proof}

\subsection{Combining the two witnesses}

The two witnesses in the following proof may come from different pairs. The majority witness will either give a gap on its own or force positive color density on a small latitude. In the latter case the alternating threshold witness determines how small a latitude we need.

\begin{proof}[Proof of \Cref{thm:joint}]
Choose a pair witnessing the failure of $\maj$ and a forbidden word as in \Cref{lem:contact} with the open condition. We use complementation of all arguments freely, as we are allowed negated literals.

\paragraph{The majority witness.}
Suppose first $l<d<u$. By complementation if necessary, take $v\in S$ with $d<v<k$. Pin $l$ ones and $k-v-1$ zeros. On the remaining $s+1$ bits, where $s=v-l\ge2$, the strong predicate contains the zero word and all words of weight $s$, and the weak predicate excludes weight $d-l$. Mix the uniform weight-$s$ law with the zero word, giving the layer probability $(s+1)/(2s)$. This gives unbiased bits. The support affinely spans $\R^{s+1}$, so its centered covariance is positive definite. \Cref{thm:rhc} on the equator forces any one prescribed forbidden word with probability bounded away from zero. This gives a single perfect test with the required lower bound.

Otherwise assume $d<l$. Pin $d$ ones. We obtain a strong layer of weight $a=l-d$ on $b=k-d$ positions with $0<a<b/2$ and the zero word forbidden. By \Cref{lem:propagate}, for any fixed $J$ we can either charge a constant loss to one of $J$ tests or assume
\[
                       h(q)\ge\eta,\qquad q=\tfrac12(a/(b-a))^J.
\]
We choose $J$ using the template, independently of the desired error in the finite SDP instance.

\paragraph{The alternating threshold witness.}
Choose a pair witnessing failure of $\at$, possibly the same pair. Use $k,S$ now for this pair. There is an interior strong weight. Suppose first that an interior weight $d$ is forbidden. Take an interior strong weight $l$ and complement if needed so $l<d$. Pin $l-1$ ones and $k-d-1$ zeros. On the remaining $r+2$ bits, where $r=d-l\ge1$, every unit vector is strong and weight $r+1$ is forbidden. Choose $J$ so $q<1/(2r)$. The indicators of the partition \eqref{eq:partition} give a perfect test and the event of \Cref{lem:path} is a failure. Its probability is bounded away from zero when $h(q)\ge\eta$.

If there is no forbidden interior weight, by \Cref{lem:altweights} there are at least two strong weights and some endpoint is forbidden. Assume zero is forbidden. Write $m=\max S$ and $j=\min S$, so $0<j<m$. Pin $k-m$ zeros. Mix the all-one word and a uniform weight-$j$ word on the remaining positions to obtain common mean $1-q$ in bit notation, choosing $J$ so $0<q<1-j/m$. Both mixture weights are positive. The weight-$j$ words affinely span the hyperplane of coordinate sum $j$, and the all-one word lies outside it. Thus the support affinely spans $\R^m$. The normalized centered directions therefore have positive definite Gram matrix. The color zero on this latitude has density $h(q)$ by folding. Apply \Cref{thm:rhc} to force the all-zero output with probability bounded away from zero.

In each case we have a fixed finite list and a positive lower bound on the average failure probability, uniform in all sufficiently large dimensions. Fix one such dimension. Apply \Cref{lem:finite} with $\xi=0$ and slack smaller than half this bound, and then \Cref{lem:hard}.
\end{proof}

\section{A ternary pair with arbitrary additional predicates}\label{sec:companion}

The use of symmetry for the majority witness was to reach arbitrarily small positive latitudes. For $r=1$ in \Cref{lem:path} we can use every latitude strictly between zero and $1/2$. Thus we can work directly with the list of words witnessing failure of a majority.

\begin{proposition}[A sufficient condition without symmetry]\label{prop:direct}
Suppose a literal substitution gives a strong predicate containing $\Exact_1^{r+2}$ and a weak predicate excluding some word of weight $r+1$, for $r\ge1$. Suppose also that for some pair there are a law on its strong words and a forbidden word $b$ satisfying
\[
                  \Pr[X_i\ne b_i]<1/(2r)\quad\text{for every }i.
\]
Then the conclusion of \Cref{thm:joint} holds, without any symmetry assumption.
\end{proposition}
\begin{proof}
Let $k$ be the length of $b$. Flip literals so that $b$ is the zero word and put $p_i=\Pr[X_i=1]$ after these flips. Use the orbit test for this law. If $h(p_i)\le1/(2k)$ for all $i$, the probability of obtaining the zero word is at least $1/2$ by the union bound. This includes positions with $p_i=0$.

For each distinct positive $p_i$ include the partition test of \Cref{lem:path} with $q=p_i$. We may permute the arguments of a constraint to put the zero of the forbidden word in either of the last two positions of the output. Use both permutations. The two perfect tests can be coupled on the same partition, and their failure probabilities sum to at least $\Delta$. Thus if some $h(p_i)>1/(2k)$ one test incurs constant loss for all sufficiently large $n$. Finish as in \Cref{thm:joint}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:companion}]
If an odd majority fails on a pair, the uniform distribution on the witnessing list, with multiplicities, satisfies \Cref{prop:direct} for $r=1$. Otherwise the majority algorithm gives the square-root upper bound. For the lower bound the forbidden word $110$ for $\cC_*$ is obtained by choosing in each coordinate between the strong words $100,010$. Apply \Cref{lem:cut} below. The same proof works if a literal substitution gives the hypothesis of \Cref{prop:direct} with $r=1$.
\end{proof}

\paragraph{A projective plane example.}
Use one distinguished position and the thirteen points of the projective plane over $\mathbb F_3$. The strong words are the singleton at the distinguished position and the indicators of the thirteen lines, zero at the distinguished position. Take the weak predicate $\mathrm{OR}_{14}$. Each line contains four points, and each point belongs to four lines. The linear form with coefficient four in the distinguished position and one elsewhere is constantly four on strong words. Hence every odd alternating sum is positive somewhere, giving preservation by $\at$. The majority of the thirteen lines is the forbidden zero word. In particular this pair is nonsymmetric and does not even have three strong words of pairwise disjoint supports, since any two lines intersect.

The ternary pair $\cC_*$ admits $\maj$, as two coordinates cannot both be strict majorities on a list of unit vectors. It fails $\at_3$ on the three distinct unit vectors. Thus both pairs are robust separately, and by \Cref{thm:companion} their union is robustly hard. For the projective plane pair alone the uniform line distribution gives \Cref{lem:propagate} with $\beta=4/13$. Thus Propositions~\ref{prop:log} and~\ref{prop:at} below give matching logarithmic bounds for this nonsymmetric pair.

\section{Optimal robustness rates}\label{sec:rates}

We prove \Cref{thm:rates}. Section~\ref{sec:joint} settled the constant case. The two majority cases turn on whether the mean of a strong distribution can lie on the boundary of a forbidden orthant. For alternating threshold the important parameter is the number of geometric scales between a constant marginal and one of order $\eps$. Both the lower bound and the algorithm will average over these scales.

\subsection{Linear and square-root loss}

\paragraph{No contact.}
Suppose the template has no contact in the sense of \Cref{def:contact}. Solve the basic LP and round each variable by the sign of its mean, breaking ties once per variable and using the opposite sign for a negated occurrence. On a failed constraint, the vector of local sign means belongs to the closed orthant $O_b$ of the forbidden output $b$.

If the local strong error $\delta$ is less than one, conditioning the local law on strong satisfaction moves each sign mean by at most $2\delta$. The new vector belongs to $\conv(P)$. Whenever $P$ is nonempty and $b\notin Q$, the distance in $\ell^\infty$ between $\conv(P)$ and $O_b$ is positive by compactness and the no-contact hypothesis. The template gives only finitely many such distances. Thus each failure costs at least a fixed positive amount of LP error. The same holds trivially when $P$ is empty. Summing over constraints gives weak loss at most a constant times the LP error, which is at most the SDP error.

For the matching lower bound, use one constraint with constants fixed to a forbidden word. Pad the instance by strongly satisfied constant constraints until there are $\lceil1/\eps\rceil$ constraints in total. The strong and weak errors are both $1/\lceil1/\eps\rceil$.

\paragraph{Contact.}
At a boundary point there is no longer a positive distance to charge. In the symmetric case \Cref{lem:contact} gives two strong words from which one can obtain a forbidden word by choosing between them independently in each position. We use these words to express a cut constraint. Recall that a cut assigns a bit to every vertex of a graph, and an edge is cut if its two endpoints receive different bits.

\begin{lemma}[A reduction from Max-Cut]\label{lem:cut}
Suppose that in some pair $x,y\in P$ and $b\notin Q$ satisfy $b_i\in\{x_i,y_i\}$ for every $i$. Then $\gapfun(\eps)=\Omega(\sqrt\eps)$ in the folded idempotent setting. For some $c>0$ and all sufficiently small fixed $\eps>0$, it is UG-hard to distinguish strong error at most $\eps$ from weak error at least $c\sqrt\eps$.
\end{lemma}
\begin{proof}
Let $v,w$ be the bits assigned to the endpoints of an edge. Make a constraint whose words for inputs $00,01,10$ are respectively $b,x,y$. Indeed, where $x_i=y_i$ use a constant. Else use a literal of $v$ if $b_i=x_i$, and one of $w$ if $b_i=y_i$, choosing the sign to give the required value at $00$. Include a second copy with both variables negated. A cut edge satisfies both constraints strongly. On an uncut edge at least one of the two fails weakly. The same substitution takes any local law for the cut edge to laws for the two constraints, with no increase in the fraction of strong violations.

The square-root dependence is already visible on an odd cycle of length $s$. Every cut misses at least one edge, but an SDP solution can distribute the angular discrepancy of $\pi$ evenly over all $s$ edges. Place the unit vectors successively at angular increments $\pi-\pi/s$ in a plane orthogonal to the reference vector. They close up since $s$ is odd. On each edge put the unbiased law of correlation $-\cos(\pi/s)$, of uncut probability $(1-\cos(\pi/s))/2\le\pi^2/(4s^2)$. Take the least odd $s\ge\pi/\sqrt\eps$. The substitution gives local SDP error at most $\eps$ and weak loss at least $1/(2s)=\Omega(\sqrt\eps)$.

For hardness apply the integrality gap theorem of \cite[Theorem~7.9]{RagTh} to the cut payoff on the cycle itself with slack $\eps/4$. After removing weights with error at most $\eps/4$, the two cases have uncut fractions at most $\eps$ and at least $1/s-\eps/2$, respectively. Now make the substitution. Applying the reduction before the substitution avoids any loss in the order of the parameters.
\end{proof}

\paragraph{Rounding in the presence of ties.}
The sign of a mean near zero can change under a small perturbation. We therefore add a Gaussian perturbation whose correlations are given by the SDP vectors. A forbidden word will force one of the perturbed scores to lie in a short interval, and the Gaussian density bounds the probability of this event. We give the details of the majority estimate of \cite[Section~4]{BCGPZ}.

In both rounding algorithms, first rewrite each constraint on its distinct free variables by a literal substitution. The new pairs are preserved by the same folded idempotent polymorphisms. By \Cref{def:sdp} the local laws and objective values are unchanged. A constraint with no free variables can be charged its strong error directly.

\begin{proposition}[Majority rounding]\label{prop:maj}
If $\maj$ preserves a finite Boolean template, a solution of basic SDP error at most $\eps>0$ admits rounding of expected weak loss $O_\Gamma(\sqrt\eps)$.
\end{proposition}
\begin{proof}
In sign notation take a common standard Gaussian vector $g$ and round $v_i$ to the sign of $\ip{v_i}{g+v_0/\sqrt\eps}$. Consider one constraint of arity $k$ and local error $\delta$, writing $v_i$ for its vectors. Fix $b\notin Q$. If $P$ is empty we may charge unit loss. Otherwise $\conv(P)$ misses the open orthant of $b$, by the odd denominator argument in \Cref{lem:contact}. Separation from this open cone gives nonnegative $a_i$ summing to one with
\[
                 L(x)=\sum_i a_i b_i x_i\le0\qquad (x\in P).
\]
Indeed, after flipping by $b$ the separating normal can be taken nonnegative since the positive orthant extends to infinity in every coordinate direction, and the infimum of the linear form on that orthant is zero.

Put $u=\sum_i a_i b_i v_i$, $s=\norm u$, $t=\ip u{v_0}$. By the SDP equations,
\[
                 s^2+t=\E[L(X)^2+L(X)]\le2\delta,
\]
since $|L|\le1$ everywhere and $L^2+L\le0$ on $P$. Let $Z=\ip ug/s$ if $s>0$, and otherwise take a fresh standard Gaussian. On output $b$, all the signed scores $A_i=b_i\ip{v_i}{g+v_0/\sqrt\eps}$ are nonnegative. Choose $j$ with $a_j\ge1/k$. Completing the square gives
\[
      0\le A_j/k\le \sum_i a_i A_i
         =sZ+t/\sqrt\eps
         \le 2\delta/\sqrt\eps+\sqrt\eps\, Z^2/4 .
\]
The variable $A_j$ has variance one, but may be correlated with $Z$. For any $a\ge0$, $d>0$, the probability of $0\le A_j\le a+dZ^2$ is $O(a+d)$ uniformly in this correlation and in the mean of $A_j$. To see this, bound the indicator by
\[
                  \ones_{\{A_j\ge0\}}\exp\big(Z^2/4-(A_j-a)_+/(4d)\big).
\]
Weighting by $\exp(Z^2/4)$ has total mass $\sqrt2$ and after normalization replaces $Z$ by a Gaussian of variance two, leaving the independent residual in $A_j$ unchanged. Thus $A_j$ still has bounded density. Integrating the remaining factor gives the bound. The failure probability for $b$ is consequently $O(k(\delta/\sqrt\eps+\sqrt\eps))$. Sum over forbidden words and average over constraints.
\end{proof}

If there is contact but $\maj$ preserves the symmetric template, \Cref{lem:contact} gives the hypothesis of \Cref{lem:cut}. Together with \Cref{prop:maj} this proves the square-root row.

\subsection{A logarithmic lower bound}

A finite sequence of perfect tests propagated a positive density in the proof of \Cref{thm:joint}. Here we have no second predicate to contradict that density. Instead we stop when the marginal is small enough to spend our entire local SDP error on one final test. Its weak loss is precisely the color density at the last latitude.

\begin{proposition}[Lower bound by propagation]\label{prop:log}
Suppose a literal substitution gives the hypothesis of \Cref{lem:propagate}. For every sufficiently small $\xi>0$ there is a finite instance with SDP error at most $\xi$ per constraint and weak loss at least $c/\log(1/\xi)$ under every assignment, for a constant $c>0$. For every sufficiently small fixed $\eps>0$ it is UG-hard to distinguish strong error at most $\eps$ from weak error at least $c'/\log(1/\eps)$ for some $c'>0$.
\end{proposition}
\begin{proof}
Put $q_j=\beta^j/2$ and take the least $J$ with $q_J\le\xi/4$. Use the $J$ perfect tests \eqref{eq:step} at $q_0,\ldots,q_{J-1}$. For the last test take the word
\[
                       (1-T,0^m),\qquad\Pr[T=1]=q_J .
\]
This is the only test which can have positive strong error. Its error is $q_J$ and its weak failure probability is $h(q_J)$, since $(1,0^m)$ is strong and the zero word is forbidden.

Fix the dimension sufficiently large for \Cref{lem:propagate}. If $h(q_J)<\eta$, somewhere along the sequence there is a first decrease from at least $\eta$ to below $\eta$. That test costs at least $\eta/2$. Otherwise the last test costs at least $\eta$. Uniform averaging gives weak loss at least $\eta/(2(J+1))$. Apply \Cref{lem:finite} with local error bound $\xi/4$, additional error $\xi/2$ and weak slack $\eta/(4(J+1))$. This proves the first assertion since $J=\Theta_\beta(\log(1/\xi))$. The mesh of the partition may depend on $\xi$.

For the second assertion take $\xi=\delta=\eps^2$ in \Cref{lem:trade}. With $g=c/\log(1/\xi)$ choose a rational $\theta$ between $g/8$ and $g/4$. Then $a\le16\eps^2/g\le\eps$ and $b\ge g/2$ for small enough $\eps$. This proves the claim.
\end{proof}

\begin{corollary}[Unbalanced exact weight versus not-all-equal]\label{cor:unbalanced}
For $0<a<b$, $2a\ne b$, the single-pair template $\Gamma=\{(\Exact_a^b,\mathrm{NAE}_b)\}$ has $\gapfun(\eps)=\Theta_{a,b}(1/\log(1/\eps))$ with matching algorithmic and UG-hardness bounds. If $2a<b$ the same holds with $\mathrm{OR}_b$ in place of $\mathrm{NAE}_b$.
\end{corollary}
\begin{proof}
Complement all arguments if necessary so $2a<b$ and use the substitution following \Cref{lem:propagate}. Only the all-zero forbidden word was used for the lower bound. Both pairs admit $\at$ by \Cref{lem:altweights}, so \Cref{prop:at} below gives the matching upper bound.
\end{proof}

Suppose now that $\at$ preserves a symmetric template and $\maj$ does not. By \Cref{lem:altweights} in a pair witnessing majority failure the strong predicate consists of a single interior layer and the weak predicate can exclude only endpoints. By \Cref{lem:contact}, complementing if needed, zero is excluded and the layer has weight strictly below half the arity. This proves the logarithmic lower bound for the entire row.

\subsection{A matching algorithm for alternating threshold}

The algorithm applies without any symmetry assumption. A bit whose mean is very close to zero or one will be pinned. On the remaining bits we use the centered SDP vectors. The question is where to put the cutoff. A variable pinned just at the cutoff may by itself account for a large fraction of the variance of an unpinned variable. We choose the cutoff at random among geometric scales. For a fixed bit, the cost of a pin is small when its minority probability is much smaller than the cutoff. Summing these costs over all scales before taking their average gives a geometric series.

\begin{proposition}[Alternating threshold rounding]\label{prop:at}
Let $\Gamma$ be a finite Boolean template preserved by $\at$, of maximum arity $k\ge1$. Suppose the basic SDP has error at most $\eps$, where $0<\eps\le1/4$. There is a rounding with expected weak loss at most
\[
                      \frac{10k(k+1)}{\lfloor\log_4(1/\eps)\rfloor}.
\]
\end{proposition}
\begin{proof}
Put $J=\lfloor\log_4(1/\eps)\rfloor$, choose $j$ uniformly from $[J]$ and put $\tau=4^{-j}$. Use one standard Gaussian vector $g$ independent of $j$. For a variable with sign vector $v_i$ define
\[
       p_i=(1+\ip{v_i}{v_0})/2,\qquad d_i=\min(p_i,1-p_i),
       \qquad z_i=\tfrac12(v_i-\ip{v_i}{v_0}v_0).
\]
If $d_i\le\tau/2$, return the more likely bit. Otherwise return $\ones_{\{\ip g{z_i}>0\}}$. The norm squared of $z_i$ is $p_i(1-p_i)$, and the Gram matrix of these vectors on a constraint is the covariance of its local bits.

Fix a constraint with law $\lambda$ and local strong error $\delta$. Discard words outside the strong predicate and words disagreeing with any pin. The mass $r$ discarded satisfies
\begin{equation}
                    r\le\delta+\sum_{i:\,d_i\le\tau/2}d_i.
                    \label{eq:discard}
\end{equation}
If $r\ge\tau/4$ we charge unit error. Otherwise write $\lambda'$ for the conditional law on the remaining words, with mean $p'$. Each marginal changes by at most $r$, so for every unpinned bit both conditional probabilities are at least $\tau/4$.

The algorithm uses the original local covariances. For the analysis we first imagine rounding with the covariances of the conditioned law. The latter rounding always gives a weak word, but it cannot be implemented globally since different constraints may condition on different events.

\paragraph{Why the conditional Gaussian works.}
Let $Z'$ be a centered Gaussian with covariance that of $\lambda'$. It lies almost surely in the real span of differences of words of $\supp\lambda'$, and its unpinned entries are nonzero almost surely. The signs of these entries together with the pinned bits form a weak word. To see this, approximate the coefficients of the differences by rationals while preserving all the strict signs. Clear denominators, double the resulting integer vector and add a single word of $\supp\lambda'$. This is an alternating sum of an odd list of strong words, as in the proof of \Cref{lem:altweights}. In the unpinned positions positivity agrees with the sign test, while at every pin only the added word contributes. This proves the claim, including the case where all positions are pinned.

\paragraph{Comparing the two Gaussians.}
Using independent standard normal variables $G_x$ indexed by the local words, couple the scores of the algorithm and the conditional scores by
\[
       Z=\sum_x\sqrt{\lambda(x)}G_x(x-p),\qquad
       Z'=\sum_x\sqrt{\lambda'(x)}G_x(x-p').
\]
The first vector has the same joint law as the scores $\ip g{z_i}$ of the constraint. The coupling need only be made for one constraint at a time. Since $\sum_x(\sqrt{\lambda(x)}-\sqrt{\lambda'(x)})^2=2-2\sqrt{1-r}\le2r$, the triangle inequality gives
\[
           \norm{Z_i-Z'_i}_2\le\sqrt{2r}+r,\qquad
           \norm{Z'_i}_2\ge\sqrt{\tau/8}
\]
at unpinned positions. For two nonzero linear forms in standard Gaussians the probability of different signs is their angle divided by $\pi$. This is at most the distance between their coefficient vectors divided by the norm of the second. Indeed this is immediate for a ratio at least one, and otherwise the angle is acute with sine at most this ratio. Since $r<\tau/4\le1/16$, the ratio is at most $\sqrt{8}(\sqrt{2}+1/4)\sqrt{r/\tau}<5\sqrt{r/\tau}$ when $r>0$, and is zero when $r=0$. A union bound gives weak loss at most $5k\sqrt{r/\tau}$, valid also when $r\ge\tau/4$.

\paragraph{Summing before averaging.}
For any $d>0$, the sum $\sum_{j\in[J]:\,4^{-j}\ge2d}\sqrt{d/4^{-j}}$ is at most two. Indeed, if the sum is nonempty, its terms double and its last term is at most one. A bit of $d=0$ costs nothing. Similarly $\sum_{j=1}^J\sqrt{\delta/4^{-j}}\le2\sqrt{\delta/\eps}$ since $4^{-J}\ge\eps$. By \eqref{eq:discard} and subadditivity of the square root, the sum of the failure probabilities of the fixed constraint over the $J$ choices is at most
\[
                         10k\big(\sqrt{\delta/\eps}+k\big).
\]
Average over constraints using $\E\delta\le\eps$ and concavity, and divide by $J$.
\end{proof}

\begin{proof}[Completion of the proof of \Cref{thm:rates}]
The linear case and the two majority bounds were proved at the start of this section. For $\at$ without $\maj$, use \Cref{prop:at} and the lower bound following \Cref{cor:unbalanced}. With neither family, \Cref{thm:joint} gives the constant lower bound. The trivial upper bound is one. The guarantees for SDP solutions imply the upper bounds on $\gapfun$ by averaging. Appendix~\ref{sec:implement} gives the deterministic algorithms, including the case of a perfect input.
\end{proof}

\subsection{Two consequences of the classification}

\paragraph{Symmetry on the strong side.}
If only the strong predicates are symmetric, replace each $Q$ by the intersection of its coordinate permutations. Preservation is unchanged, since we can permute the arguments of all input words before applying an operation. For an upper bound, a weak assignment for the intersection works also for $Q$. In the other direction replace each constraint by all its permutations. This preserves strong satisfaction for each assignment and for the given local law. A failed intersection costs at least a $1/k!$ fraction of the constraints of the batch. Equalize batch sizes by duplication across arities. Thus the orders of both the gaps and the achievable losses in \Cref{thm:rates} apply also in this setting.

\paragraph{Adding equality.}
In the folded idempotent model one may also ask what happens on adjoining equality as an ordinary constraint that can be violated at the same cost as the others \cite{CJZ,BCGPZ}. Writing $\mathrm{EQ}_2=\{00,11\}$ in bit notation, the pair $(\mathrm{EQ}_2,\mathrm{EQ}_2)$ preserves both families and gives contact through $00,11$ and the forbidden output $01$. For symmetric templates the resulting loss therefore has square-root order whenever $\maj$ is present, even if it was linear or zero before. The logarithmic and constant orders are unchanged. This observation uses the availability of signed arguments to equality.

\section{An exact SDP rounding rule}\label{sec:linear}

The symmetric classification and the separation in \Cref{thm:main} both concern the behavior of $\gapfun$ near zero. We now want $\gapfun(0)=0$ and $\gapfun(0^+)>0$ for the same pair. By Section~\ref{sec:prelims}, the first requirement asks for a coloring that respects all perfect configurations. By \Cref{lem:finite}, the second will follow if some perfect configuration is violated on a constant fraction of its rotations by every measurable coloring. Any coloring respecting all copies of this particular configuration must therefore be nonmeasurable.

We begin with the exact requirement. A homogeneous linear identity holding on all strong words also holds among the vectors of any perfect SDP constraint. Projecting the vectors to a line therefore produces scalar solutions of a linear system. The difficulty is to turn scalars into signs without losing the identities needed by the weak predicate. We will choose the weak predicate so that it is enough to retain the first nonzero base-three digit, read from the least significant end.

\subsection{Rounding a rational solution}

\begin{definition}[Leading residue modulo three]\label{def:lead}
For $x\in\Q\setminus\{0\}$, its $3$-adic valuation $\nu_3(x)$ is the integer $d$ such that $x=3^d a/b$ with neither $a$ nor $b$ divisible by three. Define
\[
                    \lead(x)=a b^{-1}\pmod 3 ,
\]
where we identify $\F\setminus\{0\}$ with $\B$. Thus $\lead$ is odd and fixes both signs. For a rational number whose denominator is relatively prime to three, we denote its usual reduction modulo three by a bar. Notice that if $\bar x\ne0$ then $\lead(x)=\bar x$.
\end{definition}

For example, $\lead(6)=-1$ and $\lead(9)=1$, although both numbers reduce to zero modulo three. Dividing the pair $(6,9)$ by their common power of three gives $(2,3)$, whose reduction is $(-1,0)$. It records the required sign of the first coordinate and leaves the second unspecified. This is the reason for the following definition.

\begin{definition}[Extension of a word and the weak predicate $Q_M$]\label{def:extension}
For $w\in\B^k$ and $u\in\F^k$, we say that $w$ \emph{extends} $u$ if $w_s=u_s$ for every $s$ with $u_s\ne0$. For positive integers $k,d$, let $M$ be a rational $k\times d$ matrix with denominators prime to three and suppose that $\bar M$ has full column rank. Define
\[
        Q_M=\{w\in\B^k:\ w\text{ extends }\bar M y
                  \text{ for some }y\in\F^d\setminus\{0\}\}.
\]
\end{definition}

\begin{lemma}[Exact rounding from a rational column space]\label{lem:linear}
Suppose that $P\subseteq\B^k$ is contained in the column space of $M$ over $\Q$. Then $P\subseteq Q_M$, and the basic SDP decides $\fiPcsp(P,Q_M)$. Moreover, given any instance admitting a perfect SDP solution, one can find a weakly satisfying assignment in deterministic polynomial time.
\end{lemma}

\begin{proof}
We start with a simple observation. Suppose that $x=Mz$ for $z\in\Q^d$ and that all the entries of $x$ are nonzero. Let $a$ be the minimum of $\nu_3(z_j)$ over the nonzero entries of $z$. We can reduce $3^{-a}z$ modulo three to obtain a nonzero vector $y$. Then
\[
                    \overline{3^{-a}x}=\bar M y.
\]
At each nonzero entry of the right hand side, the left hand side is precisely $\lead(x_s)$. Thus $(\lead(x_s))_{s\in[k]}\in Q_M$. Applying this to $x\in P$ gives the first assertion.

Introduce a rational unknown $x_i$ for each variable $i$ and a separate vector of unknowns $z_C$ for each constraint $C$. We seek a solution of
\begin{equation}
             (x_{C,1},\ldots,x_{C,k})^\top=Mz_C\qquad(C\in\cC)
             \label{eq:system}
\end{equation}
in which all $x_i$ are nonzero. As before we interpret negations and constants literally. By the observation above, the assignment $i\mapsto\lead(x_i)$ will do.

Why does such a solution exist? Consider any perfect SDP solution. If $a^\top M=0$, then $a^\top w=0$ for every $w\in P$. Applying \eqref{eq:sdp} to a constraint $C$, we get
\[
       \Big\|\sum_{s=1}^k a_s v_{C,s}\Big\|^2
       =\E_{W\sim\lambda_C}\big[(a^\top W)^2\big]=0 .
\]
Choose a real linear functional $\ell$ with $\ell(v_0)=1$ and $\ell(v_i)\ne0$ for all $i$. This is possible since each unit vector excludes at most a proper affine hyperplane in the space of choices for $\ell$. Setting $x_i=\ell(v_i)$ ensures that the left hand side of \eqref{eq:system} is orthogonal to the left kernel of $M$ on every constraint. This gives a real solution in which no $x_i$ vanishes.

To actually find a rational solution, we need only Gaussian elimination on \eqref{eq:system}. Compute a rational particular solution $b_0$ and a rational basis $b_1,\ldots,b_r$ for the associated homogeneous system. Consider the solutions
\[
                        b_0+t b_1+\cdots+t^r b_r .
\]
For each $i\in V$, the coordinate corresponding to $x_i$ is a nonzero polynomial in $t$, since the coordinate is nonzero at some real solution. At most $r|V|$ values of $t$ are excluded. Trying the integers from $0$ through $r|V|$ suffices. The usual bit complexity bounds for rational linear systems, together with the polynomial bit length of these powers of $t$, give the running time claimed.
\end{proof}

In particular, the algorithm does not have to compute an exact SDP solution. If the system is inconsistent or a variable is forced to zero, the instance cannot be strongly satisfiable. Otherwise the rounding gives a weak solution. We make no claim that the algorithm recognizes SDP feasibility on instances outside the promise.

\subsection{What the linear system must enforce}

Here is the feature that guides the construction of $M$. We seek a rational orthogonal transformation $T$ that acts in one way on real vectors and has a prescribed reduction modulo three. The identity we shall use is
\begin{equation}
            (T^2 z)_1=(z_1-3z_2-\cdots-3z_8)/8.
            \label{eq:motivation}
\end{equation}
Over the reals this gives $\ip{e_1}{T^2 e_1}=1/8$. Over $\F$ the same identity says $(\bar T^2 z)_1=-z_1$. We would like two consecutive constraints, corresponding to two applications of $T$, to force opposite colors at a pair of points with inner product $1/8$. This cannot happen with high probability under random rotation. One can take many unit vectors all at this common inner product, and in any two-coloring at most slightly more than half their pairs can disagree.

There are two problems with trying to use just the eight coordinates of $T$. The first coordinate of the witness might be zero, in which case the weak predicate leaves the sign there unspecified. Also, two accepting constraints might use incompatible witnesses on their common entries. We address both issues by using $m$ copies of the eight coordinates and querying linear forms on their entries. A random rotation then gives a Boolean function on each of several cubes. Small low-degree Fourier coefficients of these functions suffice both to identify the witness and to ensure that enough entries of it are nonzero. We will use \Cref{lem:smooth} to verify this smallness.

\section{The predicate pair and its SDP solutions}\label{sec:construction}

We now build the matrix $M$ of \Cref{lem:linear}. Its input will consist of $m$ columns of length eight. The output has two halves. The first contains signed sums of entries of the input, and the second contains the same sums after the orthogonal transformation $T$ is applied to each column. The two halves are designed so that a second copy of the constraint can share one entire half with the first. Agreement on this overlap will allow us to use the identity for $T^2$.

\subsection{A pair of reflections}

Let $J$ be the $8\times8$ all-ones matrix, and set
\[
                    H=I-\tfrac14 J,\qquad
                    D=\diag(-1,1,\ldots,1),\qquad T=DH.
\]
The matrix $H$ negates the all-ones vector and fixes its orthogonal complement. The matrix $D$ negates just the first coordinate. In particular, $T$ is orthogonal, and its reduction $\bar T$ is invertible over $\F$. For $z\in\R^8$, write $s=\sum_i z_i$. Then
\[
           (Tz)_1=-z_1+s/4,\qquad \sum_i (Tz)_i=-s/2-2z_1.
\]
Applying the first identity once more gives $(T^2z)_1=z_1/2-3s/8$, as claimed in \eqref{eq:motivation}. We record the two consequences we shall use.
\begin{equation}
       \ip{e_1}{T^2 e_1}=\frac18,\qquad
       (\bar T^2 y)_1=-y_1\quad\text{for every } y\in\F^8.
       \label{eq:T}
\end{equation}

There is one more property of $T$ that is useful to us. Let $\Omega$ consist of the $70$ sign vectors of length eight with four positive entries and the two constant sign vectors. We call the former balanced vectors. Since $Ha$ is either $a$ or $-a$ for $a\in\Omega$, we have $Ta\in\B^8$. Also, $\Omega$ supports an unbiased pairwise independent distribution. With probability $7/8$ take a uniform word of weight four, and with probability $1/8$ take a uniform constant vector. Under the uniform weight-four distribution the expected product of two distinct entries is $-1/7$, as is seen by squaring the sum of the entries. Hence the mixture satisfies
\begin{equation}
                       \E a=0,\qquad \E aa^\top=I_8 .
                       \label{eq:local}
\end{equation}

\subsection{Specifying the two predicates}

A single strong word will use just one of the $m$ columns. A weak word, on the other hand, has to certify consistency with a whole matrix over $\F$. The following list of linear forms lets us access any entry of this matrix by changing just one of the selected positions.

For an integer $m\ge10$, let $p_0:[m]\to[8]$ be identically one. Let $\cP$ consist of $p_0$ and the $7m$ maps obtained from it by changing its value at one position. Given an $8\times m$ matrix $Z$, write
\[
          Z[p]=(Z_{p(1),1},\ldots,Z_{p(m),m})
               \quad\text{and}\quad
          \cL(Z)_{p,x}=\sum_{t=1}^m x_t Z_{p(t),t}
                        \qquad(p\in\cP,\ x\in\B^m).
\]
Thus, for each $p$, the corresponding part of $\cL(Z)$ lists the inner products of $Z[p]$ with all sign vectors. We use the same notation over $\Q$, $\R$ and $\F$, specifying the field when needed.

Consider the linear map
\begin{equation}
                 MZ=\big(\cL(Z),\cL(TZ)\big).
                 \label{eq:M}
\end{equation}
Its output has length $k=2(1+7m)2^m$. We view $M$ as a $k\times 8m$ matrix. Even its first half determines $Z$ over each of the three fields. Indeed, changing the sign of $x_t$ gives the entry $Z_{p(t),t}$ by taking a difference and dividing by $2x_t$. The maps in $\cP$ allow us to read every entry this way.

\begin{definition}[The predicate pair for the separation]\label{def:PQ}
The strong predicate $P$ consists of the words
\[
             \big(\cL(a e_\theta^\top),\cL((Ta)e_\theta^\top)\big),
             \qquad \theta\in[m],\quad a\in\Omega ,
\]
where $e_\theta$ is the $\theta$th unit vector in $\R^m$. The weak predicate $Q$ consists of all pairs of sign tables $(F,F')$ for which there exists a nonzero matrix $Y\in\F^{8\times m}$ such that
\[
        F\text{ extends }\cL(Y),\qquad
        F'\text{ extends }\cL(\bar T Y).
\]
We call $Y$ a \emph{witness} for the pair. The same $Y$ must work for both tables. We do not require uniqueness.
\end{definition}

More concretely, the two entries of a strong word indexed by $p,x$ are $x_\theta a_{p(\theta)}$ and $x_\theta (Ta)_{p(\theta)}$. Thus all entries are signs, and the strong words belong to the rational column space of $M$. The weak predicate is exactly $Q_M$. By \Cref{lem:linear}, this proves part~\ref{it:exact} of \Cref{thm:main} for every $m$.

The restriction to single changes of $p_0$ has two uses. It gives us access to all $8m$ entries of a witness using only $1+7m$ Boolean functions. It also ensures that every $Y[p]$ differs from the first row of $Y$ in at most one place. We will see in Section~\ref{sec:soundness} why this is helpful when some of the inner products vanish modulo three.

\subsection{An SDP configuration on the sphere}\label{sec:geometry}

To get a perfect SDP solution it is natural to represent each queried linear form by its normalized coefficient vector. We check that the strong words have a distribution whose first and second moments give exactly these vectors.

Write $\cM=\R^{8\times m}$, equipped with the inner product $\ip{A}{B}=\sum_{i,t}A_{it}B_{it}$, and put $n=8m$. We identify the unit sphere of $\cM$ with $\sph^{n-1}$. For each $p\in\cP$ and $x\in\B^m$ define a unit vector
\[
             u_{p,x}=\frac{1}{\sqrt m}\sum_{t=1}^m x_t E_{p(t),t},
\]
where $E_{it}$ has a one at position $(i,t)$ and zeros elsewhere. Our configuration $\cU$ consists of the following ordered $k$-tuple of unit vectors, indexed in the same order as the predicate.
\begin{equation}
                    \cU=\big((u_{p,x})_{p,x},(T^\top u_{p,x})_{p,x}\big).
                    \label{eq:configuration}
\end{equation}
In fact these are just the rows of $M$ divided by $\sqrt m$. Indeed
\[
       \cL(Z)_{p,x}=\sqrt m\,\ip{u_{p,x}}{Z}
       \quad\text{and}\quad
       \cL(TZ)_{p,x}=\sqrt m\,\ip{T^\top u_{p,x}}{Z}.
\]

\begin{lemma}[A perfect local distribution]\label{lem:local}
Writing $\cU=(u_s)_{s\in[k]}$, there is a distribution $\lambda$ supported on $P$ for which $W\sim\lambda$ satisfies
\begin{equation}
                 \E W_s=0,\qquad \E W_s W_t=\ip{u_s}{u_t}
                      \quad(s,t\in[k]).
                 \label{eq:moments}
\end{equation}
\end{lemma}

\begin{proof}
Choose $\theta$ uniformly from $[m]$ and $a$ independently according to \eqref{eq:local}. Take $Z=a e_\theta^\top$ and $W=MZ$. The $8m$ entries of $Z$ have mean zero, variance $1/m$ and are pairwise uncorrelated. The lemma follows from $W_s=\sqrt m\,\ip{u_s}{Z}$.
\end{proof}

Write $f(U\cU)=(f(Uu_s))_{s\in[k]}$ for a coloring $f:\sph^{n-1}\to\B$ and an orthogonal map $U$ of $\cM$. In the terminology of \Cref{def:color}, $f$ respects the copy $U\cU$ if $f(U\cU)\in Q$. \Cref{lem:local} puts all the vectors on the equator of a sphere in one more dimension. The following theorem concerns colorings of that equator itself.

\begin{theorem}[Arbitrary and measurable colorings]\label{thm:sphere}
For all sufficiently large $m$, the configuration $\cU$ and predicate $Q$ have the following two properties.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item There exists a coloring $f:\sph^{n-1}\to\B$ respecting every orthogonal copy of $\cU$. We may require $f(-v)=-f(v)$ for all $v$.
 \item For every measurable coloring $f:\sph^{n-1}\to\B$,
 \[
                     \Pr_{U\sim\OO(n)}[f(U\cU)\notin Q]\ge 1/20,
 \]
 where $U$ is Haar uniform. No condition on antipodal points is needed in this part.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of part \textup{(i)}]
Consider any finite collection of copies. Introduce one variable for each pair of antipodal points that occurs, using opposite literals at the two points. Assign the points themselves as SDP vectors and choose the truth vector in one additional orthogonal direction. By \Cref{lem:local}, the local moments agree. In particular, if two vectors are antipodal, the product of their signs has expectation $-1$, so their signs are opposite with probability one. The same reasoning applies to repeated vectors. Thus the local distributions are consistent with the choice of literals, and we have a perfect SDP solution.

The exact algorithm gives an antipodal coloring respecting the given finite collection. The space of all antipodal colorings is a closed subset of the compact product $\B^{\sph^{n-1}}$, and each copy imposes a closed condition on finitely many points. Compactness gives the result, as in \cite[Lemma~5.6]{BGS}.
\end{proof}

\begin{remark}\label{rem:basis}
One can also see the coloring directly from the rounding rule. Choose a totally ordered basis of $\cM$ as a vector space over $\Q$. Color a unit vector by $\lead$ of its first nonzero coefficient in this basis. For a fixed copy, let $b$ be the earliest basis element occurring in any of its points. The vector of $b$-coefficients of all the points lies in the rational column space of $M$, since
\[
                      Uu_s=\sum_{i,t} M_{s,(i,t)}\,U(E_{it}/\sqrt m).
\]
It is nonzero, though some coordinates can vanish. Take a rational preimage under $M$ and normalize it by a common power of three as in \Cref{lem:linear}. At each position where the reduction is nonzero, $b$ is the first basis element of that point, so its prescribed sign agrees with the coloring. There is no requirement at the remaining positions.
\end{remark}

We turn to part (ii). It suffices to consider Borel colorings. Indeed, a coloring measurable with respect to the completed spherical measure agrees almost everywhere with a Borel coloring. Since every $Uu_s$ is uniform and there are only finitely many positions, the two colorings have the same acceptance probability.

\section{Why a measurable coloring fails}\label{sec:soundness}

We prove part \textup{(ii)} of \Cref{thm:sphere}. Fix a measurable coloring $f$ of the sphere of $\cM$. We may take a Borel version, since each of the finitely many points in a random copy is marginally uniform. We will compare two copies sharing half their entries. If both are accepted, the shared entries should tell us how the witness for one copy determines the witness for the next.

For $U\in\OO(n)$ define the table $F_U$ and another orthogonal map $U'$ by
\[
                  F_U(p,x)=f(Uu_{p,x}),\qquad U'(Z)=U(T^\top Z).
\]
In this notation the colors on $U\cU$ are precisely $(F_U,F_{U'})$. On the copy given by $U'$ they are $(F_{U'},F_{U''})$. Thus the two copies have an entire table in common.

Suppose that both pairs belong to $Q$, with witnesses $Y$ and $Y'$. We would like to conclude that $Y'=\bar T Y$, since $F_{U'}$ extends both $\cL(Y')$ and $\cL(\bar T Y)$. To see the difficulty, observe that the coordinate function $x\mapsto x_1$ agrees with both $x_1$ and $-x_1+x_2$ over $\F$ whenever the respective expression is nonzero. The next lemma shows that any such ambiguity forces correlation with a parity on at most three coordinates.

\subsection{Recovering a witness from its nonzero values}

\begin{definition}[Fourier coefficients and regularity]\label{def:regular}
For $F:\B^m\to\R$ and $S\subseteq[m]$, put $\chi_S(x)=\prod_{i\in S}x_i$ and $\widehat F(S)=\E_x[F(x)\chi_S(x)]$ for uniform $x\in\B^m$. We call $U$ \emph{regular} for the coloring $f$ if each function $F=F_U(p,\cdot)$, $p\in\cP$, satisfies
\begin{equation}
                  |\widehat F(S)|<1/10
                    \qquad\text{for every }1\le |S|\le3 .
                  \label{eq:small}
\end{equation}
\end{definition}

The Fourier coefficients are real. For $v\in\F^m$ we say that a sign-valued $F$ extends the linear form $v\cdot x$ if $F(x)=v\cdot x$ whenever the latter is nonzero modulo three. Thus the next lemma uses real correlations to deduce uniqueness of a linear form over $\F$.

\begin{lemma}[Uniqueness of a nonzero linear form]\label{lem:unique}
Suppose $F$ satisfies \eqref{eq:small}. There is at most one \emph{nonzero} $v\in\F^m$ such that $F$ extends $v\cdot x$. If such a $v$ exists, its support has size at least four.
\end{lemma}

\begin{proof}
We first rule out small supports. Suppose that $\supp(v)=S$, where $1\le |S|\le3$. There is a fixing $x_S=a$ on which the form is nonzero, since changing one sign in $S$ changes its value. On the two subcubes $x_S=a$ and $x_S=-a$, the function $F$ must therefore be constant with opposite values. On the other hand,
\[
 \big|\E[F\mid x_S=a]-\E[F\mid x_S=-a]\big|
       \le 2\sum_{\varnothing\ne A\subseteq S}|\widehat F(A)|<2,
\]
a contradiction.

Now suppose that $F$ extends both $v\cdot x$ and $z\cdot x$ for nonzero $v,z$. Put $w=v+z$. The observation we will use is that
\begin{equation}
        w\cdot x=0\quad\Longrightarrow\quad v\cdot x=z\cdot x=0
                      \qquad (x\in\B^m).
        \label{eq:zeros}
\end{equation}
Otherwise $F(x)$ would be required to take two opposite values. In particular $w\ne0$. By changing signs of input coordinates we may assume that $w$ is one on its support $A$. This preserves the magnitudes of all Fourier coefficients.

Suppose first that $|A|\ge2$. We can make the signs in $A$ sum to zero modulo three by using opposite pairs and, if $|A|$ is odd, one triple of equal signs. Since the other signs are completely free, \eqref{eq:zeros} implies that $v$ and $z$ vanish off $A$. We have already proved that $|A|\ge4$ in this case. Choose an integer $1\le j<|A|$ with $2j\equiv |A|\pmod 3$. Every choice of $j$ positive signs in $A$ makes $w\cdot x=0$. Interchanging a positive and a negative sign and applying \eqref{eq:zeros} before and after the interchange shows that the corresponding entries of $v$ are equal. Thus $v$ and $z$ are nonzero multiples of $w$. As their sum is $w$, both must equal $-w$.

It remains to consider $w=e_i$. Since $v\cdot x+z\cdot x=x_i$, one of the two forms must equal $x_i$ unless both equal $-x_i$. Consequently
\[
          \Pr[F(x)\ne x_i]\le \Pr[(v+e_i)\cdot x=0].
\]
For any $a\in\F^m$ with $d$ nonzero entries we have
\begin{equation}
                 \Pr[a\cdot x=0]=\frac{1+2(-1/2)^d}{3}.
                 \label{eq:mass}
\end{equation}
Indeed, if $\omega$ is a primitive cube root of unity, then $\E[\omega^{a\cdot x}]=(-1/2)^d$, and the same holds with $\omega$ replaced by $\omega^2$. Here $v+e_i$ has at least three nonzero entries, so the probability is at most $3/8$. This gives $\widehat F(\{i\})\ge1/4$, contradicting \eqref{eq:small}.
\end{proof}

\begin{corollary}[Recovery of the witness matrix]\label{cor:read}
Suppose every function $x\mapsto F(p,x)$, $p\in\cP$, satisfies \eqref{eq:small}. If $F$ extends $\cL(Y)$ for a nonzero $Y\in\F^{8\times m}$, then $Y$ is unique and its first row has at least four nonzero entries.
\end{corollary}
\begin{proof}
If the first row were zero, choose a nonzero entry $Y_{it}$ and change $p_0$ at $t$ to $i$. The resulting $Y[p]$ would have support one, contradicting \Cref{lem:unique}. Applying the lemma to $p_0$ now shows that the first row has support at least four. Each $Y[p]$ differs from this row in at most one coordinate and is therefore nonzero. \Cref{lem:unique} determines it uniquely. Taken together, these vectors determine every entry of $Y$.
\end{proof}

\subsection{A Fourier estimate for a randomly rotated cube}\label{sec:analysis}

To use \Cref{cor:read}, we must show that a random rotation makes all the Fourier coefficients in \eqref{eq:small} small, uniformly over the original measurable coloring. The following estimate applies to any nonempty Fourier coefficient.

\begin{lemma}[Fourier moments on a randomly rotated cube]\label{lem:moment}
Let $v_1,\ldots,v_m$ be orthonormal vectors in $\R^n$, $n\ge m$, let $f:\sph^{n-1}\to[-1,1]$ be Borel, and let $U$ be Haar uniform in $\OO(n)$. Define
\[
                  g_U(x)=f\left(U\left(m^{-1/2}\sum_{i=1}^m x_i v_i\right)\right),
                        \qquad x\in\B^m .
\]
For each integer $q\ge1$ and each nonempty $S\subseteq[m]$,
\[
                       \E_U|\widehat g_U(S)|^{2q}\le C_q m^{-q}.
\]
\end{lemma}

\begin{proof}
Put $\ell=2q$. Take $\ell$ independent uniform points $x^1,\ldots,x^\ell$ of $\B^m$. Their normalized images in the span of the $v_i$ have Gram matrix $H_{ab}=m^{-1}\sum_i x^a_i x^b_i$. Expanding the moment and averaging first in $U$ gives
\[
                 \E_U|\widehat g_U(S)|^{2q}=
                      \E_{x^1,\ldots,x^\ell}\left[\orb(H)\prod_{a=1}^{\ell}\chi_S(x^a)\right],
\]
where all $\ell$ functions in \eqref{eq:orb} are $f$. Choose $j\in S$ and expose all signs except $\xi_a=x_j^a$, $a\in[\ell]$. In the off-diagonal coordinates we have
\[
                      H=H_0+m^{-1}(\xi_a\xi_b)_{a<b},
\]
keeping the diagonal equal to one. Apart from a fixed sign, the character factor still to be averaged is $\prod_a\xi_a$.

Take a small closed box around $I_\ell$ in the positive definite region. With probability $1-\exp(-\Omega_q(m))$, $H_0$ is in the half-sized box, by Hoeffding's inequality applied entry by entry. On the exceptional event we use $|\orb(H)|\le1$. Otherwise apply \Cref{lem:smooth} with $r=q$. For all sufficiently large $m$, the Taylor polynomial of $\orb$ at $H_0$ through total degree $q-1$ approximates $\orb(H)$ to within $O_q(m^{-q})$, uniformly in all the signs. Every monomial of degree at most $q-1$ in the increments involves at most $2q-2$ of the $\xi_a$. After multiplication by $\prod_a\xi_a$ its expectation is zero. Only the remainder contributes. Increasing $C_q$ handles the finitely many small $m$, since $|\widehat g_U(S)|\le1$.
\end{proof}

The estimate with $q=5$ suffices. There are $O(m^4)$ coefficients to control, so a bound $O(m^{-5})$ on the failure probability for each one permits a union bound. Note that the positive definite matrices used in this argument have order ten. The Gram matrix of the entire constraint has order $2(1+7m)2^m$ and rank $8m$.

\subsection{Two consecutive constraints}

\begin{proof}[Proof of \Cref{thm:sphere}\textup{(ii)}]
We first show that a random $U$ is regular in the sense of \Cref{def:regular} with high probability. For each $p$, the matrices $E_{p(t),t}$, $t\in[m]$, are orthonormal. By \Cref{lem:moment} with $q=5$ and Markov's inequality, any given Fourier coefficient in \eqref{eq:small} has probability $O(m^{-5})$ of having magnitude at least $1/10$. There are only $O(m^4)$ choices of $p$ and $S$ together. Consequently for every sufficiently large $m$ we have
\begin{equation}
                       \Pr_U[U\text{ is not regular}]\le 1/100 .
                       \label{eq:regular}
\end{equation}

Suppose now that $f$ respects a random copy of $\cU$ with probability at least $19/20$. As $U'$ is also Haar uniform, with probability at least
\[
                    1-2(1/20+1/100)=22/25
\]
both $U$ and $U'$ are regular and $f$ respects both copies. Fix such a $U$. Let $Y$ be a witness for $(F_U,F_{U'})$ and $Y'$ a witness for $(F_{U'},F_{U''})$. The common table $F_{U'}$ extends both $\cL(\bar T Y)$ and $\cL(Y')$. Since $\bar T$ is invertible, both matrices are nonzero. By regularity of $U'$ and \Cref{cor:read},
\[
                              Y'=\bar T Y.
\]

Let $v=Y[p_0]$ be the first row of $Y$. By regularity of $U$ and the same corollary, $v$ has at least four nonzero entries. For every $x$ with $v\cdot x\ne0$, we have
\[
             F_U(p_0,x)=v\cdot x,\qquad
             F_{U''}(p_0,x)=(\bar T^2Y)[p_0]\cdot x=-v\cdot x,
\]
where we used \eqref{eq:T} in the last equality. By \eqref{eq:mass} the fraction of such $x$ is at least $5/8$. Averaging also over $U$, we conclude that
\begin{equation}
             \Pr_{U,x}\big[f(Uu_{p_0,x})\ne f(U''u_{p_0,x})\big]
                  \ge \frac{22}{25}\cdot\frac58=\frac{11}{20}.
             \label{eq:disagree}
\end{equation}

For each fixed $x$, however, the two points in \eqref{eq:disagree} form a uniform pair at inner product $1/8$. Indeed, $u_{p_0,x}=e_1 x^\top/\sqrt m$, so this follows from the other identity in \eqref{eq:T}. Take $32$ unit vectors with all pairwise inner products $1/8$. Such vectors exist since their Gram matrix $(7I+J)/8$, with $J$ now of order $32$, is positive definite and $n\ge32$. Apply a common Haar uniform orthogonal map to these vectors. Every pair has the distribution in question. In any two-coloring at most $16^2$ of the $\binom{32}{2}$ pairs have different colors. Averaging gives an upper bound of $16/31$ on the probability in \eqref{eq:disagree}, contradicting $16/31<11/20$.
\end{proof}

\subsection{Completion of the separation}

\begin{proof}[Proof of \Cref{thm:main} and \Cref{cor:hard}]
Choose $m\ge10$ sufficiently large for \eqref{eq:regular}.\footnote{The requirement that $m$ be sufficiently large arises from our Fourier moment argument. A separate combinatorial argument using Hadamard matrices shows that $m=20$ suffices for the same separation, giving a predicate pair of arity $295{,}698{,}432$. We omit the details here.} This fixes the pair $(P,Q)$ once and for all. Part~\ref{it:exact} of the theorem was proved by \Cref{lem:linear}. For part~\ref{it:gap}, take the vectors of \eqref{eq:configuration} with an additional orthogonal truth direction. \Cref{lem:local} gives the required local distribution and \Cref{thm:sphere}\textup{(ii)} gives weak loss at least $1/20$ for every Borel coloring.

The vectors are distinct, although some are antipodal. In the first half the support and signs determine $(p,x)$, the second half is its orthogonal image, and across the two halves a column of a first-half matrix has one nonzero entry whereas a column of a second-half matrix has eight. Apply the ordinary case of \Cref{lem:finite}, using a \emph{common} partition with no antipodal identifications. Taking $\eta=1/100$ gives finite instances of per-constraint SDP loss at most $\eps$ and weak value at most $1-1/20+1/100=24/25$. They also serve as hard instances when negations and constants are allowed. Finally apply \Cref{lem:hard} with $\gamma=1/25$ and $\beta=1/50$.
\end{proof}

The exact and approximate conclusions of \Cref{thm:main} concern different inputs to the same basic SDP. Each finite system at value one can be rounded by solving rational linear equations. The measurable obstruction appears when a finite partition represents all directions of a sphere. The partition incurs arbitrarily small SDP error, while every assignment to its cells still gives a measurable coloring and hence has constant weak loss. The smoothness of spherical averages enters the lower bound on weak loss through \Cref{lem:moment}.

\paragraph{Further questions.}
Theorems~\ref{thm:rates} and~\ref{thm:main} concern two different aspects of \eqref{eq:gapcurve}. In the symmetric setting we determined its order for positive $\eps$. Our last example shows a discontinuity at zero even for a single predicate pair. What is the smallest arity of a Boolean predicate pair with this separation? More generally, under what structural conditions does exact SDP decision imply robust satisfiability?

For the spherical problem, the least eigenvalue describes common exponents for nondegenerate configurations. For a singular Gram matrix, positive exponents cannot give \eqref{eq:rhc} for arbitrary nonnegative functions with an error tending to zero, by the one-coordinate Gaussian limit. Indeed for any fixed realization $z_i$ embedded in $\R^n$, the first coordinates after rotation have the law of $(\ip{z_i}{N}/\norm N)_i$ with $N\sim N(0,I_n)$, and $\norm N/\sqrt n\to1$ in probability. The truncated exponential tests therefore force \eqref{eq:exponents} also when $G$ is singular. Colorings constrained by negation or evaluated repeatedly by a common function can still be studied, as the examples in this paper show. It would be useful to characterize the singular configurations for which every measurable folded coloring realizes a prescribed pattern with probability bounded away from zero.

\section*{Provenance and use of AI}
\addcontentsline{toc}{section}{Provenance and use of AI}
\begingroup
\small
\setlength{\baselineskip}{11pt}
\setlength{\parskip}{1pt}
In our earlier paper~\cite[Section~5]{GLms}, we mentioned two ideas developed here. GPT-6.2 Astra (OpenAI) suggested using Gaussian comparison to treat arbitrary positive definite Gram matrices and using several witness distributions per predicate pair to prove a joint sphere Ramsey theorem.

We had planned to study the proofs further and refine the exposition before posting. Recent interest in the BGS conjecture, particularly Elahi's independent work~\cite{Elahi}, prompted us to share this version now.

We used ChatGPT 6.3 Astra (OpenAI) to draft the manuscript, including the statements and proofs of the main results. We also used it to check individual proof steps and verify finite examples computationally. We then used Gemini Neon (Google) to refine the exposition in the abstract and introduction. No complete human verification or peer review of this manuscript is claimed.
\par\endgroup

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}

\clearpage
\appendix

\section{Further applications to Boolean predicates}\label{sec:applications}

We give four applications of the geometric criteria. The first two use balanced laws. They illustrate the gain from allowing general positive definite Gram matrices and from choosing the exponents separately. We next allow biased marginals and finally give a sufficient condition for a perfect gap even when the Gram matrix is singular.

\subsection{The five-ary predicates of Austrin, H\aa stad and Martinsson}

Austrin, H\aa stad and Martinsson (AHM) call a predicate \emph{promise-useful} if some $P\subseteq Q\subsetneq\B^k$ gives a tractable exact promise problem, under their convention allowing negations. They exhibit 59 equivalence classes of five-ary predicates that their tractability and hardness criteria do not classify \cite[Section~6.3 and Appendix~B.3]{AHM}. Predicates are equivalent here under permutations and independent sign changes of the coordinates. Their Tables~21 and~22 give the nine minimal and seven maximal representatives, with respect to inclusion up to these equivalences. Guruswami and Li \cite[Section~4]{GLms} applied the balanced inductive criterion to specified rows of these tables. Peng \cite[Section~4.2]{Peng} subsequently reported a classification of the exact problem on all these predicates. We consider the quantitative robust problem and do not use that classification.

\begin{corollary}[The five-ary classes]\label{cor:59}
For each of the $59$ classes, for every $P$ in the class, and for every proper $Q\supseteq P$, the conclusion of \Cref{thm:balanced} holds with weak loss at least $D_Q\,2^{-81}-\eta$, for any $\eta>0$. Exactly $24$ of the $59$ classes have no balanced positive definite inductive witness under any signed permutation.
\end{corollary}

\begin{proof}
It suffices for the loss bound to consider the nine minimal predicates. Enlarging $P$ preserves a given witness, and signed permutation sends its Gram matrix to an orthogonally conjugate one, permuting the exponents as appropriate. \Cref{tab:ahm} gives the necessary data. We use the bit conventions of \cite{GLms}, namely $0=+1$ and $1=-1$. To save space in the table, a word is represented by the integer having that five-bit binary expansion, with leading zeros restored. Thus $3$ stands for $00011$. In the order indicated, the digits in the next column are the positive weights, to be divided by their sum.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}cllc@{}}
\toprule
AHM row & Strong words (in binary order, encoded as integers) & Weights & $\det G$\\
\midrule
1 & 3, 13, 14, 19, 20, 24 & \texttt{111111} & $16/81$ \\
2 & 6, 7, 9, 13, 14, 19, 20, 24 & \texttt{11111212} & $464/3125$ \\
3 & 7, 9, 10, 13, 14, 19, 20, 24 & \texttt{11111221} & $512/3125$ \\
4 & 6, 9, 12, 13, 14, 19, 20, 24 & \texttt{11111311} & $336/3125$ \\
5 & 6, 10, 13, 15, 16, 19, 20, 24 & \texttt{11211211} & $512/3125$ \\
6 & 6, 9, 13, 14, 17, 19, 20, 24 & \texttt{11121211} & $464/3125$ \\
7 & 7, 10, 13, 14, 17, 19, 20, 24 & \texttt{11111111} & $1/8$ \\
8 & 7, 11, 12, 13, 14, 17, 18, 19, 20, 24 & \texttt{1132222311} & $1024/19683$ \\
9 & 7, 8, 12, 14, 15, 16, 17, 19, 23, 24 & \texttt{1111111111} & $256/3125$ \\
\bottomrule
\end{tabular}
\caption{Balanced laws for the nine minimal predicates in \cite[Table~21]{AHM}.}\label{tab:ahm}
\end{table}

Here are details for checking the certificates. Convert each binary word to its sign vector $w$, and set $G=\sum_w d_w ww^\top/\sum_w d_w$, where $d_w$ is its integer weight. Directly, $\sum_w d_w w=0$ on each row. On every row except the eighth, $14G-I$ is positive definite, as one may check using its five leading principal minors. Thus we may take $p_i=1/14$ and $\sum_i1/p_i=70$.

On row 8 put $v=(3,2,2,1,1)$ and $p_i=1/(9v_i)$. The leading principal minors of $54(G-\diag(p))$ are
\[
                         52,\quad888,\quad14364,\quad301644,\quad0 .
\]
The leading block of order four is positive definite, and its scalar Schur complement is zero. This verifies \eqref{eq:exponents} and gives $\sum_i1/p_i=81$. This sum is optimal on row 8 among all choices of law and exponents in \Cref{thm:balanced}. Indeed, every word on the row satisfies $(v\cdot w)^2=1$, and therefore
\[
             \sum_i p_i v_i^2\le v^\top Gv=1,\qquad
             \sum_i1/p_i\ge\frac{(\sum_i v_i)^2}{\sum_i p_i v_i^2}\ge81 .
\]
For comparison, any common exponent satisfies $p\le 1/\norm v^2=1/19$ on this row. The weights $(5,5,12,8,8,8,8,12,5,5)$ attain that common exponent, since the leading minors of $19G-I$ are $18,128,846,6345,0$. The distinction is between loss bounds with exponents $81$ and $95$.

For the last assertion we give both the verification method and its complete counts. Form all intermediate predicates between a signed permutation of a minimal row and a maximal row, and retain one representative per signed-permutation class. For each signed coordinate order, impose on weights $\lambda_w$ the linear equations for normalization, balance, and
\[
             \sum_w\lambda_w w_i(w_j-w_{j'})=0
                      \qquad (i<j,\ i<j')
\]
in the chosen signs and order. Enumerate the vertices of the polytope defined by these equations and $\lambda_w\ge0$. This requires only rational elimination. If the affine solution space has dimension $d$, set $d$ independent nonnegativity constraints tight in every possible way and retain feasible solutions. The union of the supports of the vertices is the set of all words that can receive positive weight. Its span is all of $\R^5$ exactly when a feasible $G$ is positive definite, since the average of the vertices realizes the union. The resulting counts by size are as follows.
\[
\begin{array}{c|rrrrrrr|r}
 |P| &6&7&8&9&10&11&12&\text{total}\\\hline
 \text{with a positive definite inductive witness}&1&3&7&8&9&5&2&35\\
 \text{without a positive definite inductive witness}&0&0&5&8&9&2&0&24
\end{array}
\]
Among the nine minimal predicates the ones without a positive definite inductive witness are rows $2,4,5,6,7,9$. Allowing signs when making this comparison matters. For example, the uniform law on row 1 becomes inductive in the signed order $(2,3,-1,-4,-5)$.
\end{proof}

\paragraph{One example by hand.}
Consider row 4. Solving the balance equations in the given word order gives weights
\[
           (b,a,\tfrac12-2a-2b,b,a,\tfrac12-a-b,a,b).
\]
Put $c=1-4a-4b\ge0$. A full-rank law requires $a,b>0$, since at most five vectors remain if either is zero, and their weighted sum vanishes. The off-diagonal magnitudes of $G$ are $1-4b$ at pairs $12,35$, and $1-4a$ at pairs $13,24$. All others are $c$. In every row, some off-diagonal entry has magnitude $c$ and another has strictly larger magnitude. Thus no row can be first in an inductive ordering, even after sign changes.

\subsection{An infinite family with loss close to that of a random assignment}

If a constraint has $k$ distinct variables, a uniform random assignment violates it with probability $D_Q/2^k$. When the strong predicate supports a balanced pairwise independent law, one has $G=I$ and \Cref{thm:balanced} recovers this probability up to an arbitrarily small additive error. Related results on the usefulness of predicates supporting pairwise independence are due to Austrin and H\aa stad \cite{AH}. We now give a family in which pairwise independence is impossible but the guaranteed violation probability approaches the same bound multiplicatively.

\begin{proposition}\label{prop:almostrandom}
For every power of two $M\ge2$, there is a predicate $P$ of arity $k=M^2+4$, with $4M^2$ accepting words, for which
\[
                  \gamma(G,p,Q)
                    =2^{-4/(M-1)}\,D_Q\,2^{-k}
                      \qquad\text{for every proper }Q\supseteq P
\]
for a common choice of balanced law and exponents in \Cref{thm:balanced} for folded instances. No balanced law on $P$ has an inductive Gram matrix up to signed permutation.
\end{proposition}

\begin{proof}
The coordinates consist of $z_1,z_2,z_3,z_4,c$ and $L=M^2-1$ further signs $u_j$. Our strong words will satisfy
\begin{equation}
              z_1z_2=z_3z_4=A,\qquad z_1z_3=z_2z_4=c,\qquad
              1+\sum_{j=1}^L u_j=MA .
              \label{eq:sparse}
\end{equation}
For any balanced law these equations force $\E z_1z_2=\E z_3z_4=1/M$ and $\E z_1z_3=\E z_2z_4=0$. The principal submatrix on the first four variables has a zero and a nonzero off-diagonal entry in each row. It cannot be inductive in any signed order. Inductivity is inherited by principal submatrices, so this also rules it out for the full matrix.

To obtain many uncorrelated $u_j$ with the desired sum, write $M=2^d$, take independent uniform $s,t\in\mathbb F_2^d$, and set
\[
    A=(-1)^{s\cdot t},\qquad
    u_{a,b}=(-1)^{a\cdot b+a\cdot s+b\cdot t}
               \quad\big((a,b)\in(\mathbb F_2^d)^2\setminus\{(0,0)\}\big).
\]
The $u_{a,b}$ are distinct nonconstant characters up to sign. Hence they are unbiased and pairwise uncorrelated. Summing first over $a$, including the constant term, gives $1+\sum u_{a,b}=M(-1)^{s\cdot t}$. In particular $\E A=1/M$.

Independently take two uniform signs $X,Y$, set $(z_1,z_2,z_3,z_4)=(X,XA,Y,YA)$ and $c=XY$. Let $P$ be the support of this law. The signs $u_{a,0},u_{0,b}$ determine $s,t$, and $z_1,z_3$ recover $X,Y$. Thus $P$ has exactly $4M^2$ words. Its Gram matrix is the identity except for the two pairs $12$ and $34$, both of correlation $1/M$. To verify this, average over $X,Y$ for all pairs involving one of the five distinguished positions, and use character orthogonality for pairs of $u$'s.

Take $p_i=1-1/M$ in the four distinguished $z$ positions and $p_i=1$ elsewhere. Each nonidentity $2\times2$ block has least eigenvalue $1-1/M$, so \eqref{eq:exponents} holds. The reciprocal exponents sum to $k+4/(M-1)$ as claimed. With the best \emph{common} exponent for this law the sum would instead be $k+k/(M-1)$.
\end{proof}

In particular, for each fixed $M$ the hardness statement obtained from \Cref{lem:hard} permits an arbitrarily small additional additive loss in this bound. The multiplier tends to one as $M\to\infty$. This conclusion does not assert that a fixed member of the family is approximation resistant at the exact random threshold.

\subsection{Biased local distributions}

The balanced test uses the equator, where foldedness fixes both color densities. For a local mean $\mu_i\ne0$, the corresponding SDP vector lies on a different latitude. There is still useful information if we can arrange that several positions, possibly in different tests, use the same latitude.

Write $C=\conv(P)$. Suppose $C$ is full dimensional and $\mu\in\intr C$. Then there is a law on $P$ of mean $\mu$ with positive mass on every word, by the same small-mixture argument as in \Cref{cor:interior}. Its centered covariance $\Sigma$ is positive definite, since otherwise some nonzero linear form is constant on the affinely spanning support. In particular $|\mu_i|<1$. Set $s_i=\sqrt{1-\mu_i^2}$ and $H_{ij}=\Sigma_{ij}/(s_i s_j)$. The matrix $H$ is a positive definite correlation matrix. If the $z_i$ realize $H$ on the equator, then
\[
                        u_i=\mu_i v_0+s_i z_i
\]
realize both the first and second moments of the law.

For each of several candidate mean vectors we will try to force a forbidden word. The same latitude must have the same more frequent sign in every test, with ties broken consistently. In this subsection it is convenient to index a latitude by the sign mean $t$, corresponding to $q=(1+t)/2$ in \Cref{def:latitude}.

\begin{definition}[Agreement at a mean vector]\label{def:agreement}
Given mean vectors $\mu^1,\ldots,\mu^L$, choose a sign $\chi(t)$ for each positive $t$ among the $|\mu_i^a|$ and set $\chi(-t)=-\chi(t)$. A word $b$ agrees with $\chi$ at $\mu^a$ if $b_i=\chi(\mu_i^a)$ whenever $\mu_i^a\ne0$. Zero coordinates place no restriction.
\end{definition}

\begin{proposition}[Several biased tests]\label{prop:lat}
Let $C=\conv(P)$ be full dimensional and let $\mu^1,\ldots,\mu^L\in\intr C$. Suppose that for every such choice of signs $\chi$ there is an $a$ and a forbidden word agreeing with $\chi$ at $\mu^a$. Then $\fPcsp(P,Q)$ is UG-hard to approximate robustly. More precisely, choose full-support laws as above and let $p^a_i>0$ satisfy $H^a\succeq\diag(p^a_i)$. For any $\eps,\eta>0$ there are finite instances with per-constraint SDP error at most $\eps$ and weak loss at least
\[
                    \frac1L\min_{a\in[L]} 2^{-\sum_i1/p^a_i}-\eta .
\]
\end{proposition}

\begin{proof}
For any Borel folded coloring of the union of the relevant latitudes, choose a sign of measure at least $1/2$ on each positive latitude. Under negation its sign reverses at the negative latitude, and at zero both signs have measure $1/2$. Take $a,b$ supplied by the hypothesis. In each position the required color has equatorial density at least $1/2$ under the parametrization $z\mapsto\mu_i^a v_0+s_i z$. Apply \eqref{eq:density} to $H^a$ and these sets. Averaging uniformly over the $L$ tests incurs the factor $1/L$. Fix a sufficiently large equator and apply Lemmas~\ref{lem:finite} and~\ref{lem:hard}. Positive definite centered covariance ensures distinctness even up to sign in each test. All statements about measurability refer to the measures on the respective latitudes.
\end{proof}

\begin{corollary}[A facet through the origin]\label{cor:facet}
Suppose $C$ is full dimensional, $c\ne0$, $C\subseteq\{x:c\cdot x\ge0\}$, and $0$ belongs to the relative interior of the facet $C\cap c^\perp$. For the folded problem \emph{without constants} the following alternatives hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If there exist forbidden words $b,b'$ and indices $i,j$ with $c_i b_i>0$ and $c_j b'_j<0$, robust approximation is UG-hard. This hardness holds also if constants are allowed.
\item In every other case there is a polynomial-time robust algorithm.
\end{enumerate}
\end{corollary}

\begin{proof}
There is a neighborhood of zero in which the halfspace $c\cdot x\ge0$ is the only active facet inequality. In case (i), choose $t>0$ small enough that both $tb_i e_i$ and $-tb'_j e_j$ are in $\intr C$. If $\chi(t)=+1$, the first mean agrees with $b$, and if $\chi(t)=-1$, the second agrees with $b'$. \Cref{prop:lat} applies. Every balanced law in this example has support in $c^\perp$.

In case (ii), either all forbidden words satisfy $c_i b_i\le0$ for every $i$, or they all satisfy $c_i b_i\ge0$ for every $i$. In the first case no odd majority of strong words can equal a forbidden word, by taking the inner product with $c$ of their sum. In the second case the same argument applies to the target $-Q$. In particular $P\subseteq -Q$ by applying the assertion to a single strong word. Run the majority algorithm for $(P,-Q)$ and complement the output assignment. As no constants occur, this complements every literal and gives the promised weak value for $Q$.
\end{proof}

\paragraph{An ordinary example solvable exactly by parity.}
For unsigned constraints there is a simpler biased test. If $t\ones\in\intr C$ for some $-1<t<1$, all the positions can use a common latitude. In any coloring, one of the colors has density at least $1/2$ on this latitude. If $Q$ omits both constant tuples, \eqref{eq:density} gives a constant lower bound on the weak loss there, and Lemmas~\ref{lem:finite} and~\ref{lem:hard} apply without negations. If $Q$ contains a constant tuple, a constant assignment already solves every instance.

Here is an explicit family where there is no full-rank balanced law, yet this unsigned result applies. Take $k$ divisible by eight, put $s=k/2$, and index positions by $\Z/k\Z$. Let
\[
                    S=\{0,1,\ldots,s-2\}\cup\{s\}.
\]
The strong words have positive sets equal to the $k$ cyclic translates of $S$, together with one more word $w=(-,-,+,\ldots,+)$. Take $Q$ to be the not-all-equal relation. The cyclic words have coordinate sum zero, and their uniform average is zero. Their linear span is the hyperplane $\sum_i x_i=0$. Indeed the nonconstant Fourier eigenvalues of the circulant sign matrix are twice $\sum_{a\in S}z^a$ for nontrivial $k$th roots $z$ of unity. This sum equals $1-z^{-1}$ if $z^s=1$, and $(1+z^2)/(z(1-z))$ if $z^s=-1$. Neither expression vanishes in its specified range, since $4$ divides $s$. Thus zero is in the relative interior of their convex hull in this hyperplane. Adding $w$ makes this a facet of a full-dimensional polytope. Since $\sum_i w_i>0$, every sufficiently small positive $t\ones$ is interior. The biased test proves robust hardness.

For exact satisfiability, use a linear system over $\mathbb F_2$. Every strong word has an odd number of positive entries among its even-indexed positions. For a cyclic translate this number is either $s/2+1$ or $s/2-1$, and for $w$ it is $s-1$. Both constant words have even count on those $s$ positions. Solving one odd-parity equation per constraint therefore gives a weak solution on every strongly satisfiable instance. This proves exact tractability but makes no claim that the basic SDP decides the problem.

Appendix~\ref{sec:frames} gives a version of the analytic argument for finite domains, where each variable is represented by several label vectors. We end this appendix with a perfect gap criterion for certain singular configurations.

\subsection{A perfect SDP gap for some singular configurations}\label{sec:span}

There is a useful case in which a balanced distribution gives a perfect gap even when its second moment matrix is singular. It suffices that one forbidden word belongs to the linear span of its support.

\begin{proposition}[A forbidden word in the span]\label{prop:span-gap}
Let $\lambda$ be a distribution on $P\subseteq Q\subseteq\B^k$ with $\E_\lambda x=0$. If some $b\in\B^k\setminus Q$ belongs to $\operatorname{span}_{\R}(\supp\lambda)$, there is a finite instance with negations, using no constants, for which $\sdp_P=1$ and $\val_Q<1$.
\end{proposition}

\begin{proof}
Write $x_1,\ldots,x_t$ for the words in the support. We may assume their probabilities $\lambda_i$ are rational. Indeed, the linear equations for total mass and balance are rational and have a strictly positive solution, so they have a strictly positive rational solution. Set $G=\sum_i\lambda_i x_i x_i^\top$.

We construct a closed walk on sign words, beginning at $x_0=-b$, whose successive differences give a realization of $G$. For $i,j\in\{0,\ldots,t\}$ put $d_{ij}=(x_j-x_i)/2$. Choose rational $c_i$ with $\sum_{i=1}^t c_i x_i=x_1+b$. This is possible by the span hypothesis. Subtracting $(\sum_j c_j)\lambda_i$ from each $c_i$ arranges also that $\sum_i c_i=0$. Expanding the outer products gives
\[
 \sum_{1\le i<j\le t}\lambda_i\lambda_j d_{ij}d_{ij}^\top=G/4,
 \qquad
 \sum_{1\le i<j\le t}c_i c_j d_{ij}d_{ij}^\top
             =-d_{01}d_{01}^\top .
\]
Give edge $ij$, $1\le i<j\le t$, weight $\lambda_i\lambda_j+\eta c_i c_j$, and edge $01$ weight $\eta$. For small positive rational $\eta$ all these weights are positive and the weighted sum of outer products remains $G/4$. Clearing denominators and doubling gives a connected multigraph with even degrees. Traverse an Euler tour starting at $0$ and put the successive vectors $d_{ij}$ in the columns of a matrix.

The row Gram matrix is a positive multiple $L G$. Since $G$ has diagonal one and the entries are $0,\pm1$, each row has exactly $L$ nonzero entries. In row $s$ the nonzero entries alternate $b_s,-b_s,b_s,-b_s,\ldots$, since coordinate $s$ starts at $-b_s$ and changes sign at each nonzero step. After multiplying this row by $b_s$ and dividing by $\sqrt L$, we get the same ordered sequence of nonzero entries in every row.

Here we use the Ramsey argument for such sequences from \cite[Lemma~5.10]{BGS}. Let $D$ be the number of steps, and take $N$ large enough that every two-coloring of the $L$-subsets of $[N]$ has a monochromatic $D$-subset. For each $L$-subset $J$ introduce one variable, with SDP vector given by the normalized alternating sequence on $J$ in increasing order, zero elsewhere. For each increasing embedding $[D]\hookrightarrow[N]$ let $J_s$ be the image of the support of row $s$. Include both constraints with literal signs $(b_s)_s$ and $(-b_s)_s$ on the variables $(J_s)_s$. Their literal vectors have Gram matrix $G$. With an orthogonal truth vector, $\lambda$ gives perfect local distributions. If a variable occurs twice, its literal vectors coincide up to sign, and $\lambda$ enforces that sign relation almost surely.

Any assignment colors the $L$-subsets. On a monochromatic $D$-subset, one of the two constraints reads exactly $b$. This proves the proposition.
\end{proof}

There is also a geometric proof using \cite[Theorems~1.1 and~1.2]{Pal}. The vectors $y_s=(b_s\sqrt{\lambda_i}\,x_{i,s})_i$ lie in a box whose vertices form a transitive configuration, so they form a Euclidean Ramsey set. The span hypothesis gives a vector $c$ with $\ip{c}{y_s}=1$ for all $s$. Thus their affine hull misses the origin and their circumradius is strictly below one. The radius theorem of \cite{Pal} gives a monochromatic copy on a sufficiently high-dimensional unit sphere. Signing its points by $b_s$ and allowing the common opposite signing gives the same obstruction.

For example, consider the six-word predicate of Peng \cite[Theorem~1.1]{Peng}. Its ten positions are the edges of $K_5$. The strong words are the five stars and the full edge set, and the weak predicate requires at least one true literal. Each edge is present in three of the six words, so their uniform distribution is balanced. Its rank is at most five, since the six sign words sum to zero. The all-false word is the negative of the full word and hence belongs to the span. \Cref{prop:span-gap} gives a perfect SDP gap, although the exact promise problem has a polynomial-time algorithm over $\F$ \cite{Peng}. The pair in \Cref{thm:main} behaves differently at SDP value one. Its weak predicate contains every sign word in the rational span of its strong predicate by \Cref{lem:linear}.

\section{Polymorphisms and the affine integer program}\label{sec:pol}

Throughout this appendix $(P,Q)$ is the pair of \Cref{def:PQ}. We give an algebraic explanation of why its exact problem is tractable. The pair admits alternating operations of all odd arities and hence can be solved by the affine integer program (AIP). We also describe all its symmetric polymorphisms. In particular, having a symmetric polymorphism of each odd arity does not guarantee the presence of the specific operations used in the robust algorithms.

\begin{definition}[Symmetric and alternating operations]\label{def:alternating}
An operation is \emph{symmetric} if permuting its inputs leaves its value unchanged. An operation of odd arity is \emph{alternating} if it is invariant under permutations within the odd and the even positions separately, and when an odd and an even position have the same input its output is independent of their common value \cite[Definition~7.16]{BBKO}.
\end{definition}

These properties concern the inputs of an operation. The symmetry of a predicate in \Cref{def:template} concerns the positions of a single word. Also, the alternating threshold $\at_\ell$ is just one particular alternating operation.

\subsection{Alternating polymorphisms and an algorithm}

\begin{proposition}\label{prop:weights}
For any $a_1,\ldots,a_\ell\in\Q$ such that $\sum_i a_i x_i$ never vanishes on $\B^\ell$, the function
\[
                   f_a(x_1,\ldots,x_\ell)=\lead\left(\sum_{i=1}^{\ell}a_i x_i\right)
\]
is a folded polymorphism of $(P,Q)$. In particular, this holds for any integer weights of odd total sum. If the sum is one, the polymorphism is also idempotent.
\end{proposition}

\begin{proof}
Given $w^1,\ldots,w^\ell\in P$, the vector $\sum_i a_i w^i$ is in the rational column space of $M$ and has no zero entries. The first observation in the proof of \Cref{lem:linear} gives the result. For integer weights the weighted sum on any sign vector has the same parity as $\sum_i a_i$.
\end{proof}

In particular, for each odd $\ell$ we have the following two folded idempotent polymorphisms.
\[
      f_{\rm sym}(x)=\lead\left(\frac{x_1+\cdots+x_\ell}{\ell}\right),
      \qquad
      f_{\rm alt}(x)=\lead(x_1-x_2+x_3-\cdots+x_\ell).
\]
The first is symmetric. In the second, equal inputs in positions of opposite parity cancel, so the operation is alternating. The existence of alternating polymorphisms in every odd arity characterizes solvability by AIP \cite[Theorem~7.19]{BBKO}. We give the algorithm directly for this example.

\begin{definition}[Affine integer program for the Boolean pair]\label{def:aip}
Introduce an \emph{integer} $\mu_{C,w}$ for each constraint $C$ and word $w\in P$. For each variable $i$ introduce an integer $x_i$, common to all its occurrences. Require
\[
              \sum_{w\in P}\mu_{C,w}=1,\qquad
              x_{C,s}=\sum_{w\in P}\mu_{C,w}w_s
                          \quad\text{for every }C\text{ and }s\in[k],
\]
where $x_{C,s}$ is the value of the literal as in \eqref{eq:system}. The weights may be negative. For a variable that occurs, the equations force $x_i$ to be odd. Its two integer marginal weights are $(1+x_i)/2$ and $(1-x_i)/2$. Thus the displayed equations express the AIP constraints on the singleton marginals.
\end{definition}

We can solve these linear equations over the integers in polynomial time, for example by Smith normal form. A strong assignment gives a solution by using point masses. Conversely, in any integer solution, $x_i$ is odd for every variable that occurs, since every sign is one modulo two. We may set unused variables to one. On each constraint the tuple of literal values is an affine integer combination of strong words. \Cref{prop:weights} gives the weak assignment $i\mapsto\lead(x_i)$. The argument allows repeated variables, negations and constants. Thus AIP alone solves the promise problem, including its search version. For the guarantee on every instance of SDP value one we use the rational algorithm of Section~\ref{sec:linear}.

\subsection{Which symmetric polymorphisms occur?}

The unnormalized operation $\lead(\sum_i x_i)$ suggests a little more freedom. Suppose we add several strong words and look at the first power of three at which the resulting vector is nonzero. The weak predicate only sees the entries of this minimum valuation. We can therefore change the sign convention independently at each valuation, provided we do so consistently among the entries of that valuation. Somewhat surprisingly, this accounts for every symmetric polymorphism.

\begin{theorem}[Symmetric polymorphisms of the constructed pair]\label{thm:sym}
Let $m\ge10$. There are no symmetric polymorphisms of even arity. For odd $\ell$, a symmetric operation $f:\B^\ell\to\B$ is a polymorphism of $(P,Q)$ if and only if, writing $s=\sum_i x_i$, it has the form
\begin{equation}
                  f(x)=\sigma_{\nu_3(s)}\lead(s)
                  \qquad\text{for signs }\sigma_0,\ldots,\sigma_{\lfloor\log_3\ell\rfloor}.
                  \label{eq:symmetric}
\end{equation}
The signs are arbitrary. Idempotence is equivalent to $\sigma_{\nu_3(\ell)}=\lead(\ell)$.
\end{theorem}

\begin{proof}
First observe that every polymorphism is folded. Indeed, $P=-P$ and $Q$ contains neither constant word. To see the latter, any nonzero $Y$ gives a nonzero entry of $\cL(Y)$, and replacing $x$ by $-x$ forces the opposite sign at another entry. If $f(b)=f(-b)$, applying $f$ to the words $b_1w,\ldots,b_\ell w$ for any $w\in P$ would give a constant word. This also rules out even-arity symmetric polymorphisms, by taking $b$ balanced.

For sufficiency in odd arity, write the sum of the $\ell$ strong words as $MZ$, where $Z$ is the sum of their integer preimages from \Cref{def:PQ}. All entries of $MZ$ are odd. Divide $Z$ by the largest common power $3^d$ of three in its entries and reduce modulo three to obtain $Y\ne0$. At every nonzero entry of $\bar M Y$ the corresponding sum has valuation exactly $d$, and its leading digit is that entry of $\bar M Y$. Consequently $\sigma_d Y$ witnesses the output in \eqref{eq:symmetric}. The assertion about idempotence follows by using the all-ones input.

For the converse we use two observations.

\smallskip
\noindent\emph{A necessary condition in small arity.}
Every polymorphism $g$ of arity $2\le r\le m$ extends some nonzero linear form $v\cdot x$ on $\B^r$ over $\F$. Indeed, apply $g$ to the $r$ strong words with $a$ identically one and $\theta=1,\ldots,r$. In the first half every table is $g(x_1,\ldots,x_r)$. For some $p$ the witness has $Y[p]\ne0$, so this function extends a nonzero linear form in $m$ variables. Identify each of the last $m-r$ inputs with one of the first $r$ inputs to keep the form nonzero. This is possible since if a coefficient outside $[r]$ is nonzero, assigning its input to two different positions gives two different coefficient vectors.

\smallskip
\noindent\emph{Interchanging two inputs.}
Suppose $g$ extends $v\cdot x$ and is invariant under swapping positions $i,j$ where $v_i\ne v_j$. Then exactly one coefficient outside $\{i,j\}$ is nonzero. Indeed, if we could make the contribution of all other positions zero, choosing $x_i=-x_j$ and interchanging them would force opposite signs. A sum of signed nonzero elements of $\F$ can be made zero whenever there are zero or at least two terms, by grouping them into pairs and possibly one triple.

\smallskip
We prove necessity by induction on the odd arity $\ell$. Write $F(s)$ for the value of $f$ at sum $s$. By foldedness this is an odd function. The assertion for $\ell=1,3$ follows at once. It suffices at each stage to prove
\begin{equation}
                     F(s)=\sigma_0\lead(s)\qquad (3\nmid s).
                     \label{eq:units}
\end{equation}
Indeed, let $r$ be the largest odd integer with $3r\le\ell$. Repeat each of $r$ inputs three times and fill the remaining positions with opposite pairs. This gives a symmetric polymorphism of arity $r$, since $P=-P$. Its values are $F(3s)$ for every possible sum $s$ of $r$ signs. These cover all the sums divisible by three in the original arity. Induction, together with $\lead(3s)=\lead(s)$, gives the other signs in \eqref{eq:symmetric}.

For $5\le\ell\le m$, take a compatible nonzero $v$ by the first observation. If two coefficients differ, the second observation gives support at most three, so some coefficient vanishes. Applying it to a zero and a nonzero coefficient now gives support exactly two. The two nonzero coefficients must be equal, again by the second observation. But on a layer with two positive signs and at least two negative signs we could place either two positives or two negatives on this support, forcing opposite answers. Thus all coefficients are equal and nonzero, proving \eqref{eq:units}.

Finally let $\ell>m$. Padding with one opposite pair and applying induction gives the desired formula for every attainable sum $s$ with $|s|\le\ell-2$, with a common choice of signs. We only need to check the endpoints when $3\nmid\ell$. Consider the ten-variable operation
\[
            g(x_1,\ldots,x_9,y)=
              f(x_1,\ldots,x_9,\underbrace{y,\ldots,y}_{\ell-9}).
\]
It extends a nonzero form $\sum_{i=1}^9 a_i x_i+b y$. We claim that the nine $a_i$ are equal. Otherwise the interchange observation gives support at most three. Fix $y=1$ and the inputs with nonzero coefficients so that the form is nonzero. Among the unused positions fix one to $-1$, leave two free and fix all others arbitrarily. Varying the two free signs gives three consecutive possible numbers $j$ of negative signs among the first nine, all in $[1,9]$. The corresponding sums $\ell-2j$ lie in the known range and run through all residues modulo three. The two nonzero residues force opposite answers, though the form is fixed and nonzero. This proves the claim.

Write $a_i=a$. For $y=1$ and $j=1,\ldots,9$, the sums $s=\ell-2j$ run through all residues modulo nine, and the form evaluates to
\[
                         a(9-2j)+b=a s+b-a(\ell-9)\pmod3.
\]
The two sums congruent to $3$ and $-3$ modulo nine have opposite values of $F$ by induction. The form takes the same value on both, so this value must be zero. Thus $b=a(\ell-9)$ in $\F$ and the form is $a s$ with $a\ne0$. Testing $s\equiv1\pmod3$ shows $a=\sigma_0$. Taking $j=0$ now forces the desired value at $\ell$, and foldedness gives the value at $-\ell$.
\end{proof}

\begin{corollary}\label{cor:alternating}
For odd $\ell$, the alternating polymorphisms of $(P,Q)$ are exactly the functions in \eqref{eq:symmetric} with $s=x_1-x_2+\cdots+x_\ell$.
\end{corollary}

\begin{proof}
A Boolean alternating function depends only on the alternating sum. Indeed, let $p$ and $q$ count the positive inputs in odd and even positions, respectively. The permutation symmetries ensure that the value depends only on $(p,q)$. If both counts are positive we can replace a pair of positive inputs in opposite parities by two negative inputs without changing the value. Thus only $p-q$ matters, or equivalently the alternating sum $2(p-q)-1$. Conversely every function of the alternating sum is alternating. Negating all even positions therefore gives a bijection between alternating and symmetric functions. It preserves polymorphisms since $P=-P$.
\end{proof}

\paragraph{Majority, parity and alternating threshold.}
The ternary operation $\lead(x_1+x_2+x_3)$ is majority. In fact every folded ternary operation is a polymorphism. The sixteen such operations are the six signed projections, the eight majorities of independently signed inputs, and the two signed parities. Ternary parity is covered by \Cref{thm:sym}, and we can negate inputs since $P=-P$.

The situation changes at arity five. Equation~\eqref{eq:symmetric} forces $F(5)=-F(1)$, whereas five-variable majority and the product of five signs both have $F(5)=F(1)=1$. Neither operation is a polymorphism. The alternating threshold $\operatorname{sgn}(x_1-x_2+x_3-x_4+x_5)$ would give majority by negating the second and fourth inputs, so it too is ruled out. These exclusions persist at every larger odd arity, by padding with opposite pairs for majority and identical pairs for parity. This illustrates the distinction between the alternating operations that suffice for AIP and the alternating \emph{thresholds} in the robust algorithm of \cite{BGS}.

There is also a direct obstruction to the basic linear programming relaxation. Take $2k-1$ variables and put one constraint on every $k$-element subset, ordered arbitrarily. The uniform mixture of a strong word and its negative gives consistent uniform marginals everywhere. Yet some $k$ variables must have the same sign, and neither constant word belongs to $Q$. Thus the distinction between odd and all arities in the symmetry requirement for the basic LP \cite[Theorem~7.9]{BBKO} is essential here.

\section{Orthonormal frames and finite-domain predicates}\label{sec:frames}

For a Boolean variable, fixing its marginal fixes its component along the reference vector. Only one direction on the equator remains to be chosen. For a variable with $q$ possible labels the basic SDP has $q$ mutually orthogonal label vectors summing to the reference vector. Fixing the marginal determines their Gram matrix. After projecting onto the equator they sum to zero, so their span has dimension at most $q-1$. We can therefore specify their orientation by a frame of $q-1$ vectors.

\begin{definition}[Uniform copies of orthonormal frames]\label{def:frames}
Write $\mathcal V_{n,r}=\{X\in\R^{n\times r}:X^\top X=I_r\}$ for the space of ordered orthonormal $r$-frames, with its orthogonally invariant probability measure. A tuple of frames has block Gram matrix $G=(X_i^\top X_j)_{i,j}$. Its uniform copy is obtained by applying one Haar uniform orthogonal map to every column of every frame.
\end{definition}

\begin{proposition}[Reverse hypercontractivity for frames]\label{prop:frames}
Let $G\succ0$ have diagonal blocks $I_{r_1},\ldots,I_{r_k}$, where $k\ge2$, and take $n\ge\sum_i r_i$. Let $(X_1,\ldots,X_k)$ be a uniform copy of a tuple of frames with block Gram matrix $G$. If $p_i>0$ and $G\succeq\diag(p_1 I_{r_1},\ldots,p_k I_{r_k})$, then for nonnegative $f_i\in L^k(\mathcal V_{n,r_i})$,
\[
       \E\prod_i f_i(X_i)\ \ge\ \prod_i\norm{f_i}_{p_i}
                          -\frac{C_G}{n}\prod_i\norm{f_i}_k .
\]
\end{proposition}

\begin{proof}
View the average as a function of the entries of $G$ between distinct blocks, keeping its diagonal blocks fixed. To vary one entry, expose every column except the pair it indexes. Exactly two of the functions still depend on the unexposed columns, one on each. As in the proof of \Cref{lem:smooth}, their residual directions form a uniform spherical pair, whose correlation is affine in the varying entry. \Cref{lem:pair} bounds the pure derivatives by the product of the two conditional $L^2$ norms times a constant on any compact set of admissible positive definite matrices. Conditional Jensen and H\"older over the $k$ frames give the bound $C\prod_i\norm{f_i}_k$ after averaging. The Fourier series argument of \Cref{lem:smooth} gives the mixed derivatives in these same coordinates. In particular the first two derivatives are uniformly bounded for normalized bounded functions and sufficiently large $n$.

Let $Z$ have $n$ independent Gaussian rows of covariance $G$, write $Z_i$ for its $i$th block of columns, and put $S=Z^\top Z/n$. The normalized block $Z_i(Z_i^\top Z_i)^{-1/2}$ is a uniform frame. The joint Gram matrix of these frames is $B(S)S B(S)$ with $B(S)=\diag(S_{11}^{-1/2},\ldots,S_{kk}^{-1/2})$. This map is smooth near $G$ and fixes $G$. Thus the Taylor estimate in \Cref{prop:compare} holds with this normalization, since $\E S=G$ and $\E\norm{S-G}_{\rm F}^2=O_G(1/n)$. As there, H\"older bounds the average also outside the Taylor neighborhood. Finally, apply the Gaussian inequality of Chen, Dafnis and Paouris \cite[Theorem~1(ii)]{CDP} to functions of the normalized blocks. In coordinates grouped by frame, the Gaussian covariance has blocks $G_{ij}\otimes I_n$, so the required matrix inequality is precisely the hypothesis tensored with $I_n$. This proves the bound for bounded functions. Truncation and the treatment of the finitely many small dimensions are as in \Cref{thm:rhc}.
\end{proof}

For the application we want a single color class to contain a whole tuple of frames. Requiring a common marginal at all positions ensures that each frame describes the same type of variable. Requiring that the common marginal lie in the indicated relative interior ensures positive definiteness after the redundant direction is removed.

\begin{corollary}\label{cor:frametemplate}
Let $P\subseteq Q\subseteq D^k$ on a finite set $D$ of size $q\ge2$, and suppose $Q$ contains no constant tuple. Write $e_a$ for the coordinate vector of $a\in D$ and $\Delta_D$ for the probability simplex on $D$. Its affine hull $\operatorname{aff}\Delta_D$ consists of all real vectors with coordinate sum one. Suppose the convex hull of $(e_{w_1},\ldots,e_{w_k})$, $w\in P$, contains a point $(\mu,\ldots,\mu)$ in its interior relative to $(\operatorname{aff}\Delta_D)^k$. Then the ordinary $\Pcsp(P,Q)$ is UG-hard to solve robustly.
\end{corollary}

\begin{proof}
There is a law $\lambda$ of full support on $P$ with these marginals. Indeed, give a small mass to the uniform law on $P$ and use interiority to realize the remaining barycenter. All $\mu_a$ are positive. Put $\Sigma=\cov_\lambda(e_{w_1},\ldots,e_{w_k})$, the covariance of the concatenated vector. Its restriction to $(\ones^\perp)^k$ is positive definite, since a null direction there would give a nontrivial affine equality on the convex hull. Choose a $q\times(q-1)$ matrix $L$ of full column rank satisfying $LL^\top=\diag(\mu)-\mu\mu^\top$. There is a positive definite block matrix $G$ with $G_{ii}=I_{q-1}$ and $\Sigma_{ij}=L G_{ij} L^\top$. This follows by applying a left inverse of $L$ to each block factor, since $\operatorname{im} L=\ones^\perp$.

Use the configuration of frames for $G$ in \Cref{prop:frames} and set $p=\lambda_{\min}(G)$. For every measurable coloring of frame space by $D$, some color class has measure at least $1/q$. The probability that all $k$ frames have this color is at least $q^{-k/p}-O_G(1/n)$. Fix $n$ large enough that this is at least $\delta=q^{-k/p}/2$. Every such monochromatic tuple violates $Q$.

Here are the details of passing to finite instances. Fix $0<\eps<1$. Partition the compact frame space into finitely many Borel cells of diameter at most $h$ in Frobenius norm. Use one variable per cell, with representative frame $R_v$, and give each ordered tuple of cells its probability under the configuration. Take $h$ below the least distance between two frames in the configuration. This distance is positive because $G$ has full rank and is preserved by rotation. Hence each constraint has distinct variables. Every assignment gives a measurable coloring of the whole frame space, so its weak loss is at least $\delta$.

In the local consistency SDP of \cite[Section~7.2.1]{RagTh}, choose a unit reference vector $v_0$ orthogonal to the ambient space $\R^n$ of the frames. For each variable $v$ choose a fresh $(q-1)$-frame $E_v$ orthogonal to these spaces and to the other fresh frames. Set
\[
  R'_v=\sqrt{1-\eps}\,R_v+\sqrt{\eps}\,E_v,\qquad
  v_a=\mu_a v_0+R'_v L^\top e_a\quad(a\in D).
\]
The label vectors at $v$ sum to $v_0$ and have Gram matrix $\diag(\mu)$.

For a positive-weight constraint $(v_1,\ldots,v_k)$ start with the local law $(1-\eps)\lambda+\eps\mu^{\otimes k}$. For $i<j$ let $\Delta_{ij}(a,b)$ be $\ip{(v_i)_a}{(v_j)_b}$ minus the current joint probability at $a,b$. Writing $R_i=R_{v_i}$, the matrix of discrepancies is
\[
                  \Delta_{ij}=(1-\eps)L(R_i^\top R_j-G_{ij})L^\top .
\]
Its row and column sums vanish and its entries are $O_L(h)$, by comparing the representatives with any realization of the constraint. Add to the local probability of $w\in D^k$ the quantity
\[
                \sum_{i<j}\Delta_{ij}(w_i,w_j)
                       \prod_{\ell\notin\{i,j\}}\mu_{w_\ell}.
\]
Summing over the other coordinates shows that this preserves mass and singleton marginals and corrects each pair exactly. Choose $h$ small enough that the absolute correction at every word is at most $\eps(\min_a\mu_a)^k$. The product part of the starting law absorbs it, so the result is a probability law dominating $(1-\eps)\lambda$. The strong SDP loss is at most $\eps$. All pair constraints of the local consistency SDP are imposed on pairs occurring in a common scope. Approximating the constraint weights by rational probabilities and repeating constraints preserves, for example, weak loss $\delta/2$. The payoff reduction of \Cref{lem:hard} applies verbatim on the finite alphabet $D$, using the label vectors just given.
\end{proof}

\paragraph{A ternary family.}
For any odd multiple $q\ge9$ of three, take $D=\Z/q\Z$ and put
\[
             P=\{(x,x+d,1-2x-d):x\in D,\ d\in\{1,2,3\}\},
             \qquad Q=\{(x,y,z)\in D^3:x,y,z\text{ are not all equal}\}.
\]
Every strong triple satisfies $x+y+z=1\bmod q$. For the exact problem, solve the resulting equations modulo three. A strong solution maps to a solution since $3\mid q$, and the equation $3x=1$ has no solution modulo three. Consequently any solution gives a weak assignment using just three distinct labels of $D$. This algorithm is ordinary Gaussian elimination over $\mathbb F_3$, including when $q$ is composite and variables repeat.

To apply the corollary, choose $x$ and $d$ independently and uniformly. All three marginals are uniform since two is invertible modulo $q$. It remains to rule out a nontrivial affine equality
\[
                  A(x)+B(x+d)+C(1-2x-d)=\text{constant}.
\]
Expand the three functions in the characters $x\mapsto\omega^{rx}$, where $\omega=e^{2\pi\mathrm i/q}$. For $r\ne0$ the coefficient at $r$ gives
\[
             A_r+B_r\omega^{dr}+C_{-r/2}\omega^{-r/2}\omega^{dr/2}=0
                       \qquad(d=1,2,3).
\]
The three nodes $1,\omega^r,\omega^{r/2}$ are distinct, so the Vandermonde matrix with these nodes and powers $1,2,3$ is invertible. Consequently only the constant characters occur. This proves full affine dimension, and the full-support law puts its mean in the required interior. \Cref{cor:frametemplate} gives robust hardness. No distribution on $P$ makes the first two coordinates independent and uniform, since they are always distinct.

\section{Implementing the two rounding algorithms}\label{sec:implement}

The rounding rules in Propositions~\ref{prop:maj} and~\ref{prop:at} use real Gaussian variables and a bound on the SDP error. We explain how to obtain deterministic polynomial-time algorithms from the list of constraints alone. For an instance with $m\ge1$ constraints, any nonzero weak loss is at least $1/m$. Thus to handle perfect instances it suffices to make the combined error of optimization, rounding and discretization strictly smaller than $1/m$ in that case. We then fix the random choices by conditional expectation.

The template is fixed. Discarding unused variables, the dimension of a Gram representation is $O_\Gamma(m)$. The linear guarantee in the absence of contact requires only rational linear programming.

\paragraph{Approximating the SDP.}
Use the global Gram matrix and local probability tables on the distinct free variables as in Section~\ref{sec:prelims}. In particular, keep variables for probabilities of words outside the strong predicate. The objective is a linear function of these variables. In the affine space given by the equalities, an interior point is the identity Gram matrix with the uniform independent local laws. Its distance to the relative boundary is at least an inverse polynomial in the input length, since the least eigenvalue is one and every local probability is at least $2^{-k}$, where $k$ is the maximum arity. The outer radius is polynomial since all entries have absolute value at most one.

We can consequently compute a rational feasible solution of objective error at most $\delta=2^{-m^2}$ above the minimum strong SDP error in polynomial time, by the ellipsoid method \cite{GLS}. Here and below objective error for the minimization refers to additive error. More explicitly, eliminate the affine equations by rational row reduction, leaving free coordinates of polynomial bit length for the change of variables. Separation uses the probability inequalities and a negative direction of a non-positive-semidefinite rational matrix, obtainable by rational symmetric elimination. Even if the radius in the new coordinates is only $2^{-\mathrm{poly}(m)}$, its logarithm suffices. In testing an objective cutoff at least $\delta/2$ above the optimum, mix an optimum with weight $\delta/4$ on the interior point. The cutoff region contains the correspondingly scaled ball, since every feasible objective lies in $[0,1]$. Test feasibility down to this radius. A success at cutoff $t$ returns a feasible solution of error at most $t$, while a failure implies that the optimum is greater than $t-\delta/2$. Bisect between a failed cutoff below zero and a successful cutoff at one until the two cutoffs are at distance at most $\delta/2$. The last successful solution has error at most $\delta$ above the optimum. This does not require any exact test of feasibility at optimum.

If there are no free variables, we can evaluate all constraints directly. Otherwise let $u$ be the error of the returned solution. Choose a dyadic $\eps$ between $u+\delta$ and $2(u+\delta)$. If $\eps>1/4$ a constant bound suffices, with the small values of $m$ handled by exhaustive search as below. Otherwise the number of pinning scales is $O(m^2)$. Compare rational marginals to the cutoffs exactly. Use rational $LDL^\top$ factorization of the positive semidefinite matrix with square roots of the nonzero diagonal entries. For \Cref{prop:at} normalize the scores at unpinned variables to variance one before discretization. Their original standard deviations are at least $\sqrt\tau/2$ since $d_i>\tau/2$ and $1-d_i\ge1/2$. Also $\tau\ge\eps$. For \Cref{prop:maj} the standard deviations are already one. Keep the deterministic shifts $\ip{v_i}{v_0}/\sqrt\eps$ separate. Their magnitudes can be large but their bit lengths to inverse polynomial additive accuracy are polynomial. All normalized coefficients can be computed to this accuracy as well, since $\log(1/\eps)=O(m^2)$.

\paragraph{Discretizing the independent draws.}
Let $d$ be the Gaussian dimension and choose an integer $M$ sufficiently large and polynomial in $m+d+1$. Truncate the independent standard normals to $[-M,M]$ and round each to a grid of mesh $M^{-3}$. Use rational probabilities on the grid with total variation error at most $M^{-2}$ per draw. For example, integrate the Taylor polynomial for $\exp(-x^2/2)$ over the grid cells in $[-M,M]$, clip negative cell masses to zero and normalize. The omitted tail probability is exponentially small in $M^2$. For a degree-$N$ Taylor polynomial of $\exp(-u)$ at zero the remainder on $0\le u\le M^2/2$ is at most $(M^2/2)^{N+1}/(N+1)!$. Taking $N$ a sufficiently large constant multiple of $M^2$ makes the integrated error $O(M^{-4})$. All cell integrals of the polynomial are rational with polynomial bit length.

Approximate normalized coefficients to error $M^{-4}$, shifts to error $M^{-3}$, and round each random contribution to each score separately to a multiple of $M^{-3}$. Off the tails and the coupling error in the masses, the change in a normalized score is $O((d+1)M^{-3})$, since each normalized coefficient has magnitude at most one. Before discretization every normalized unpinned score has a normal density bounded by an absolute constant, independently of its shift. The union bound, including the tails and $dM^{-2}$ mass error, makes the additional expected loss at most $1/(4m)$ by a polynomial choice of $M$. Ties are broken once per variable.

\paragraph{Fixing the draws.}
For each scale, fix the independent grid draws one by one by conditional expectation. On one constraint the remaining random contributions to its at most $k$ scores form a sum of independent random vectors on a grid. Convolve their laws successively. The range per coordinate is $O(d(M+1))$ before adding the deterministic shifts, so for fixed $k$ the grid has polynomial size. Probabilities have polynomial bit length by taking a common denominator for each draw and multiplying the denominators over the draws. Add the shifts only when testing signs. This gives the exact conditional expected loss of the discretized rule. Choose a value giving no increase at each step and keep the best assignment over the scales.

If the minimum strong error of an assignment is positive it is at least $1/m$. The upper bounds thus hold with a change of constants, since $u$ is at most the minimum strong error plus $\delta$. Whenever the SDP value is one, in particular when the minimum strong error is zero, we have $\eps\le4\delta$. Before discretization the expected losses are then $O_\Gamma(\sqrt\delta)$ and $O_\Gamma(1/m^2)$, respectively. For large $m$ the final loss is strictly smaller than $1/m$, hence zero. For the finitely many smaller sizes, minimize weak loss by exhaustive search. The minimum is zero if the SDP value is one, since we can apply the rounding bounds to a perfect solution with arbitrarily small positive $\eps$.


\begin{thebibliography}{BCGPZ26}
\small\raggedright
\setlength{\baselineskip}{11.4pt}
\setlength{\itemsep}{1pt plus 0.3pt minus 0.2pt}
\setlength{\parsep}{0pt}
\bibitem[AH12]{AH}
Per Austrin and Johan H\aa stad.
\href{https://arxiv.org/abs/1204.5662}{On the usefulness of predicates}.
In \emph{Conference on Computational Complexity}, 2012.

\bibitem[AHM26]{AHM}
Per Austrin, Johan H\aa stad, and Bj\"orn Martinsson.
\href{https://arxiv.org/abs/2511.21450}{On the usefulness of promises}.
In \emph{SODA}, pp.~6332--6378, 2026.

\bibitem[BBKO21]{BBKO}
Libor Barto, Jakub Bul\'{\i}n, Andrei Krokhin, and Jakub Opr\v{s}al.
\href{https://arxiv.org/abs/1811.00970}{Algebraic approach to promise constraint satisfaction}.
\emph{Journal of the ACM}, 68(4), Article 28, 2021.

\bibitem[BK16]{BK}
Libor Barto and Marcin Kozik.
\href{https://doi.org/10.1137/130915479}{Robustly solvable constraint satisfaction problems}.
\emph{SIAM Journal on Computing}, 45(4), 1646--1669, 2016.

\bibitem[BCGPZ26]{BCGPZ}
Joshua Brakensiek, Lorenzo Ciardo, Venkatesan Guruswami, Aaron Potechin, and Stanislav \v{Z}ivn\'y.
\href{https://arxiv.org/abs/2602.10368}{New algorithms and hardness results for robust satisfiability of (promise) CSPs}.
In \emph{SODA}, pp.~3965--3977, 2026.

\bibitem[BGS25]{BGS}
Joshua Brakensiek, Venkatesan Guruswami, and Sai Sandeep.
\href{https://arxiv.org/abs/2211.08373}{SDPs and robust satisfiability of promise CSP}.
\emph{Discrete Analysis}, 2025:14, 80 pp., 2025. Preliminary version in \emph{STOC}, 2023.

\bibitem[CJZ26]{CJZ}
Shaowei Cai, Tao Jiang, and Mengchuan Zou.
On robust promise CSPs: a Boolean dichotomy, sharp quantitative bounds, and soft-equality transfer.
Manuscript, 2026. \href{https://prove2.me/missions/On_Robust_Promise_CSPs:_A_Boolean_Dichotomy,_Sharp_Quantitative_Bounds,_and_Soft-Equality_Transfer}{Public theorem statements on Prove2Me}.

\bibitem[CDP15]{CDP}
Wei-Kuo Chen, Nikos Dafnis, and Grigoris Paouris.
\href{https://doi.org/10.1016/j.aim.2014.09.029}{Improved H\"older and reverse H\"older inequalities for Gaussian random vectors}.
\emph{Advances in Mathematics}, 280, 643--689, 2015.

\bibitem[Ela26]{Elahi}
Sepehr Elahi.
\href{https://hexagonmath.org/2612.02839v1}{Exact solvability does not imply robustness for promise CSPs}.
Hexagon 2612.02839v1, 2026.

\bibitem[GLS88]{GLS}
Martin Gr\"otschel, L\'aszl\'o Lov\'asz, and Alexander Schrijver.
\emph{Geometric Algorithms and Combinatorial Optimization}.
Algorithms and Combinatorics, vol.~2, Springer, 1988.

\bibitem[GL25]{GL}
Venkatesan Guruswami and Shilun Li.
\href{https://doi.org/10.4230/LIPIcs.APPROX/RANDOM.2025.44}{Density Frankl--R\"odl on the sphere}.
In \emph{APPROX/RANDOM}, LIPIcs 353, Article 44, 2025.
We use the numbering of \href{https://arxiv.org/abs/2505.09839}{arXiv:2505.09839}.

\bibitem[GL26]{GLms}
Venkatesan Guruswami and Shilun Li.
Multivariate reverse hypercontractivity on the sphere and robust hardness of promise CSPs.
\emph{ECCC}, TR26-374, 2026.
\href{https://arxiv.org/abs/2612.25490}{arXiv:2612.25490}.

\bibitem[Kho02]{Khot}
Subhash Khot.
\href{https://doi.org/10.1145/509907.510017}{On the power of unique 2-prover 1-round games}.
In \emph{STOC}, pp.~767--775, 2002.

\bibitem[KR11]{KR}
Bo'az Klartag and Oded Regev.
\href{https://arxiv.org/abs/1009.3640}{Quantum one-way communication can be exponentially stronger than classical communication}.
In \emph{STOC}, pp.~31--40, 2011.

\bibitem[MR95]{MR}
Ji\v{r}\'i Matou\v{s}ek and Vojt\v{e}ch R\"odl.
\href{https://www.sciencedirect.com/science/article/pii/0097316595900780}{On Ramsey sets in spheres}.
\emph{Journal of Combinatorial Theory, Series A}, 70(1), 30--44, 1995.

\bibitem[Mos26]{Mos}
Dana Moshkovitz.
\href{https://eccc.weizmann.ac.il/report/2026/353/}{On the proof of the Unique Games Conjecture}.
\emph{Electronic Colloquium on Computational Complexity}, TR26-353, 2026.

\bibitem[Ope26]{UG}
OpenAI.
\href{https://github.com/openai/math/tree/main/preprints/The-Unique-Games-Theorem-September-23-2026}{The Unique Games Theorem}.
Preprint, September 23, 2026.

\bibitem[P\'al26]{Pal}
D\"om\"ot\"or P\'alv\"olgyi.
\href{https://hexagonmath.org/2611.00890v1}{Transitive sets and Graham's radius conjecture}.
Preprint, 2026.

\bibitem[Pen26]{Peng}
Xuyang Peng.
\href{https://hexagonmath.org/2612.00373v1}{Promise-SAT beyond the five families: a sharp six-tuple threshold}.
Preprint, 2026.

\bibitem[PW26]{PW}
Qian Peng and Peiwei Wu.
\href{https://github.com/zxcipo753/boolean-pcsp-sdp-cubic}{Basic SDP and the cubic dichotomy for Boolean promise CSPs}.
Preprint, 2026.

\bibitem[Rag08]{Rag}
Prasad Raghavendra.
\href{https://doi.org/10.1145/1374376.1374414}{Optimal algorithms and inapproximability results for every CSP?}
In \emph{STOC}, pp.~245--254, 2008.

\bibitem[Rag09]{RagTh}
Prasad Raghavendra.
\href{https://people.eecs.berkeley.edu/~prasad/Files/thesis.pdf}{\emph{Approximating NP-hard Problems: Efficient Algorithms and their Limits}}.
Ph.D. thesis, University of Washington, 2009.

\bibitem[T\v{Z}18]{TZ}
Johan Thapper and Stanislav \v{Z}ivn\'y.
\href{https://doi.org/10.1145/3201777}{The limits of SDP relaxations for general-valued CSPs}.
\emph{ACM Transactions on Computation Theory}, 10(3), Article 12, 2018.
\end{thebibliography}
\end{document}